\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb,mathtools,microtype,graphicx,enumitem}
\usepackage[hidelinks,pdftitle={Kerr is extremal among stationary axisymmetric black holes in matter with pressure},pdfauthor={Ian D'Ambrosio}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\HH}{\mathbb H}
\newcommand{\R}{\mathbb R}
\newcommand{\Om}{\Omega}
\newcommand{\om}{\omega}
\newcommand{\sg}{\sigma}
\newcommand{\al}{\alpha}
\newcommand{\be}{\beta}
\newcommand{\eps}{\varepsilon}
\newcommand{\gold}{\varphi}
\newcommand{\Lap}{\Delta}
\newcommand{\LW}{\Delta_W}
\newcommand{\dvol}{\,d\rho\,dz}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ch}{\cosh\tau}
\newcommand{\sh}{\sinh\tau}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator*{\osc}{osc}
\DeclareMathOperator*{\esssup}{ess\,sup}
\title[Kerr is extremal among black holes in matter]{Kerr is extremal among stationary axisymmetric\\ black holes in matter with pressure}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}
\thanks{Email: \texttt{ian@nthresearch.org}}
\date{25 December 2026}
\begin{document}
\begin{abstract}
We consider asymptotically flat space-times and compare a stationary axisymmetric black hole that is surrounded by regular matter in circular motion with the Kerr black hole that has the same angular velocity $\Om_H$ and the same product $\kappa A$ of surface gravity and horizon area. The matter may have pressure. For a perfect fluid, with any rotation law, the only energy condition is that the energy density is at least the pressure and that the pressure is not negative. We prove that $\kappa A\,\Om_H\le 2\pi\gold^{-5/2}$, where $\gold$ is the golden ratio, so that the comparison Kerr hole exists. Among all these holes the slowly rotating Kerr hole has the least total mass. It also has the least area and the largest surface gravity among those with a regular axis at one pole at least. The bounds hold for every hole of a system with several holes on the axis. In the case of equality the lapse, the circumference function and the frame dragging are those of the Kerr hole, also if the matter touches the horizon or the axis. If the matter is a perfect fluid, then the exterior is Kerr. The bounds extend to matter that also moves in the meridional planes, under a condition that contains the fluxes of this motion.
Pressure makes the function $\sqrt{-\det}$ of the Killing orbits non-harmonic, and the usual harmonic map comparison with Kerr is then not available. We replace it by a convex duality for each distribution of pressure, followed by a variation of the pressure itself. In the limit of nearly optimal distributions a trace-free stress tensor vanishes, and a maximum principle then removes the pressure. In the equality case the dual object is the Lagrange multiplier of the given space-time.
\end{abstract}
\maketitle

\section{Introduction}

Under the hypotheses of the uniqueness theorems, a single stationary black hole in vacuum is a Kerr hole. Two numbers fix it. Black holes in nature have matter around them: discs, rings, stars, a second hole. Matter can deform the horizon, change its rotation and make its radiation redder. Some laws of the Kerr hole then fail. For example, the bound $J\le M_{\rm hole}^2$ on the angular momentum is violated by the numerical black holes with rings of Ansorg and Petroff \cite{AP1,AP2}. Other laws survive. Hennig, Ansorg and Cederbaum \cite{HAC} proved that $8\pi|J|<A$ holds for every sub-extremal axisymmetric and stationary hole with surrounding matter.

This paper gives three laws of the second kind. They concern the surface gravity $\kappa$, the area $A$ and the angular velocity $\Om_H$ of the horizon, and the total mass $M$ of the space-time, which includes the matter. We use units with $G=c=1$ and write $\gold=(1+\sqrt5)/2$.

\subsection{The theorem}
We consider space-times that are stationary, axisymmetric, circular and asymptotically flat, with one or more non-degenerate black holes on the axis and regular matter around them. The precise class is described in Sections~\ref{sec:setting} and \ref{sec:class}. The matter has energy density $e$ and pressures $p_1,p_2$ in the meridional planes and $p_\phi$ along the circles of symmetry, all measured by the observers without angular momentum, and it has the angular momentum density $j$. We assume
\begin{equation}\label{D}\tag{D}
p_1+p_2\ge0,\qquad e+p_\phi\ge 2|j|,\qquad \sqrt{(e+p_\phi)^2-4j^2}\ \ge\ p_1+p_2 .
\end{equation}
\emph{For a perfect fluid with energy density $e$ and pressure $p$ in its rest frame, that moves on circles with any rotation law, \eqref{D} is the condition $e\ge p\ge0$} (Lemma~\ref{lem:fluid}). Dust, collisionless matter on circular orbits and poloidal Maxwell fields that respect the symmetries satisfy \eqref{D} with $p_1+p_2=0$, and sums of such matter satisfy \eqref{D} again.

The components of the matter tensor are bounded and decay at infinity, so infinitely thin discs are not included. 

Fix one of the holes and choose the orientation so that $\Om_H\ge0$. At most two Kerr holes have the same $\kappa A$ and the same $\Om_H$. Let $K$ be the one that rotates more slowly, that is, the one with the smaller ratio $a/M$, and let $M_K,A_K,\kappa_K$ be its mass, area and surface gravity.

\begin{theorem}\label{main}
For every hole of such a space-time the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\kappa A\,\Om_H\le 2\pi\gold^{-5/2}=1.887\ldots$. In particular $K$ exists.
\item $M\ge M_K$.
\item $\kappa\le\kappa_K$ and $A\ge A_K$, if the axis has no conical singularity at one of the two poles of the hole at least.
\item If equality holds in \textup{(i)}, in \textup{(ii)} or in \textup{(iii)}, then the hole is alone, $p_1+p_2=0$, $e+p_\phi=0$ and $j=0$, and the lapse $N$, the circumference function $w$ and the frame dragging $\om$ defined in \eqref{metric} are those of $K$. If the matter is a perfect fluid, then the space-time outside the hole is the exterior of $K$.
\end{enumerate}
\end{theorem}

In (iv) the matter may touch the axis and the horizons and may extend to infinity. The limit value in (i) belongs to the Kerr hole with $a=M/\sqrt{\gold}=0.786\ldots M$. Parts (i) and (ii) remain true when struts hold the bodies apart.

\begin{figure}[t]
\centering\includegraphics[width=.74\textwidth]{region.pdf}
\caption{Parts (i) and (ii) in one picture, with $\sg=\kappa A/4\pi$. The solid curve on the left is the family of slow Kerr holes. Every hole of Theorem~\ref{main} lies on or below the solid line. The dashed line shows the fast Kerr holes.}\label{fig:region}
\end{figure}

\emph{An example.} The Kerr hole with $M=1$ and $a=0.6$ has $\kappa A=3.2\,\pi$, $\Om_H=1/6$, $\kappa=0.222\ldots$ and $A=45.2\ldots$. Take any hole of a space-time as above with the same $\kappa A$ and the same $\Om_H$. The total mass is then at least $1$, however the matter and the other holes are arranged. If the axis is regular at one pole of the hole, then the area is at least $45.2\ldots$ and the surface gravity is at most $0.222\ldots$.

Part (iii) can be written in terms of the horizon alone.

\begin{corollary}\label{cor:horizon}
Put $v=\Om_H^2A/2\pi$. If $v\le\gold^{-2}$ and the hypothesis of \textup{(iii)} holds, then
\[\kappa^2A\ \le\ \frac{2\pi(1-v)^2}{2-v},\]
with equality for the Kerr holes with $a\le M/\sqrt\gold$.
\end{corollary}

\emph{Earlier results.} Two weaker bounds, in which the comparison hole does not rotate, are known. The first is $M\ge\kappa A/4\pi$. For $\Om_H=0$ it follows from the mass formula of Bardeen, Carter and Hawking \cite{BCH}, as Visser \cite{Vi} noted, under the strong energy condition. Heusler \cite{He} proved it for static spherical holes under the dominant energy condition. The second is $\kappa^2A\le\pi$. Visser \cite{Vi} proved it for static spherical holes and conjectured it for stationary ones. Hayward \cite{Ha} proved both bounds in spherical symmetry under the dominant energy condition, with a surface gravity that is defined locally. Yang \cite{Ya} derived it under the weak energy condition for static holes and for stationary axisymmetric holes with a $t$-$\phi$ reflection symmetry, in coordinates that are assumed to be regular outside the horizon. In \cite{DA} it is proved for a connected horizon in a globally hyperbolic space-time, which is also axisymmetric if the hole rotates, without circularity, under the null convergence condition and a sign condition on the Einstein tensor at the horizon. That paper also contains $M\ge\kappa A/4\pi$ for circular rotating holes under the weak energy condition. Condition \eqref{D} does not imply these energy conditions, although a perfect fluid with $e\ge p\ge0$ satisfies them. The bounds do not contain $\Om_H$, and they are not sharp for $\Om_H\ne0$. Lower bounds for $M$ in terms of $\kappa A$ and $A$, and for rotating holes also in terms of $\Om_HJ$, were conjectured in \cite{YLC,KLY}. To first order in the mass of the matter, and at fixed $A$ and angular momentum, Matuzas \cite{Ma} found that freely orbiting equatorial matter around a Kerr hole lowers $\kappa$. We found no earlier statement of (i), and no earlier version of (ii) or (iii) in which the comparison hole rotates.

For Kerr holes $\kappa A\,\Om_H=4\pi a\kappa$. So the limit value in (i) belongs to the Kerr hole that is hottest for a given ratio $J/M$. That this value is the maximum of $\kappa A\,\Om_H$ among Kerr holes is known: Kleihaus, Kunz and Navarro-L\'erida \cite{KKN} give it in isotropic coordinates. For the golden ratio in this place see also \cite{GO,Tu}. A different bound on the rotation of a black hole in matter, for the linear velocity of the horizon, was conjectured in \cite{HR}.

\emph{What stays open.} The proof uses $p_1+p_2\ge0$ in an essential way. We do not know whether (i)--(iii) hold for matter with negative $p_1+p_2$ under the null energy condition alone. For matter that also moves in the meridional planes Theorem~\ref{thm:noncircular} gives the same bounds under a condition that contains, in addition to the matter tensor, the fluxes of the circulating matter. We do not know whether $e\ge p\ge0$ is sufficient for such a fluid. For a charged hole the bounds hold but are not sharp, and the natural comparison is then with a Kerr--Newman hole.

\subsection{The idea of the proof}\label{sec:idea}
Write the metric as in \eqref{metric} and put $W=Nw$. The proof uses only $W$ and the two functions
\[x=\om+N/w,\qquad y=-\om+N/w ,\]
which are the angular velocities of the two rotating light rays at a point, up to sign. In vacuum, and whenever $p_1+p_2=0$, the function $W$ is harmonic, one can choose coordinates with $W=\rho$, and $(x,y)$ can be compared with Kerr by classical methods. Pressure makes $W$ subharmonic,
\[\Lap W=8\pi e^{2\mu_0}W(p_1+p_2)=:q\ \ge0 ,\]
and no Kerr hole lives over such a $W$. There are four steps.

\emph{Step 1. For fixed $W$ the problem is convex.} Let $\sg=\kappa A/4\pi$. It suffices to bound the functional
\begin{equation}\label{ell}
\ell=\sg\Om_H-\mu\,\frac{M}{\sg}+\nu\,\sg\kappa\qquad(\mu>0,\ \nu\ge0)
\end{equation}
by its largest value on Kerr holes. For fixed $W$ condition \eqref{D} is a convex condition on the pair $(x,y)$, and $\ell$ is an affine function of it. So a maximiser can be recognised by a dual object. This is a second pair of functions $V=(P,Q)$, a Jacobi field along $(x,y)$. We call $(x,y)$ together with $V$ a certificate. We show that every $W$ has exactly one certificate. Let $F(W)$ be the maximum of $\ell$ over $W$.

\emph{Step 2. We vary the pressure.} The derivative of $F$ has the form $dF=-c\int\Xi\,dq$, where the response function $\Xi$ is determined by the certificate and is positive near the axis and the horizon. If $\Xi$ were positive everywhere, removing pressure would always increase $F$, and Kerr would be optimal. We do not know this for a general $W$.

\emph{Step 3. For an optimal pressure a stress tensor vanishes.} Suppose first that there is a distribution $q$ for which $F$ is largest. Moving the matter by the flow of a vector field $X$ does not change $F$ to first order. This says that a trace-free tensor $\mathcal E$, built from $dW$, $d\Xi$ and the certificate, satisfies $\int\ip{\mathcal E}{dX}=0$. The admissible fields $X$ are those that fix the two ends of the horizon and grow at most linearly. This class is just large enough to give $\mathcal E=0$.

\emph{Step 4. A maximum principle removes the pressure.} With $\mathcal E=0$ the equation for the response becomes
\begin{equation}\label{keyineq}
\Lap\Xi\ \le\ \frac{|dW|}{W}\,|d\Xi| ,
\end{equation}
because the remaining terms add up to $-2|V|(|\varpi|-2|\be|)^2$ for two $1$-forms $\varpi,\be$ of the certificate. So $\Xi$ is positive everywhere, the optimal pressure is zero, and the optimal hole is Kerr.

A maximising sequence of distributions could concentrate, or could move away to infinity. The technical part of the paper controls this. We add a small penalty that keeps $W$ away from zero, and we prove bounds for certificates that do not depend on the maximum of $q$. In the limit the products of weakly convergent gradients in $\mathcal E$ are handled by an observation of Delort \cite{De} on vortex sheets.

\emph{Equality.} A hole with equality is a maximiser. It has a Lagrange multiplier, which is again a field $V$, and Steps 2 to 4 apply to this one space-time. So the equality case needs neither a limit nor bounds on certificates, and the matter may reach the axis and the horizon.

\subsection{Organisation}
Section~\ref{sec:setting} reduces Theorem~\ref{main} to a statement on pairs $(x,y)$. Section~\ref{sec:duality} contains the duality and Section~\ref{sec:kerr} the certificates of the Kerr holes. Section~\ref{sec:response} introduces the response function and the stress tensor. Section~\ref{sec:argument} contains Steps 3 and 4 in full, based on two theorems on certificates: existence (Theorem~\ref{thm:exist}) and compactness (Theorem~\ref{thm:compact}). Sections~\ref{sec:interior} to \ref{sec:compact} prove these two theorems. Section~\ref{sec:general} treats matter that touches the axis or the horizon, Section~\ref{sec:equality} the equality cases, and Section~\ref{sec:noncircular} matter that also moves in the meridional planes. Section~\ref{sec:code} describes a test of the identities by computer. Table~\ref{tab} lists the notation that is used in more than one section.

\begin{table}[t]
\small
\begin{tabular}{@{}l@{\quad}p{.55\textwidth}@{\quad}l@{}}
$W=Nw$, $q=\Lap W$, $G=d\ln W$ & area function of the orbits and its Laplacian (the pressure) & \S\ref{sec:setting}\\
$f=N^2$, $\om$, $h=W^3/f^2$ & lapse squared, frame dragging, weight & \S\ref{sec:setting}\\
$x,y=\pm\om+f/W$, $s=x+y$ & the two unknown functions & \S\ref{sec:setting}\\
$a_0,b_0$ & coordinates near the ends of the rod: $a_0=0$ on the rod and $b_0=0$ on the axis & \S\ref{sec:pictures}\\
$\sg$, $\hat\kappa$ & $\kappa A/4\pi$, and the surface gravity as a limit at $p_+$ & \S\ref{sec:setting}\\
$\Phi=(X,Y)$, $V=(P,Q)$, $S=X+Y$ & map and Jacobi field of a certificate & \S\ref{sec:duality}\\
$u,\tau$, $\al,\be,\theta,\varpi$ & length and angle of $V$, components of $d\Phi$ and $\nabla V$ & \S\ref{sec:duality}\\
$\gamma=2u\ch$, $\eta_1=-\gamma$, $\eta_2$ & variations of $\ln f$ and $\om$ in the direction $V$ & \S\ref{sec:duality}\\
$c_+$ & strength of the point source of $V$ at $p_+$; zero if $\nu=0$ & \S\ref{sec:duality}\\
$F(W)$, $k=\sg/\mu$, $\al'=\al+\frac12G$ & maximum of $\ell$ over $W$, two abbreviations & \S\ref{sec:response}\\
$\Xi$, $\Xi_1=\Xi-2u$, $\mathcal E$ & response function and stress tensor & \S\ref{sec:response}\\
$L$, $P_\delta$, $\Pi_K$, $\lambda_K$ & mass of the static pair, penalty, penalised response & \S\ref{sec:argument}\\
$f_0$, $g_1$, $\mathsf h$ & static comparison function and two auxiliary functions & \S\ref{sec:interior}\\
$\Theta$, $\psi$, $\Lambda$ & twist map into the hyperbolic plane & \S\ref{sec:boundary}
\end{tabular}
\caption{Notation}\label{tab}
\end{table}

\section{Reduction to two functions}\label{sec:setting}

\subsection{The space-times}
On the domain outside the holes the metric is
\begin{equation}\label{metric}
-N^2dt^2+w^2(d\phi-\om\,dt)^2+e^{2\mu_0}(d\rho^2+dz^2),\qquad (\rho,z)\in\HH=\{\rho>0\},
\end{equation}
with functions of $(\rho,z)$ and $N,w>0$. (Circularity means that the planes orthogonal to the orbits of $\partial_t,\partial_\phi$ are integrable.) The boundary $\rho=0$ consists of finitely many bounded intervals, one for each horizon, and of the axis. The metric extends to the axis, to the horizons and to their bifurcation circles as a regular metric, except for possible conical singularities on the axis. The components of the matter tensor are bounded, $p_1+p_2$ and $j$ are $O(r^{-3-p})$ at infinity for some $p>0$, and $N^2=1-2M/r+O(r^{-1-p})$, $\om=O(r^{-2-p})$ with derivatives. Section~\ref{sec:class} states these conditions as inequalities. Coordinates are fixed as follows. Put
\[W=Nw .\]
Then $W>0$ in $\HH$ and $W=0$ on $\rho=0$. By a conformal map of $\HH$ and a dilation we arrange that $W/\rho\to1$ at infinity and that the chosen hole is the \emph{rod} $I=\{\rho=0,|z|<1\}$. Its end points $p_\pm=(0,\pm1)$ are the \emph{poles}. If there is a pole without a conical singularity we choose the orientation such that $p_+$ is one. A dilation changes all lengths by the same factor, and the statements of Theorem~\ref{main} are invariant.

In all of the paper $\Lap$, $\Div$, $d$, $|\cdot|$ refer to the flat metric $d\rho^2+dz^2$. We write $r$ for the distance to the origin, $f=N^2$ and $G=d\ln W$, and
\[\LW v=W^{-1}\Div(W\,dv),\qquad x=\om+\frac fW,\qquad y=-\om+\frac fW,\qquad s=x+y=\frac{2f}W .\]
Let $n$ be the unit normal of the slices $t={}$const and $\hat\phi$ the unit vector along $\partial_\phi$. Then $e+p_\phi\pm2j=T(n\pm\hat\phi,n\pm\hat\phi)$ for the sign convention $j=T(n,\hat\phi)$. Einstein's equations contain the three identities
\begin{equation}\label{field}
\begin{gathered}
a:=\LW x-\frac{2|dx|^2}{s}=8\pi e^{2\mu_0}\frac Nw\,(e+p_\phi+2j),\\
b:=\LW y-\frac{2|dy|^2}{s}=8\pi e^{2\mu_0}\frac Nw\,(e+p_\phi-2j),\\
q:=\Lap W=8\pi e^{2\mu_0}W(p_1+p_2).
\end{gathered}
\end{equation}
So condition \eqref{D} is equivalent to
\begin{equation}\label{Dab}
q\ge0,\qquad a\ge0,\quad b\ge0,\qquad ab\ \ge\ \Big(\frac{s\,q}{2W}\Big)^2 .
\end{equation}
These are the only consequences of Einstein's equations that we use.

\emph{Proof of \eqref{field}.} Let $h_{ab}$, $a,b\in\{t,\phi\}$, be the metric of the orbits. The components of the Ricci tensor along the orbits are
\[R_{ab}=-\tfrac12e^{-2\mu_0}\big[W^{-1}\Div(W\,dh_{ab})-h^{cd}\,dh_{ac}\cdot dh_{bd}\big].\]
Fix a point and let $k=\partial_t+x_0\partial_\phi$, $l=\partial_t-y_0\partial_\phi$ with the values $x_0,y_0$ of $x,y$ there. These are null vectors at this point, and $k=N(n+\hat\phi)$. As functions near the point, $h(k,k)=w^2(x_0-x)(x_0+y)$ and $h(k,l)=-\frac14w^2s^2+w^2(x_0-\om)(-y_0-\om)$. So at the point
\begin{align*}
h(k,l)&=-\tfrac12w^2s^2, & dh(k,k)&=-w^2s\,dx,\\
dh(k,l)&=-\tfrac12s\,(s\,dw^2+w^2ds), & W^{-1}\Div(W\,dh(k,k))&=-w^2s\LW x-2s\,dw^2\cdot dx-2w^2dx\cdot dy .
\end{align*}
The quadratic term is $\frac{2}{h(k,l)}\,dh(k,k)\cdot dh(k,l)=-2(s\,dw^2+w^2ds)\cdot dx$. Since $ds=dx+dy$, we get $R(k,k)=\frac12e^{-2\mu_0}w^2(s\LW x-2|dx|^2)=e^{-2\mu_0}W\,a$. By Einstein's equations $R(k,k)=8\pi T(k,k)=8\pi N^2(e+p_\phi+2j)$. This is the first equation, and the second one follows in the same way with $l$. As $h^{ab}dh_{ab}=2\,d\ln W$, the trace is $h^{ab}R_{ab}=-e^{-2\mu_0}\Lap W/W$, and by Einstein's equations it is $-8\pi(p_1+p_2)$.\qed

\begin{lemma}\label{lem:fluid}
For a perfect fluid on circular orbits, with rest energy density $e_0$ and pressure $p_0$, condition \eqref{D} holds if and only if $e_0\ge p_0\ge0$.
\end{lemma}
\begin{proof}
Let the fluid have the velocity $\beta_0\in(-1,1)$ relative to the observers $n$ and put $g^2=(1-\beta_0^2)^{-1}$. Then $p_1=p_2=p_0$ and $T(n\pm\hat\phi,n\pm\hat\phi)=(e_0+p_0)g^2(1\mp\beta_0)^2$. The product of the two numbers is $(e_0+p_0)^2$. So \eqref{D} says $p_0\ge0$, $e_0+p_0\ge0$ and $e_0+p_0\ge2p_0$.
\end{proof}

It is often better to use the scalar form of these equations. With
\[h:=\frac{W^3}{f^2}=\frac{w^3}{N}\]
one has, for any functions $f>0$ and $\om$,
\begin{equation}\label{scalarab}
W(a+b)=s\big[\Div(W\,d\ln f)-q-h|d\om|^2\big],\qquad W(a-b)=\frac{2f^2}{W^2}\,\Div(h\,d\om).
\end{equation}

\subsection{Pictures of the boundary}\label{sec:pictures}
Functions on $\HH$ near $\rho=0$ are best seen as symmetric functions in higher dimensions.
\begin{itemize}[leftmargin=1.6em]
\item Near a point of the axis we use $(z,\eta)\in\R\times\R^2$ with $|\eta|=\rho$.
\item Near an inner point of a rod we use $(z,\xi)\in\R\times\R^2$ with $|\xi|=\rho$.
\item Near the end $p_+$ of the rod we use $(\xi,\eta)\in\R^2\times\R^2$, where $a_0=|\xi|$ and $b_0=|\eta|$ are given by
\begin{equation}\label{KS}
z-1+i\rho=\tfrac12(a_0+ib_0)^2,\qquad\text{so}\quad \rho=a_0b_0,\quad a_0^2=R+z-1,\quad b_0^2=R-(z-1).
\end{equation}
At the other ends of rods we use the mirror image or a translate. The rod is $\{a_0=0\}$ and the axis is $\{b_0=0\}$.
\end{itemize}
We also write $a_0=\rho$ near inner points of a rod and $b_0=\rho$ near points of the axis. The map \eqref{KS} is conformal, and a function that is invariant under the rotations satisfies
\begin{equation}\label{pictureLap}
\Lap^{\rm pict}v=\frac1\rho\Div(\rho\,dv)
\end{equation}
with all quantities on the right computed in the coordinates of the picture, $(z,\rho)$ or $(a_0,b_0)$. The change from $(z,\rho)$ to $(a_0,b_0)$ multiplies the right side by $2R$. In \eqref{KS} the end of a rod is an ordinary point of the axis $\{\eta=0\}$ in $\R^4$, and the rod is not singular at all. This observation will replace a separate analysis at the poles. If a factor $\R^2$ is replaced by $\R^4$ or $\R^6$ we speak of the picture with $\eta\in\R^4$, and so on. The operator $\Div(\rho\,b_0^2\,dv)$, for example, belongs to $\eta\in\R^4$. We call a function \emph{regular} in a picture if it is $C^1$ there.

\begin{definition}\label{def:regular}
Let $G_0$ be the Green operator of $-\Lap$ in $\HH$ with zero boundary values. A function $q\ge0$ is \emph{admissible} if it is bounded, has compact support in $\HH$ and $W=\rho-G_0q>0$ in $\HH$. For admissible $q$ the class $D(W)$ consists of the pairs $(x,y)$ over $W$, that is, of functions $f>0$ and $\om$, that satisfy \eqref{Dab} and are regular in the following sense. There is a finite union of disjoint bounded closed intervals of $\{\rho=0\}$, the rods, one of which is $I$, such that:
\begin{itemize}[leftmargin=1.6em]
\item near the axis $\ln f$ is regular, and $\om$ is regular with $\eta\in\R^4$;
\item near the $i$-th rod and its ends $\ln(f/a_0^2)$ is regular, and $\om=\Om_i+a_0^2\chi$ with a constant $\Om_i$ and a function $\chi$ that is regular with $\xi\in\R^4$, $\eta\in\R^4$;
\item at infinity $f=1-2M/r+O(r^{-1-p})$ and $\om=O(r^{-2-p})$ for some $p>0$, and the first derivatives are smaller by a factor $O(r^{-1})$.
\end{itemize}
The number $M$ is the \emph{mass} of the pair, and $\Om$, the value of $\om$ on $I$, is its \emph{angular velocity}.
\end{definition}

For a space-time as above these conditions express that the metric is regular at the axis, at the horizons and at the bifurcation circles, and $M$ is the total mass. Until Section~\ref{sec:general} we assume that $q$ is admissible, that is, that $p_1+p_2$ is bounded and vanishes near $\rho=0$ and near infinity. The rest of the matter is not restricted in this way.

\subsection{Surface gravity and area}
Put
\begin{equation}\label{sigma}
\sg:=\tfrac12\int_I\partial_\rho W\,dz,\qquad
\hat\kappa:=\tfrac12\lim_{(\rho,z)\to p_+}\frac{\rho\,s}{a_0^2},\qquad a_0^2=R+z-1,\quad R=|(\rho,z)-p_+| .
\end{equation}
The number $\sg$ depends only on $W$. The functional $\hat\kappa$ is linear in $(x,y)$ and does not depend on $W$.

\begin{lemma}
In a space-time, $\sg=\kappa A/4\pi$, and $\hat\kappa=\kappa$ if there is no conical singularity at $p_+$.
\end{lemma}
\begin{proof}
On the horizon $\kappa=e^{-\mu_0}\partial_\rho N$ and $A=2\pi\int_Iwe^{\mu_0}dz$. So $\kappa A=2\pi\int_Iw\,\partial_\rho N\,dz=2\pi\int_I\partial_\rho W\,dz$. At the pole let $n_1$ and $n_2$ be the proper distances to the horizon and to the axis in the meridional surface. To leading order $N=\kappa n_1$, $w=n_2$ and $W=\kappa n_1n_2$. The coordinate $z-1+i\rho$ is to leading order a constant multiple $c$ of $(n_1+in_2)^2$, so $\rho=2cn_1n_2$ and $R+z-1=2cn_1^2$. Hence $\frac12\rho s/(R+z-1)=(\rho/W)f/(R+z-1)\to(2c/\kappa)\,\kappa^2/2c=\kappa$.
\end{proof}

\subsection{The Kerr holes and the reduction}\label{sec:reduction}
For $W=\rho$ the rod has $\sg=1$, and the Kerr holes over $\rho$ form a family $\Phi_m$, $m\ge1$, with $M=m$, $a=\sqrt{m^2-1}$ and
\begin{equation}\label{kerrcurve}
\Om=\hat\Om(m):=\frac1{2m}\sqrt{\frac{m-1}{m+1}},\qquad \kappa=\hat k(m):=\frac1{2m(m+1)}.
\end{equation}
For a general Kerr hole $m=M/\sg$, and $\hat\Om,\hat k$ are the values of $\sg\Om_H$ and $\sg\kappa$. On $(1,\gold)$
\begin{equation}\label{slopes}
\hat\Om'=\hat\Om\,\frac{1+m-m^2}{m(m^2-1)}>0,\qquad
-\frac{\hat k'}{\hat\Om'}=\frac{(2m+1)(m^2-1)^{1/2}}{(m+1)(1+m-m^2)} .
\end{equation}
The first function decreases, because $\hat\Om/(m(m^2-1))=\frac12m^{-2}(m-1)^{-1/2}(m+1)^{-3/2}$ and $1+m-m^2$ both decrease. The second function increases, because $\frac{2m+1}{m+1}$, $(m^2-1)^{1/2}$ and $\frac1{1+m-m^2}$ increase. So on the slow arc $1\le m\le\gold$ the function $\hat\Om$ increases, is concave, and reaches its largest value $\hat\Om(\gold)=\frac12\gold^{-5/2}$, and $\hat k$ is a concave decreasing function of $\hat\Om$. The Kerr hole $K$ of Theorem~\ref{main} is the point of this arc with $\hat\Om(m)=\sg\Om_H$.

\begin{theorem}\label{thm:reduced}
Let $q$ be admissible, $\mu>0$ and $\nu\ge0$. Every pair in $D(W)$ satisfies
\begin{equation}\label{goal}
\sg\Om-\mu\frac M\sg+\nu\sg\hat\kappa\ \le\ F_0:=\max_{1\le m\le\gold}\big[\hat\Om(m)-\mu m+\nu\hat k(m)\big].
\end{equation}
\end{theorem}

\begin{proof}[Theorem~\ref{thm:reduced} implies parts \textup{(i)--(iii)} of Theorem~\ref{main} for admissible $q$]
Put $o=\sg\Om_H$. Take $\nu=0$. Then $o\le\mu M/\sg+\max_m[\hat\Om(m)-\mu m]$ for all $\mu>0$. For $\mu\to0$ this gives $o\le\hat\Om(\gold)$, which is (i). Let $\hat\Om(m_0)=o$, $m_0\le\gold$. If $1<m_0<\gold$ take $\mu=\hat\Om'(m_0)$. By concavity the maximum is attained at $m_0$, and $M/\sg\ge m_0$. For $m_0=1$ let $\mu\to\infty$, and for $m_0=\gold$ let $\mu=\hat\Om'(m)$ with $m\uparrow\gold$. This is (ii). For (iii) let $\mu\to0$ first: $o+\nu\sg\kappa\le\max_m[\hat\Om+\nu\hat k]$ for all $\nu\ge0$. If $1<m_0<\gold$ take $\nu=-(\hat\Om'/\hat k')(m_0)$. By the concavity of $\hat k$ as a function of $\hat\Om$ the maximum is attained at $m_0$, so $\sg\kappa\le\hat k(m_0)=\sg\kappa_K$. For $m_0=1$ divide by $\nu\to\infty$. For $m_0=\gold$ use $\sg\kappa\le\hat k(m)+(\hat\Om(m)-o)/\nu\le\hat k(m)$ with $\nu=-(\hat\Om'/\hat k')(m)$ and $m\uparrow\gold$. Finally $A=4\pi\sg/\kappa\ge4\pi\sg/\kappa_K=A_K$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:horizon}]
Put $c=\Om_H(A/4\pi)^{1/2}$ and $t=\kappa(A/4\pi)^{1/2}$. Then $\sg\Om_H=ct$, $\sg\kappa=t^2$ and $v=2c^2$. On Kerr holes $v=1-1/m$ and $t=Y(c):=(1-2c^2)/(2(1-c^2)^{1/2})$, a decreasing function, and $cY(c)=\hat\Om(m)$ increases for $v\le1-1/\gold=\gold^{-2}$. Let $c'$ be the value for $K$, so $c'Y(c')=ct$. By (iii) $t\le Y(c')$. If $t>Y(c)$, then $c'Y(c')>cY(c)$, so $c'>c$ and $t\le Y(c')<Y(c)$, a contradiction. So $t\le Y(c)$, which is the claim.
\end{proof}

\section{Certificates and duality}\label{sec:duality}

From now on $\mu>0$ and $\nu\ge0$ are fixed, $q$ is admissible, and $\ell(x,y)$ denotes the left side of \eqref{goal}. The number $\ell$ is an affine function of $(x,y)$ over the fixed $W$, because $\om=(x-y)/2$ and $f=W(x+y)/2$.

\subsection{Convexity}
The functions $Wa$ and $Wb$ are concave in $(x,y)$ for fixed $W$. Indeed $W\LW x$ is linear, and $|dx|^2/s$ is jointly convex in $(dx,s)$ for $s>0$. By the inequality of the arithmetic and geometric mean, \eqref{Dab} says that
\begin{equation}\label{AMGM}
\xi_0\,Wa+\zeta_0\,Wb\ \ge\ q\,s\,\sqrt{\xi_0\zeta_0}\qquad\text{for all }\xi_0,\zeta_0\ge0 .
\end{equation}
Hence a convex combination of two pairs that satisfy \eqref{Dab} satisfies it again. The multipliers $\xi_0,\zeta_0$ lead to the dual problem. At a maximiser they are given by a vector field $V$ along the map $(x,y)$.

\subsection{Geometry of the target}
We regard $\Phi=(X,Y)$ as a map into the surface $\{S=X+Y>0\}$ with the Lorentzian metric $dX\,dY/S^2$. It has constant curvature, and its Killing fields are spanned by $(1,-1)$, $(X,Y)$ and $(X^2,-Y^2)$. For vector fields along $\Phi$ put $\ip vv=v^xv^y/S^2$. We use fields $V=(P,Q)$ with $P,Q<0$ and write
\begin{equation}\label{utau}
u=\frac{\sqrt{PQ}}S>0,\qquad e^{2\tau}=\frac PQ,\qquad \hat V=-S(e^\tau,e^{-\tau}),\quad \hat N=-S(e^\tau,-e^{-\tau}),
\end{equation}
so that $V=u\hat V$, $\ip{\hat V}{\hat V}=1$, $\ip{\hat N}{\hat N}=-1$, $\ip{\hat V}{\hat N}=0$. The $1$-forms $\al,\be,\theta,\varpi$ on $\HH$ are defined by
\begin{equation}\label{frame}
d\Phi=\al\hat V+\be\hat N,\qquad \nabla V=u\,(\theta\hat V+\varpi\hat N).
\end{equation}
Explicitly, $dX/S=-e^\tau(\al+\be)$, $dY/S=-e^{-\tau}(\al-\be)$, $\theta=d\ln u$ and $\varpi=d\tau+2(\sh\,\al+\ch\,\be)$, and
\begin{equation}\label{dS}
d\ln S=-2(\ch\,\al+\sh\,\be),\qquad \frac{d\om}S=-(\sh\,\al+\ch\,\be).
\end{equation}
The variations of $\ln f$ and $\om$ in the direction $V$ are
\begin{equation}\label{etas}
\eta_1=\frac{P+Q}S=-2u\ch,\qquad \eta_2=\frac{P-Q}2=-2u\sh\,\frac fW .
\end{equation}
We put $\gamma=-\eta_1>0$. Then $|\eta_2|W/f=\gamma|\tanh\tau|\le\gamma$.

\begin{definition}\label{def:cert}
A \emph{certificate} over $W$ is a pair $\Phi=(X,Y)\in D(W)$ with the single rod $I$, together with $V=(P,Q)$, $P,Q<0$, such that in $\HH$
\begin{gather}
\Div(W\,d\ln f)=h|d\om|^2+q(1+\ch),\qquad \Div(h\,d\om)=\tfrac Wf\,q\sh,\label{e12}\\
\Div(W\,d\eta_1)=2h\,(d\om\cdot d\eta_2-\eta_1|d\om|^2)-2q\,u\sinh^2\tau,\quad \Div\big(h(d\eta_2-2\eta_1d\om)\big)=0,\label{e34}
\end{gather}
and such that the following boundary conditions hold.
\begin{itemize}[leftmargin=1.6em]
\item On the axis $\eta_1$ is regular, and $\eta_2$ is regular with $\eta\in\R^4$. Near the rod and the pole $p_-$, $\eta_1$ is regular and $\eta_2=a_0^2\chi'$ with $\chi'$ regular for $\xi,\eta\in\R^4$.
\item At infinity $\eta_1=-1-2v_1/r+O(r^{-1-p})$ and $\eta_2=O(r^{-2-p})$, with derivatives.
\item The flux through the rod is $\displaystyle -\tfrac12\int_Ih\,(\partial_\rho\eta_2-2\eta_1\partial_\rho\om)\,dz=\frac{2\sg^2}\mu .$
\item At the pole $p_+$ let $\tilde W$ be the harmonic conjugate of $W$ with $\tilde W(p_+)=0$ and $\partial_z\tilde W=\partial_\rho W$ on $\{\rho=0\}$, and let $\partial_{\tilde W}$ be the coordinate field of the conformal coordinate $\zeta=\tilde W+iW$. Then
\[(\eta_1,\eta_2)+c_+\,\partial_{\tilde W}(\ln f,\om),\qquad c_+:=\frac{2\nu\sg^2\hat\kappa}\mu ,\]
is regular in the sense of the first item. For $\nu=0$ there is no singularity at $p_+$.
\end{itemize}
\end{definition}

The equations have a geometric meaning. By \eqref{scalarab} the first line says $a=\frac q{2W}Se^\tau$, $b=\frac q{2W}Se^{-\tau}$, or
\begin{equation}\label{E1}
\LW\Phi=-\frac q{2W}\,\hat V ,
\end{equation}
where the left side is the tension field of $\Phi$ with the weight $W$. This is the case of equality in \eqref{Dab}, with multipliers in the ratio $\xi_0:\zeta_0=Q:P$. The second line is the Jacobi equation for $V$ along $\Phi$, that is, $a'(V)=2Pa/S$ and $b'(V)=2Qb/S$ for the linearisations of $a$ and $b$. In particular $\partial_{\tilde W}$ of a solution is a Jacobi field where $q=0$, since $W$ is invariant. Near $p_+$ the function $\ln f-\ln(|\zeta|+\tilde W)$ is regular. There is no matter near $p_+$, so by elliptic regularity it is smooth in the picture, and by symmetry its gradient vanishes at the origin. So $\partial_{\tilde W}\ln f=1/|\zeta|+O(1)$ and
\begin{equation}\label{poleu}
\gamma=\frac{c_+}{|\zeta|}+O(1).
\end{equation}
The number $c_+$ is the strength of a point source at the origin of the picture $\R^4$. This is natural, since $\hat\kappa$ is the value of a function at that point.

\subsection{Duality}
For two variations $(\eta_1,\eta_2)$ and $(\lambda,o)$ of $(\ln f,\om)$ let
\begin{equation}\label{current}
c=\tfrac14\Big\{W(\eta_1d\lambda-\lambda\,d\eta_1)-\eta_2\,h(do-2\lambda\,d\om)+o\,h(d\eta_2-2\eta_1d\om)\Big\} .
\end{equation}
This is $W(\ip V{\nabla v}-\ip{\nabla V}v)$ for the fields $V,v$ along $\Phi$ that belong to the variations.

\begin{lemma}[Duality]\label{lem:duality}
Let $(\Phi,V)$ be a certificate over $W$ and let $(x,y)\in D(W)$, with any number of rods. Then
\begin{equation}\label{dual}
\begin{aligned}
\frac{2\sg}\mu\big(\ell(x,y)-\ell(\Phi)\big)=&-\int_\HH\big[\xi_0Wa+\zeta_0Wb-qs\sqrt{\xi_0\zeta_0}\big]\\
&-2\int_\HH Ws\Big[\xi_0\Big|\frac{dx}s-\frac{dX}S\Big|^2+\zeta_0\Big|\frac{dy}s-\frac{dY}S\Big|^2\Big]
\end{aligned}
\end{equation}
with $\xi_0=-Q/S^2$, $\zeta_0=-P/S^2$ and the functions $a,b$ of $(x,y)$. Both integrands are nonnegative, so $\ell(x,y)\le\ell(\Phi)$. Equality holds only for $(x,y)=\Phi$.
\end{lemma}
\begin{proof}
Put $v=(x-X,y-Y)$. The identity
\[\frac{|dx|^2}s=\frac{|dX|^2}S+\frac{2dX\cdot(dx-dX)}S-\frac{|dX|^2(s-S)}{S^2}+s\Big|\frac{dx}s-\frac{dX}S\Big|^2\]
shows that $a(x,y)=a(\Phi)+a'(v)-2s|dx/s-dX/S|^2$, where $a'$ is the linearisation, and similarly for $b$. By \eqref{E1}, $Qa(\Phi)=Pb(\Phi)=-\frac q{2W}uS^2$. The covariant linearisation is $\mathcal J v=(a'(v)-2a(\Phi)v^x/S,\;b'(v)-2b(\Phi)v^y/S)$, so
\[\xi_0a'(v)+\zeta_0b'(v)=-2\ip V{\mathcal Jv}-\frac2{S^3}(Qa(\Phi)v^x+Pb(\Phi)v^y)=-2\ip V{\mathcal Jv}+\frac{q\,u}{W}\,\frac{s-S}S .\]
Since $\sqrt{\xi_0\zeta_0}=u/S$ and $\xi_0a(\Phi)+\zeta_0b(\Phi)=qu/W$, the terms with $q$ cancel and
\[\xi_0Wa+\zeta_0Wb-qs\sqrt{\xi_0\zeta_0}=-2W\ip V{\mathcal Jv}-2Ws\Big[\xi_0\Big|\frac{dx}s-\frac{dX}S\Big|^2+\zeta_0\Big|\frac{dy}s-\frac{dY}S\Big|^2\Big].\]
Because $\mathcal JV=0$ we have $W\ip V{\mathcal Jv}=\Div c$ with $\lambda=(s-S)/S$ and $o=\om(x,y)-\om(\Phi)$. So \eqref{dual} follows if the outward flux of $2c$ through the boundary is $\frac{2\sg}\mu(\ell(x,y)-\ell(\Phi))$. We write $\delta\Om$, $\delta M$, $\delta\hat\kappa$ for the differences of the parameters.

\emph{Rod.} Here $\lambda$ and $\eta_1$ are regular, $W=0$, $\eta_2=O(\rho^2)$, $h=O(1/\rho)$ and $o=\delta\Om+O(\rho^2)$. Only the last term of \eqref{current} contributes, and it gives $\frac12\delta\Om\int_I(-h)(\partial_\rho\eta_2-2\eta_1\partial_\rho\om)dz=\frac{2\sg^2}\mu\delta\Om$. \emph{Axis and other rods.} On the axis $h=O(\rho^3)$ and $W=O(\rho)$, and all other quantities are bounded. On another rod of $(x,y)$ the certificate has its axis, $f(x,y)$ vanishes, and $\lambda$ tends to $-1$ and is Lipschitz there, also at the ends of this rod. There is no contribution. \emph{Infinity.} $\eta_1\to-1$ and $\lambda=-2\delta M/r+O(r^{-1-p})$ give $\frac12\int_0^\pi r\sin\vartheta\cdot(-2\delta M/r^2)\,r\,d\vartheta=-2\delta M$. The other terms tend to zero. \emph{Pole $p_-$.} All terms are bounded by $C|\zeta|^{-1/2}$ on arcs of length $O(|\zeta|)$. \emph{Pole $p_+$.} On the arc $|\zeta|=\epsilon$ we have $W=\epsilon\sin\vartheta$, $\lambda\to\delta\hat\kappa/\hat\kappa$ with derivative $O(\epsilon^{-1/2})$, and $\eta_1=-c_+/\epsilon+O(1)$, $\partial_\epsilon\eta_1=c_+/\epsilon^2+O(\epsilon^{-3/2})$. The outward normal is $-\partial_\epsilon$. So the first term of \eqref{current} contributes $\frac12\frac{\delta\hat\kappa}{\hat\kappa}\frac{c_+}{\epsilon^2}\int_0^\pi\epsilon\sin\vartheta\,\epsilon\,d\vartheta=c_+\delta\hat\kappa/\hat\kappa=\frac{2\nu\sg^2}\mu\delta\hat\kappa$. In the other terms $h=O(b_0^3/a_0)$, $\eta_2=O(a_0^2/\epsilon)$ and the radial derivatives of $\om$ and $o$ are $O(a_0^2/\epsilon)$, so their contribution is $O(\epsilon)$. The sum of all fluxes is $\frac{2\sg}\mu(\ell(x,y)-\ell(\Phi))$.

The first integrand in \eqref{dual} is nonnegative by \eqref{AMGM}. In the case of equality $dx/s=dX/S$ and $dy/s=dY/S$. Adding these we get $d\ln s=d\ln S$, and $s=S$ because $s/S\to1$ at infinity. Then $dx=dX$, and $x-X=\om(x,y)-\om(\Phi)\to0$ at infinity. So $(x,y)=\Phi$.
\end{proof}

So the map $\Phi$ of a certificate is the unique maximiser of $\ell$ on $D(W)$. If a certificate over $W$ exists we write
\[F(W):=\max_{D(W)}\ell=\ell(\Phi).\]

\subsection{Comparison of Jacobi fields}
\begin{lemma}\label{lem:comparison}
Let $V=(P,Q)$ be the field of a certificate and let $v$ be a Jacobi field along $\Phi$. Then $\pi_1=v^x/P$ and $\pi_2=v^y/Q$ satisfy
\begin{equation}\label{coop}
\LW\pi_1+B_1\cdot d\pi_1=-\frac{2|dX|^2}{S^2}\frac QP(\pi_2-\pi_1),\qquad B_1=2d\ln\gamma+2d\ln(1+\tanh\tau)-\frac{4d\om}S,
\end{equation}
and the equation with $(X,P,1)$ and $(Y,Q,2)$ exchanged. If $v$ is regular in the sense of Definition~\ref{def:cert}, vanishes on the rod, and $\pi_1,\pi_2\to0$ at infinity, then $v=0$. In particular $V$ is determined by $\Phi$.
\end{lemma}
\begin{proof}
The Jacobi equation for $v$ reads $\LW v^x-4\frac{dX\cdot dv^x}S+2\frac{|dX|^2}{S^2}(v^x+v^y)=\frac{2a}Sv^x$. Insert $v^x=P\pi_1$, $v^y=Q\pi_2$ and subtract $\pi_1$ times the same equation for $V$. This gives \eqref{coop} with $B_1=2d\ln P-4dX/S$. The stated form follows from $-P=\frac12\gamma S(1+\tanh\tau)$ and $dX/S=\frac12d\ln S+d\om/S$. Since $P,Q<0$, the function $\pi=\max(\pi_1,\pi_2,0)$ satisfies $\LW\pi+B\cdot d\pi\ge0$ with $B$ equal to $B_1$ or $B_2$. In the pictures $B$ is locally bounded, except at $p_+$ if $\nu>0$. In that case $\pi_1,\pi_2\to0$ at $p_+$, because $v$ is regular there and $V$ is not. A bounded subsolution extends across the axis, the rod and $p_-$, and for $\nu=0$ across $p_+$, because these sets have capacity zero in the pictures. By the maximum principle $\pi=0$. The same holds for $-v$. The difference of two fields $V$ over the same $\Phi$ is such a $v$, because $c_+$ depends on $\Phi$ only.
\end{proof}

\section{The certificates of the Kerr holes}\label{sec:kerr}

\begin{proposition}\label{prop:kerr}
Let $m_0\in(1,\gold)$ be a point where $\hat\Om(m)-\mu m+\nu\hat k(m)$ is largest on $[1,\gold]$. Then $\Phi_{m_0}$ is the map of a certificate over $W=\rho$. Consequently $F(\rho)=F_0$, the number in \eqref{goal}, and $m_0$ is unique.
\end{proposition}
Such a point exists. At $m=1$ the derivative of the function is $+\infty$, and at $m=\gold$ it is $-\mu+\nu\hat k'(\gold)<0$.
\begin{proof}
Since $q=0$, the map $\Phi_m$ satisfies \eqref{e12}, and derivatives of families of solutions are Jacobi fields. We use two of them. The first is
\[V_1:=-\Phi_{m}+\frac{\hat\Om(m)}{\hat\Om'(m)}\,\partial_m\Phi_m,\qquad m\in(1,\gold).\]
Multiplication of $\Phi$ by a constant is an isometry of the target, so $V_1$ is a Jacobi field. Its component $\eta_2$ is $-\om+(\hat\Om/\hat\Om')\partial_m\om$. It vanishes on the rod, and $\eta_1\to-1$, $\eta_2\to0$ at infinity.

\emph{The components of $V_1$ are negative.} For $m\to1$ we have $\hat\Om/\hat\Om'\to0$ and $V_1\to-\Phi_1$, whose components are $-S/2$. Let $m$ increase. Near $\{\rho=0\}$ and near infinity $W|\eta_2|/f\le\frac12\gamma$ holds uniformly for nearby parameters as long as $\gamma$ has a positive lower bound there. Suppose that $P,Q\le0$ at some parameter. In the interior $-P\ge0$ satisfies
\[\LW(-P)-\tfrac4SdX\cdot d(-P)+\tfrac{2|dX|^2}{S^2}(-P)=-\tfrac{2|dX|^2}{S^2}(-Q)\le0,\]
and similarly for $-Q$. By the strong maximum principle each of $P,Q$ is negative or vanishes identically, and the latter is excluded by the values at infinity. Near $\rho=0$ the function $\gamma\ge0$ is positive up to the boundary by Lemma~\ref{lem:harnack} below, whose proof uses only \eqref{e12}, \eqref{e34} with $q=0$ and $|\eta_2|W/f\le\gamma$. So the set of parameters with $P,Q<0$ is open and closed in $(1,\gold)$.

The second field moves one end of the rod. Let $\Phi^t$ be the Kerr hole over $\rho$ with the rod $\{-1\le z\le1+t\}$ and with the same angular velocity as $\Phi_{m_0}$, and let $V_2:=\partial_t\Phi^t|_{t=0}$. It is a Jacobi field with $\eta_2=0$ on the open rod, and $V_2/S\to0$ at infinity. Near $z=1$ the family differs from the translation of $\Phi_{m_0}$ by regular functions, so $V_2+\partial_z\Phi_{m_0}$ is regular at $p_+$. At $p_-$ it is regular. The quotients $\pi_1,\pi_2$ of the components of $V_2$ and $V_1$ satisfy \eqref{coop}. They tend to $+\infty$ at $p_+$ and to $0$ at infinity. The argument of Lemma~\ref{lem:comparison}, applied to $\min(\pi_1,\pi_2,0)$, shows $\pi_1,\pi_2\ge0$.

Put $V:=V_1+c_+V_2$ with $c_+=2\nu\hat\kappa/\mu$, $\hat\kappa=\hat k(m_0)$. Then $P,Q<0$. All conditions of Definition~\ref{def:cert} hold, with $\tilde W=z-1$, except possibly the value of the flux. Let $j_0$ be the left side of the flux condition. The boundary computation in the proof of Lemma~\ref{lem:duality}, applied to $V$ and the Jacobi field $\partial_m\Phi_m$ at $m_0$, gives
\[j_0\,\hat\Om'(m_0)-2+c_+\frac{\hat k'(m_0)}{\hat k(m_0)}=0 .\]
Since $\hat\Om'(m_0)-\mu+\nu\hat k'(m_0)=0$, this is $j_0\hat\Om'(m_0)=\frac2\mu(\mu-\nu\hat k'(m_0))=\frac2\mu\hat\Om'(m_0)$, so $j_0=2/\mu=2\sg^2/\mu$. So $(\Phi_{m_0},V)$ is a certificate, and $F(\rho)=\ell(\Phi_{m_0})=F_0$ by Lemma~\ref{lem:duality}. Two points $m_0$ would give two maximisers in $D(\rho)$.
\end{proof}

Theorem~\ref{thm:reduced} is therefore the statement
\begin{equation}\label{FF}
F(W)\le F(\rho)\qquad\text{for every admissible }q .
\end{equation}

\section{The response function and the stress tensor}\label{sec:response}

Let $(\Phi,V)$ be a certificate over $W$. We put
\[k=\frac\sg\mu,\qquad \al'=\al+\tfrac12G,\qquad C_I=2k\Big(\Om+\frac{\mu M}{\sg^2}+\nu\hat\kappa\Big)>0 .\]

\subsection{Frame equations}
The equations $\LW\Phi=-\frac q{2W}\hat V$ and $\mathcal JV=0$ become, in the frame \eqref{frame},
\begin{equation}\label{frameeq}
\begin{aligned}
\Div(W\al')&=-W\be\cdot\varpi, & \Div(W\be)&=-W\al\cdot\varpi,\\
\Div(W\varpi)&=-W(2\theta\cdot\varpi+4\al\cdot\be), & \Div(W\theta)&=-W(|\theta|^2+|\varpi|^2+4|\be|^2),
\end{aligned}
\end{equation}
and, because $d\Phi$ is closed and the target has constant curvature, $d\al'=d\al=\be\wedge\varpi$, $d\be=\al\wedge\varpi$, $d\varpi=4\,\al\wedge\be$, $d\theta=0$. In \eqref{frameeq} the density $q$ occurs only in $G$. It has cancelled in the first equation, because $\Div(W\al)=-W\be\cdot\varpi-\frac q2$ and $\Div(\frac12WG)=\frac q2$. To see all this, note that \eqref{frame} gives $\nabla\hat V=\varpi\hat N$ and $\nabla\hat N=\varpi\hat V$ along $\Phi$. So the components of $W^{-1}\nabla_a(W\,d\Phi_a)=-\frac q{2W}\hat V$ are the first two equations. The curvature of the target has the absolute value $4$, and the Jacobi equation is $W^{-1}\nabla_a(W\,\nabla_aV)=-4u\,(|\be|^2\hat V+\al\cdot\be\,\hat N)$. Its components are the last two equations. The equations for $d\al$ and $d\be$ say that $\nabla_a d\Phi_b$ is symmetric, and those for $d\varpi$ and $d\theta$ say that $\nabla_a\nabla_bV-\nabla_b\nabla_aV$ is the curvature term. The last equation of \eqref{frameeq} gives
\begin{equation}\label{superu}
-\Div(W\,du)=Wu(|\varpi|^2+4|\be|^2)\ge0 .
\end{equation}
So $u$ is a supersolution. Its boundary value at infinity is $\frac12$ and it is regular or tends to $+\infty$ on $\{\rho=0\}$, so $u\ge\frac12$ in $\HH$.

\subsection{The response function}
Let $\Xi$ be the solution of
\begin{equation}\label{Xi}
\Lap\Xi=-4u\,\al'\cdot\theta-2u\big(|\varpi-\be|^2+3|\be|^2\big)
\end{equation}
with the boundary values
\begin{equation}\label{Xibdry}
\Xi=4u\ \text{ on the axis},\qquad \Xi=C_I\ \text{ on the rod},\qquad \Xi\to2\ \text{ at infinity},
\end{equation}
and such that $\Xi-c_+(1+\cos\vartheta)/|\zeta|$ is bounded near $p_+$, where $\zeta=|\zeta|e^{i\vartheta}$. Existence and uniqueness are clear if $\nu=0$, because the right side of \eqref{Xi} is bounded near the axis and the rod and is $O(R^{-3/2})$ at the poles. For $\nu>0$ see Lemma~\ref{lem:Xipole}. By \eqref{superu}, $\Lap u=-G\cdot du-u(|\varpi|^2+4|\be|^2)$, and therefore the function $\Xi_1:=\Xi-2u$ satisfies
\begin{equation}\label{m}
\begin{gathered}
\Lap \Xi_1=-4u(\al\cdot\theta-\be\cdot\varpi),\\ \Xi_1=\gamma\text{ on the axis},\quad \Xi_1=C_I-\gamma\text{ on the rod},\quad \Xi_1\to1\text{ at infinity}.
\end{gathered}
\end{equation}

\begin{lemma}[First variation]\label{lem:firstvar}
Let $q_t$ be a $C^1$ curve in $L^\infty$, with supports in a fixed compact set, of admissible densities, and let the certificates over $W_t$ depend on $t$ in a $C^1$ way in the spaces of Definition~\ref{def:cert}. Then
\[\frac{d}{dt}F(W_t)=-\frac1{4k}\int_\HH\Xi\,\dot q\dvol .\]
\end{lemma}
\begin{proof}
For a certificate the integrand of
\[\mathcal L(\Phi;\xi_0,\zeta_0;W)=\int_\HH\Big[\xi_0\big(\Div(W\,dX)-\tfrac{2W|dX|^2}S\big)+\zeta_0\big(\Div(W\,dY)-\tfrac{2W|dY|^2}S\big)-(\Lap W)S\sqrt{\xi_0\zeta_0}\Big]\]
vanishes. We differentiate $\mathcal L=0$ along the curve. The derivative in $(\xi_0,\zeta_0)$ is zero by \eqref{E1}. The derivative in $\Phi$ in the direction $\dot\Phi$ was computed in the proof of Lemma~\ref{lem:duality}. It equals $-\big(\frac{2\sg^2}\mu\dot\Om-2\dot M+c_+\dot{\hat\kappa}/\hat\kappa\big)$. Here one uses that $\dot s/s$ is regular at $\{\rho=0\}$, that $\dot s/s=-2\dot M/r+\dots$ at infinity, and that $\hat\kappa$ does not contain $W$. So
\begin{equation}\label{fv1}
\frac{2\sg^2}\mu\dot\Om-2\dot M+c_+\frac{\dot{\hat\kappa}}{\hat\kappa}=\mathcal L_W[\dot W],\qquad \dot W=-G_0\dot q .
\end{equation}
In $\mathcal L_W[\dot W]$ we integrate the terms $\xi_0\Div(\dot W\,dX)+\zeta_0\Div(\dot WdY)$ by parts. From \eqref{frame} and \eqref{dS} one finds
\[d\xi_0\cdot dX+\frac{2\xi_0|dX|^2}S+d\zeta_0\cdot dY+\frac{2\zeta_0|dY|^2}S=-2u(\al\cdot\theta-\be\cdot\varpi).\]
Near the axis $\xi_0$ and $\zeta_0$ are equal to $uW/2f$ and $\partial_\rho X$, $\partial_\rho Y$ to $-f\partial_\rho W/W^2$, up to terms of higher order. Near the rod $f/W^2$ is regular and $\partial_\rho X=\partial_\rho Y=(f/W^2)\partial_\rho W$. Since $\dot W/W\to\partial_\rho\dot W/\partial_\rho W$, the boundary terms are $\frac12\int_{\rm axis}\gamma\,\partial_\rho\dot W\,dz-\frac12\int_I\gamma\,\partial_\rho\dot W\,dz$. At infinity and at the poles there is no contribution. At $p_+$ this holds because $\dot W=O(|\zeta|)$, $\xi_0=O(1/(|\zeta|S))$ and the radial derivative of $X$ is $O(|\zeta|^{-1/2}S)$. Hence, with \eqref{m},
\[\mathcal L_W[\dot W]=-\tfrac12\int\dot W\Lap \Xi_1-\int\dot q\,u+\tfrac12\int_{\rm axis}\gamma\,\partial_\rho\dot W\,dz-\tfrac12\int_I\gamma\,\partial_\rho\dot W\,dz .\]
Now $\int\dot W\Lap \Xi_1=\int \Xi_1\,\dot q+\int_{\rho=0}\Xi_1\,\partial_\rho\dot W\,dz$ by Green's formula. For $\nu>0$ the half circle at $p_+$ gives no contribution, because $\Xi_1=c_+\cos\vartheta/|\zeta|+O(1)$ and $\int_0^\pi\sin\vartheta\cos\vartheta\,d\vartheta=0$. By the boundary values \eqref{m} the integral over the axis cancels, and with $\frac12\int_I\partial_\rho\dot Wdz=\dot\sg$ we get $\mathcal L_W[\dot W]=-\frac12\int\Xi\,\dot q-C_I\dot\sg$. Finally \eqref{fv1} and the definition of $\ell$ give $\dot F=\frac1{2k}\mathcal L_W[\dot W]+\dot\sg\big(\Om+\frac{\mu M}{\sg^2}+\nu\hat\kappa\big)=-\frac1{4k}\int\Xi\,\dot q$.
\end{proof}

\subsection{The scaling identity}
\begin{lemma}\label{lem:scaling}
For large $r$ one has $\Xi=2+4v_1/r+m_2\sin\vartheta/r+o(1/r)$ with a number $m_2$, in $C^1$ in the scaled sense, and $\int_\HH\Xi\,q\dvol=\pi m_2$. Moreover $v_1=k\sg(\Om+\nu\hat\kappa)$.
\end{lemma}
\begin{proof}
\emph{The number $v_1$.} The dilation $K=\Phi$ is a Killing field of the target, with $\lambda=1$ and $o=\om$ in \eqref{current}. Its current is divergence-free (Lemma~\ref{lem:currents} below). Its flux is $\frac{2\sg^2}\mu\Om$ through the rod, $c_+$ through $p_+$ and $-2v_1$ through infinity, by the computation in Lemma~\ref{lem:duality}. So $2v_1=\frac{2\sg^2}\mu(\Om+\nu\hat\kappa)$.

\emph{Expansion.} Outside the support of $q$ we have $u=\frac12+v_1/r+\dots$, and $\al'=G-\frac12d\ln f+\dots=d\ln\rho+O(r^{-2})$. So the right side of \eqref{Xi} is $4v_1/r^3$ up to terms $O(r^{-3-p})$ with some $p>0$, and $2+4v_1/r$ has this Laplacian and the right boundary values up to $o(1/r)$. The rest is harmonic with zero boundary values to leading order, which gives the term with $m_2$. We write $\Xi_1=1+2v_1/r+m_2\sin\vartheta/r+o(1/r)$.

\emph{The integral.} Let $D_R=\{r<R\}$ with $R\to\infty$. By \eqref{E1} and \eqref{frame}, $W(\al\cdot\theta-\be\cdot\varpi)u=W\ip{\nabla_aV}{d\Phi_a}=\Div(Wu\al)+\frac12qu$. So $W\Lap \Xi_1=-4\Div(Wu\al)-2qu$, and Green's formula gives
\begin{equation}\label{sc1}
\int_{D_R}(\Xi_1-1)q+2\int_{D_R}qu=-4\oint Wu\,\al_n+\oint\big[(\Xi_1-1)\partial_nW-W\partial_n\Xi_1\big].
\end{equation}
On the axis $W\al_\rho=\frac12\partial_\rho W$ and on the rod $W\al_\rho=-\frac12\partial_\rho W$. So the part of the right side of \eqref{sc1} on $\{\rho=0\}$ is
\[\int_{\rm axis}\gamma\,\partial_\rho W-\int_I\gamma\,\partial_\rho W-\int_{\rm axis}(\gamma-1)\partial_\rho W-\int_I(C_I-\gamma-1)\partial_\rho W=\int_{|z|<R}\partial_\rho W\,dz-2\sg C_I .\]
On $r=R$ we have $W\al_r=\frac12\sin\vartheta-\frac{M\sin\vartheta}R+o(\frac1R)$ and therefore $-4\oint Wu\al_r=-2R-4v_1+4M+o(1)$, and the second integral is $8v_1+\pi m_2+o(1)$. Finally $\int_{|z|<R}\partial_\rho W\,dz=2R-\int q+o(1)$. The sum is
\[\int(\Xi_1+2u)q=\pi m_2+4v_1+4M-2\sg C_I .\]
The last three terms cancel by the formula for $v_1$ and the definition of $C_I$. If $\nu>0$ the half circle at $p_+$ contributes zero, since the leading term is proportional to $\int_0^\pi\sin\vartheta\cos\vartheta\,d\vartheta$, and in the integrals over $\{\rho=0\}$ the singular terms cancel pointwise.
\end{proof}

\subsection{The stress tensor}
For a real function $v$, or a $1$-form $v$, we write $\hat v=v_z-iv_\rho$ (for functions $\hat v=\partial_zv-i\partial_\rho v$), and $w=z+i\rho$. Then $\re(\hat v\,\overline{\hat v'})=v\cdot v'$, and $2\partial_{\bar w}\hat v=\Lap v$ for a function $v$.

Let $\lambda\ge0$ be a bounded function with compact support in $\HH$, let $H$ be harmonic, and put $\Pi=\Xi+G_0\lambda+H$. The stress tensor of the certificate and $\Pi$ is the complex function
\begin{equation}\label{stress}
\mathcal E=\tfrac14\hat W\hat\Pi-Wu\,(\hat\al'\hat\theta-\hat\be\hat\varpi).
\end{equation}
It represents a symmetric trace-free tensor.

\begin{lemma}\label{lem:stress}
\begin{equation}\label{divE}
2\partial_{\bar w}\mathcal E=\tfrac14\big(q\,\hat\Pi-\lambda\,\hat W\big).
\end{equation}
If $\mathcal E=0$, then $\Lap\Pi\le-\lambda+|G||d\Pi|$.
\end{lemma}
\begin{proof}
For a $1$-form $v$ we have $2\partial_{\bar w}\hat v=\Div v+i\,v^\circ$ with $dv=v^\circ\,d\rho\wedge dz$, and $\hat v\,\overline{\hat v'}=v\cdot v'-i\,(v\wedge v')^\circ$. Hence \eqref{frameeq} and the exterior derivatives give
\begin{align*}
\hat u\;2\partial_{\bar w}(W\hat\al')+W\hat\al'\Lap u&=uW\big[-\hat\be\,\overline{\hat\varpi}\,\hat\theta-\hat\al'(|\varpi|^2+4|\be|^2)-\hat G\,\al'\cdot\theta\big],\\
2\partial_{\bar w}(Wu\,\hat\be\hat\varpi)&=uW\big[-\hat\be\,\overline{\hat\varpi}\,\hat\theta-\hat\al'(|\varpi|^2+4|\be|^2)+\hat G\big(\tfrac12|\varpi|^2+2|\be|^2-\be\cdot\varpi\big)\big].
\end{align*}
For the terms with $\hat G$ one uses $\hat v\,(G\cdot v')-i\,(G\wedge v)^\circ\,\hat v'=\hat G\,(v\cdot v')$. In the difference of the two lines the terms cubic in $\al',\be,\varpi,\theta$ cancel. Since $W\hat G=\hat W$, it is $-u\hat W[\al'\cdot\theta+\frac12|\varpi|^2+2|\be|^2-\be\cdot\varpi]=\frac14\hat W(\Lap\Pi+\lambda)$ by \eqref{Xi}. As $2\partial_{\bar w}(\hat W\hat\Pi)=q\,\hat\Pi+\hat W\Lap\Pi$, this proves \eqref{divE}. If $\mathcal E=0$, then $u\hat\al'\hat\theta=\frac14\hat G\hat\Pi+u\hat\be\hat\varpi$. Taking absolute values, $4u|\al'||\theta|\le|G||d\Pi|+4u|\be||\varpi|$. With \eqref{Xi}
\[\Lap\Pi\le-\lambda+|G||d\Pi|+4u|\be||\varpi|-2u\big(|\varpi|^2-2|\varpi||\be|+4|\be|^2\big)=-\lambda+|G||d\Pi|-2u(|\varpi|-2|\be|)^2 .\qedhere\]
\end{proof}
The identities \eqref{frameeq}, \eqref{divE} and those of Lemma~\ref{lem:currents} are polynomial identities in the first and second derivatives. We have also confirmed them with exact arithmetic on random data; see Section~\ref{sec:code}.

\section{The main argument}\label{sec:argument}

In this section we prove \eqref{FF} from two theorems on certificates. Their proofs are in Sections~\ref{sec:interior} to \ref{sec:compact}.

\begin{theorem}[Existence]\label{thm:exist}
Over $W=\rho-G_0q$ there is exactly one certificate for every admissible $q$. For a fixed compact set $K_0\subset\HH$ and $p>8$ it depends in a $C^1$ way on $q\in L^p(K_0)$, in the topology of Definition~\ref{def:cert}. If $q_j$ and $q$ are admissible, bounded by a common constant and supported in $K_0$, and if $q_j\to q$ weakly, then the certificates converge in the same topology. In particular $F(W_j)\to F(W)$, and $\Xi_j\to\Xi$ locally uniformly.
\end{theorem}

\begin{theorem}[Compactness]\label{thm:compact}
Let $\delta,C_0>0$ and let $q_i$ be admissible with
\begin{equation}\label{classdelta}
W_i\ge\delta\ \text{ on }\supp q_i,\qquad \int_\HH q_i\le C_0 .
\end{equation}
After passing to a subsequence the following hold, with $W_*=\rho-G_0q_*$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $q_i\to q_*$ weakly as measures on compact subsets of $\HH$. $W_i\to W_*$ weakly in $H^1_{\rm loc}(\HH)$ and strongly in $L^s_{\rm loc}(\HH)$ for all $s<\infty$, and $W_i,W_*\ge c\min(\rho,1)$ with $c=c(\delta,C_0)>0$. The numbers $\sg_i$ converge to a positive number.
\item $\al'_i\to\al'_*$ weakly in $L^2_{\rm loc}(\HH)$. $\be_i,\varpi_i,\theta_i$ converge strongly in $L^2_{\rm loc}(\HH)$, $u_i\to u_*$ locally uniformly, and $\theta_*=d\ln u_*$.
\item $\Xi_i\to\Xi_*$ locally uniformly and strongly in $H^1_{\rm loc}(\HH)$, and \eqref{Xi} holds for the limits.
\item For every $R$ there is $c_R>0$ with $\Xi_i\ge c_R$ on $\{0<\rho<c_R,\ r<R\}$ for all $i$. For every $R$ one has $\Xi_*\ge1$ on $\{0<\rho<R,\ |z|>z_R\}$ for some $z_R$.
\item If $q_*=0$, there is a pair $\Phi_*\in D(\rho)$ with $\ell(\Phi_*)\ge\limsup F(W_i)$.
\end{enumerate}
\end{theorem}

The constants in these estimates do not depend on the supremum of $q_i$. This is essential, since the densities of a maximising sequence are not bounded.

\subsection{The penalised problem}
Let $q^1$ be admissible. We have to show $F(W^1)\le F(\rho)$. For admissible $q$ put
\begin{equation}\label{LP}
L:=\sg+\tfrac12\int_\HH q\dvol,\qquad P_\delta(q):=\int_\HH\frac{q}{W-\delta L}\dvol ,
\end{equation}
where $P_\delta(q)=\infty$ unless $W>\delta L$ almost everywhere on $\{q>0\}$. The number $L$ is the mass of the static pair over $W$, see \eqref{static}. If $\om_I$ denotes the harmonic measure of the rod $I$ in $\HH$, then $\frac12\int_I\partial_\rho G_0q\,dz=\frac12\int\om_Iq$, so
\begin{equation}\label{L}
\sg=1-\tfrac12\int_\HH\om_I\,q\dvol,\qquad L=1+\tfrac12\int_\HH(1-\om_I)\,q\dvol\ \ge1 .
\end{equation}
Fix $\delta>0$ such that $W^1\ge2\delta L(q^1)$ on $\supp q^1$. For $\eps>0$ let
\begin{align*}
J(q)&=F(W)-\eps P_\delta(q),\\
\mathcal B_K&=\big\{q:\ 0\le q\le K,\ \supp q\subset\{r\le K\},\ W\ge\delta L\text{ on }\supp q,\ P_\delta(q)<\infty\big\}.
\end{align*}
All elements of $\mathcal B_K$ are admissible: $L\geq 1$ and $W\le\rho$ give $\rho\ge\delta$ on $\supp q$, and $W>0$ follows from the minimum principle, because $W$ is positive on $\supp q$ and harmonic elsewhere. The functional $J$ is invariant under dilations of $\HH$ that move the matter and the rod together. This is why the penalty contains $L$.

\begin{lemma}\label{lem:Fbound}
There is a constant $C=C(\delta,\mu,\nu)$ such that every $q\in\mathcal B_K$, for every $K$, satisfies $F(W)\le C$. If also $F(W)\ge F(\rho)$, then $\int q\le C$ and $\sg\ge1/C$.
\end{lemma}
\begin{proof}
Let $\Phi$ be the certificate map over $W$. By \eqref{e12} and the behaviour at the rod and at infinity,
\begin{equation}\label{massformula}
4M=4\sg+\int_\HH h|d\om|^2+\int_\HH q(1+\ch)\ \ge\ 4\sg+2\int q ,
\end{equation}
so $M\ge L$ and $\int h|d\om|^2\le4M$. There is no matter in $\{\rho<\delta\}$. There $W$ is positive and harmonic and vanishes on $\rho=0$. By the boundary Harnack inequality the values of $W/\rho$ at two points of $\{|z|\le1+\frac\delta4,\ \rho\le\frac\delta4\}$ have a bounded ratio, and the mean of $\partial_\rho W$ over $I$ is $\sg$. So
\begin{equation}\label{Wsigma}
c\,\sg\rho\le W\le C\sg\rho\qquad\text{on }\{|z|\le1+\tfrac\delta4,\ \rho\le\tfrac\delta4\} .
\end{equation}

\emph{$\sg\hat\kappa\le C$.} Let $f_0$ be given by \eqref{static}. By \eqref{ff0} $f\le f_0\le1$. Let $\zeta$ be the coordinate of Definition~\ref{def:cert} at $p_+$. By \eqref{Wsigma} its inverse is defined on a half disc $\{|\zeta|<r_1\}$ with $r_1\ge c\sg$. In this half disc $\ln f_0$ is a solution of $\Div(W\,dv)=0$, $W={\rm Im}\,\zeta$, that behaves like $\ln(|\zeta|+\re\zeta)$ at the rod. Let $H_1$ be the solution with the same behaviour at the rod and with $H_1=0$ on the arc $|\zeta|=r_1$. Then $\ln f_0-H_1$ is regular at the rod and $\le0$ on the arc, so $\ln f_0\le H_1$. By scaling $H_1\le\ln\frac{|\zeta|+\re\zeta}{r_1}+C$ for $|\zeta|\le r_1/2$. With $\zeta=\partial_\rho W(p_+)(z-1+i\rho)+\dots$ we obtain $\hat\kappa=\lim\frac{\rho f}{Wa_0^2}=\lim\frac{f}{|\zeta|+\re\zeta}\le\frac C{r_1}\le\frac C\sg$.

\emph{$(\sg\Om)^2\le C(1+M/\sg)$.} First,
\begin{equation}\label{omW}
|\om|\,W\le1-f .
\end{equation}
To see this let $T=f+\om W=WX$. From $\Div(W\,dX)=Wa+2W|dX|^2/S$ one computes $\Lap T+B\cdot dT=Wa+\frac{qT}W+T|G|^2\big(\frac Tf-1\big)$ with a locally bounded $B$. Where $T>1$ the right side is nonnegative, because $f\le1$. As $T\le1$ on the boundary of $\HH$ and at infinity, $T\le1$. The same holds for $-\om$. In the same way as for $H_1$ one gets $f\le f_0\le C\rho^2$ for $|z|<\frac12$, $\rho<\frac\delta8=:\rho_1$. So $h\ge c\sg^3/\rho$ there, and
\[|\Om-\om(\rho_1,z)|^2\le\int_0^{\rho_1}\frac{d\rho}h\int_0^{\rho_1}h\,|\partial_\rho\om|^2d\rho\le\frac C{\sg^3}\int_0^{\rho_1}h|d\om|^2d\rho .\]
We integrate over $|z|<\frac12$ and use $|\om(\rho_1,z)|\le1/W\le C/\sg$.

\emph{End.} So $F(W)=\sg\Om-\mu M/\sg+\nu\sg\hat\kappa\le C(1+M/\sg)^{1/2}-\mu M/\sg\le C$. If $F(W)\ge F(\rho)$ this also gives $M/\sg\le C$. Then $1\le L\le M\le C\sg\le C$, since $\sg\le1$.
\end{proof}

\begin{lemma}\label{lem:attained}
$S_K:=\sup_{\mathcal B_K}J$ is attained at some $q_K$. $S_K$ is increasing in $K$ and bounded. There is $c_K>0$ with $W_K-\delta L_K\ge c_K$ on $\supp q_K$.
\end{lemma}
\begin{proof}
Let $q_j\in\mathcal B_K$ be a maximising sequence. The supports lie in the compact set $\{r\le K,\rho\ge\delta\}$. After passing to a subsequence $q_j\to q$ weakly in $L^2$, $W_j\to W$ uniformly and $L_j\to L$. A point of $\supp q$ is a limit of points of $\supp q_j$, so $W\ge\delta L$ on $\supp q$. By Theorem~\ref{thm:exist} $F(W_j)\to F(W)$. For every $t>0$ the integral of $q/(\max(W-\delta L,0)+t)$ is the limit of the same integrals for $q_j$, so it is at most $\liminf P_\delta(q_j)$, and $t\to0$ gives $P_\delta(q)\le\liminf P_\delta(q_j)$. So $q\in\mathcal B_K$ and $J(q)=S_K$. $S_K$ is bounded by Lemma~\ref{lem:Fbound}.

For the last claim let $E_t=\{q_K>0,\ W_K-\delta L_K<t\}$ and $e(t)=\int_{E_t}q_K$. Since $P_\delta(q_K)<\infty$, $e(t)=o(t)$. If we remove the matter in $E_t$, then $W$ increases and $L$ decreases, so $P_\delta$ decreases by at least $\int_{E_t}q_K/(W_K-\delta L_K)\ge e(t)/t$, while $F$ changes by at most $C_Ke(t)$ by Lemma~\ref{lem:firstvar}. If $e(t)>0$ for all $t>0$, then $J$ increases for small $t$, a contradiction.
\end{proof}

\begin{lemma}[First-order conditions]\label{lem:EL}
Let $q_K$ be as in Lemma~\ref{lem:attained} and put
\begin{equation}\label{PiK}
\begin{gathered}
\lambda_K=\frac{4k_K\eps\,q_K}{(W_K-\delta L_K)^2},\qquad |\lambda_K|=\int_\HH\lambda_K\dvol,\\
\Pi_K=\Xi_K+G_0\lambda_K+\tfrac12\delta|\lambda_K|(1-\om_I),\qquad Z_K=\Pi_K+\frac{4k_K\eps}{W_K-\delta L_K}.
\end{gathered}
\end{equation}
Along admissible variations $\dot q$ one has $\dot J=-\frac1{4k_K}\int Z_K\dot q$. Hence $Z_K\le0$ on $\supp q_K$, and $Z_K\ge0$ almost everywhere on $\{q_K<K,\ W_K>\delta L_K,\ r<K\}$. In particular
\begin{equation}\label{Pineg}
\begin{aligned}
\Pi_K&\le-\frac{4k_K\eps}\rho&&\text{on }\supp q_K,\\
\Pi_K&\ge-\frac{4k_K\eps}{W_K-\delta L_K}&&\text{a.e. on }\{q_K<K,\ W_K>\delta L_K,\ r<K\}.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
We have $\dot W=-G_0\dot q$ and $\dot L=\frac12\int(1-\om_I)\dot q$. Since $G_0$ is symmetric,
\[\dot P_\delta=\int\dot q\Big[\frac1{W-\delta L}+G_0\Big(\frac q{(W-\delta L)^2}\Big)+\frac\delta2(1-\om_I)\int\frac q{(W-\delta L)^2}\Big] .\]
Together with Lemma~\ref{lem:firstvar} this is the formula for $\dot J$. By Lemma~\ref{lem:attained} it is allowed to remove a small part of the matter, and to add a small bounded density near a point of density of the set in the last claim. The functions in $Z_K$ are continuous on $\supp q_K$. This gives the two signs. For \eqref{Pineg} use $W_K\le\rho$.
\end{proof}

All three terms that the penalty adds to $\Xi_K$ are nonnegative. So $\Pi_K\ge\Xi_K$.

\subsection{Moving the matter}
$S_K$ is increasing and bounded as a function of $\ln K$. By the maximal inequality for monotone functions there are $K\to\infty$ and $\varrho_K\to0$ with
\begin{equation}\label{goodK}
S_{K(1+t)}-S_K\le\varrho_K\,t\qquad(0<t<1).
\end{equation}
From now on we use only these $K$. Let $\mathcal E_K$ be the stress tensor \eqref{stress} of the certificate over $W_K$ with $\Pi=\Pi_K$.

\begin{proposition}\label{prop:move}
For every complex-valued $g\in C_c^\infty(\HH)$ we have $\int_\HH\re(g\,\mathcal E_K)\dvol\to0$.
\end{proposition}
\begin{proof}
\emph{The vector field.} There is a smooth function $X$ on $\overline\HH$ with
\begin{equation}\label{X}
\begin{gathered}
\partial_{\bar w}X=g,\qquad X\text{ real on }\{\rho=0\},\qquad X(\pm1)=0,\\
X=b_1w+b_2+O(1/r)\ \text{ at infinity, with }b_1,b_2\in\R,
\end{gathered}
\end{equation}
and with bounded first derivatives. Take $X_0(w)=\frac1\pi\int_\HH\frac{g(w')}{w-w'}\dvol(w')$, which is smooth and holomorphic near $\{\rho=0\}$ and near infinity, and $X(w)=X_0(w)+\overline{X_0(\bar w)}+b_1w+b_2$, where $b_1,b_2$ are determined by $X(\pm1)=0$. We regard $X=X^z+iX^\rho$ as a vector field. It is tangent to $\{\rho=0\}$, and its flow $\phi_t$ preserves $\HH$ and the rod $I$.

\emph{The variation.} Let $q_t=e^{b_1t}(\phi_t)_*q_K$, where $q_K$ is regarded as a measure. Since $dX$ is bounded and $|X|\le C(1+r)$, and since $W-\delta L$ is bounded below on $\supp q_K$, there are $C$ and $t_K>0$ with $q_t\in\mathcal B_{K(1+C|t|)}$ for $|t|<t_K$. By \eqref{goodK} $J(q_t)\le S_K+C\varrho_K|t|$. The derivative of $q_t$ is the distribution $-\Div(q_tX)+b_1q_t$. Let $Z_t$ and $k_t$ be the function in \eqref{PiK} and the number $k$ for $q_t$. If $q_K$ is smooth, then $t\mapsto q_t$ is a $C^1$ curve in $L^\infty$, and Lemma~\ref{lem:EL} gives
\begin{equation}\label{flowJ}
J(q_t)-J(q_K)=-\int_0^t\frac1{4k_{t'}}\int_\HH q_{t'}\,(X\cdot dZ_{t'}+b_1Z_{t'})\dvol\,dt' .
\end{equation}
In general we approximate $q_K$ in $L^p$, for a large $p$, by smooth densities with uniform bounds and with supports near $\supp q_K$. The transported densities converge in $L^p$, uniformly for $|t|<t_K$. By Theorem~\ref{thm:exist} the certificates converge, and so the functions $Z_t$ converge in $C^1$ near the supports. So \eqref{flowJ} holds for $q_K$, and its inner integral is continuous in $t'$ for the same reason. Hence $J(q_t)$ is differentiable at $t=0$. Since $J(q_K)=S_K$ and $J(q_t)\le S_K+C\varrho_K|t|$ for both signs of $t$,
\begin{equation}\label{mv1}
\Big|\int_\HH q_K\,(X\cdot dZ_K+b_1Z_K)\dvol\Big|\ \le\ C\varrho_K .
\end{equation}

\emph{The stress tensor.} From \eqref{PiK}, $q\,dZ=q\,d\Pi-\lambda\,dW$, so \eqref{divE} is $2\partial_{\bar w}\mathcal E=\frac14q\hat Z$. Also $\re(X\hat Z)=X\cdot dZ$. We integrate $2\partial_{\bar w}(X\mathcal E)=2g\mathcal E+\frac14qX\hat Z$ over $\{r<R\}$ without small half discs about $p_\pm$ and use $\int_D2\partial_{\bar w}v\dvol=-i\oint_{\partial D}v\,dw$.
\begin{itemize}[leftmargin=1.6em]
\item On $\{\rho=0\}$ both $X$ and $\mathcal E$ are real, so the contribution is imaginary. Indeed, on the axis $\hat W=-i\partial_\rho W$, $W\hat\al'=-i\partial_\rho W$, and the imaginary part of $\mathcal E$ is $-\frac14\partial_\rho W(\partial_z\Pi-4\partial_zu)=0$. On the rod $\partial_z\Pi=0$ and $W\hat\al'=0$.
\item At $p_\pm$ we have $X=O(|\zeta|)$ and $\mathcal E=O(1/|\zeta|)$, see Lemma~\ref{lem:Xipole}. The contribution of the small half circles tends to zero.
\item At infinity, by Lemma~\ref{lem:scaling}, $\Pi=\mathrm{const}+4v_1/r+m_2'\sin\vartheta/r+o(1/r)$. Here $\hat W=-i+O(r^{-2})$, $u\hat\theta=-v_1\bar w/r^3+\dots$, $W\hat\al'=-i+\dots$, and $\widehat{(\sin\vartheta/r)}=-i/w^2$. The terms with $v_1$ cancel, and
\[4\mathcal E=-\frac{m_2'}{w^2}+o(r^{-2}) .\]
The contribution of the large half circle is $-i\cdot b_1\cdot\big(-\frac{m_2'}4\big)\cdot i\pi=-\frac{\pi b_1m_2'}4$.
\end{itemize}
Taking real parts we get
\begin{equation}\label{mv2}
2\int_\HH\re(g\mathcal E)+\frac14\int_\HH q\,X\cdot dZ=-\frac{\pi b_1m_2'}4 .
\end{equation}

\emph{The number $m_2'$.} We claim that $\pi m_2'=\int qZ$. For large $r$ we have $G_0\lambda=\frac{\sin\vartheta}{\pi r}\int\rho\lambda+\dots$ and $\om_I=\frac{2\sin\vartheta}{\pi r}+\dots$, so $\pi m_2'=\pi m_2+\int\rho\lambda-\delta|\lambda|$. On the other hand, by Lemma~\ref{lem:scaling}, \eqref{L} and $G_0q=\rho-W$,
\[\int qZ=\pi m_2+\int\lambda(\rho-W)+\delta|\lambda|(L-1)+\int\lambda(W-\delta L)=\pi m_2+\int\rho\lambda-\delta|\lambda| .\]
So \eqref{mv2} becomes $8\int\re(g\mathcal E)=-\int q\,(X\cdot dZ+b_1Z)$, and \eqref{mv1} completes the proof.
\end{proof}

\subsection{The limit}\label{sec:limit}
Suppose that $F(W^1)>F(\rho)$. We fix $\eps>0$ so small that $F(W^1)-\eps P_\delta(q^1)>F(\rho)$. For large $K$ we have $q^1\in\mathcal B_K$, so $F(W_K)\ge J(q_K)=S_K\geq J(q^1)>F(\rho)$. By Lemma~\ref{lem:Fbound} the densities $q_K$ satisfy \eqref{classdelta} with constants that do not depend on $K$. We apply Theorem~\ref{thm:compact} and pass to a subsequence. Let $\sg_K\to\sg_*$, $k_K\to k_*>0$, $L_K\to L_*\ge1$.

\emph{Suppose that $q_*\ne0$.} Then there is a compact set $D_0\subset\HH$ that meets $\supp q_K$ for all large $K$. At a point $p$ of $D_0\cap\supp q_K$ we have $\Pi_K<0$, and therefore $\frac12\delta|\lambda_K|(1-\om_I(p))\le-\Xi_K(p)\le C$. So
\begin{equation}\label{lambdabound}
|\lambda_K|\le C .
\end{equation}
For a compact set $D$ the inequality $\Pi_K<0$ on $\supp q_K$ gives $G_0\lambda_K\le C(D)$ on $D\cap\supp\lambda_K$. By the maximum principle for potentials the potential of $\lambda_K|_D$ is $\le C(D)$ in $\HH$. The potential of the rest is bounded on smaller compact sets by \eqref{lambdabound}. So $G_0\lambda_K$ is bounded on compact sets, uniformly in $K$. We may assume $\lambda_K\to\lambda_*$ weakly as measures on compact sets and $|\lambda_K|\to\bar\lambda$. Since $G_0(p,p')\le C\rho\rho'/|p'|^2$ for $|p'|\ge2|p|$, \eqref{lambdabound} implies $G_0\lambda_K\to G_0\lambda_*$ in $L^1_{\rm loc}$ and weakly in $H^1_{\rm loc}$. Put
\[\Pi_*=\Xi_*+G_0\lambda_*+\tfrac12\delta\bar\lambda(1-\om_I)\in H^1_{\rm loc}(\HH).\]

\begin{lemma}[Delort]\label{lem:delort}
$\hat W_K\,\widehat{G_0\lambda_K}\to\hat W_*\,\widehat{G_0\lambda_*}$ in the sense of distributions on $\HH$.
\end{lemma}
\begin{proof}
Let $g\in C_c^\infty(\HH)$ and let $D$ be a compact neighbourhood of $\supp g$ whose boundary is a null set for $q_*$ and $\lambda_*$. The parts of $q_K,\lambda_K$ outside $D$ and the image charges give harmonic functions near $\supp g$ which converge smoothly there. The gradients of the other parts converge weakly in $L^2$ near $\supp g$. So only the products of the logarithmic potentials of $q_K|_D$ and $\lambda_K|_D$ have to be considered. Since $\partial_w\ln|w-w'|=\frac1{2(w-w')}$, the integral of such a product against $g$ is a constant multiple of
\[\iint k_g(w_1,w_2)\,dq_K(w_1)\,d\lambda_K(w_2),\qquad k_g(w_1,w_2)=\int\frac{g(w)\dvol}{(w-w_1)(w-w_2)}=-\pi\,\frac{\tilde g(w_1)-\tilde g(w_2)}{w_1-w_2},\]
where $\tilde g(w_1)=\frac1\pi\int\frac{g(w)}{w_1-w}\dvol$ is smooth. The kernel $k_g$ is bounded, and it is continuous off the diagonal. Because the potentials are bounded, $\lambda_K(\{|w-p|<t\})\le C/\ln(1/t)$ for $p\in D$ and small $t$, uniformly in $K$. So the set $\{|w_1-w_2|<t\}$ has product measure at most $C/\ln(1/t)$, and the double integrals converge to the double integral for $q_*$ and $\lambda_*$. The same bound shows that the diagonal is a null set for $q_*\times\lambda_*$.
\end{proof}

\begin{lemma}\label{lem:Estar}
Let $\mathcal E_*$ be the expression \eqref{stress} for the limits. Then $\mathcal E_*=0$, and in the sense of distributions on $\HH$
\begin{equation}\label{Pistar}
\Lap\Pi_*\le-\lambda_*+|G_*||d\Pi_*|,\qquad G_*=d\ln W_* .
\end{equation}
\end{lemma}
\begin{proof}
In $\hat W_K\hat\Pi_K$ the factor $\hat W_K$ converges weakly in $L^2_{\rm loc}$. The parts $\hat\Xi_K$ and $\hat\om_I$ converge strongly, and for the part with $G_0\lambda_K$ we use Lemma~\ref{lem:delort}. In the products $W_Ku_K\hat\al'_K\hat\theta_K$ and $W_Ku_K\hat\be_K\hat\varpi_K$ the first $1$-form converges weakly and the second one strongly in $L^2_{\rm loc}$, and $W_Ku_K$ is locally bounded and converges almost everywhere. So $\mathcal E_K\to\mathcal E_*$ as distributions, and $\mathcal E_*=0$ by Proposition~\ref{prop:move}, applied to $g$ and to $ig$. The limits satisfy \eqref{Xi}, so the algebra in the proof of Lemma~\ref{lem:stress} gives \eqref{Pistar}.
\end{proof}

\begin{lemma}\label{lem:signs}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Pi_*<0$ and $W_*\ge\delta L_*$ at every point of $\supp q_*$. Here $W_*$ and $\Pi_*$ denote the representatives $\rho-G_0q_*$ and $\Xi_*+G_0\lambda_*+\frac12\delta\bar\lambda(1-\om_I)$, which are defined at every point.
\item $\Pi_*\ge-4k_*\eps/(W_*-\delta L_*)$ almost everywhere on $\{W_*>\delta L_*\}$.
\item For every $R$ there is $c_R>0$ with $\Pi_*\ge c_R$ on $\{\rho<c_R,r<R\}$. For every $R$ one has $\Pi_*\ge1$ on $\{\rho<R,|z|>z_R\}$ for some $z_R$.
\item There are $r_n\to\infty$ such that $\epsilon_n:=\esssup_{r=r_n}\max(-\Pi_*,0)\to0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $p\in\supp q_*$ and $p_K\to p$ with $p_K\in\supp q_K$. The functions $\Xi_K$ converge uniformly near $p$. By the principle of descent $G_0\lambda_*(p)\le\liminf G_0\lambda_K(p_K)$ and $W_*(p)\ge\limsup W_K(p_K)\ge\delta L_*$. So \eqref{Pineg} gives $\Pi_*(p)\le-4k_*\eps/\rho(p)$.
(b) The set $\{q_K=K\}$ has measure at most $C/K$. A subsequence of $W_K$ and of $\Pi_K$ converges almost everywhere. So this follows from \eqref{Pineg}.
(c) This is Theorem~\ref{thm:compact}(d) and $\Pi_*\ge\Xi_*$.
(d) Let $n$ be large and $r_n<|p|<2r_n$. The part of $q_*$ in $\{r'<\frac12r_n\}\cup\{r'>4r_n\}$ contributes at most $C\rho/r_n$ to $G_0q_*(p)$. The part with $\frac12r_n<r'<4r_n$ contributes at most $\int\frac1{2\pi}\ln\frac{Cr_n}{||p|-r'|}dq_*$, and the mean of this function of $|p|$ over $(r_n,2r_n)$ is bounded. So for a set of radii $|p|$ of positive measure $G_0q_*\le C+\frac14\rho$ on the whole half circle. Given $R$ large, $W_*\ge\frac12\rho>2\delta L_*$ on the part $\rho\ge R$ of these half circles, and by (b) $\Pi_*\ge-C/R$ almost everywhere on almost all of them. On the part $\rho<R$ we use (c).
\end{proof}

\subsection{The maximum principle}
\begin{proposition}\label{prop:maxprinciple}
$\Pi_*\ge0$ at every point of $\HH$. Hence $q_*=0$.
\end{proposition}
\begin{proof}
Fix $n$, let $D=\{r<r_n\}$, and put $v=\max(-\Pi_*-\epsilon_n,0)$ in $D$ and $v=0$ outside $D$. Then $v\in H^1_{\rm loc}(\HH)$ is bounded and has compact support in $\HH$ by Lemma~\ref{lem:signs}(c), and by \eqref{Pistar} and the choice of $\epsilon_n$
\[\Lap v\ge-|G_*||dv|\qquad\text{in }\HH .\]
Suppose $U:=\esssup v>0$. For $c_0>U$ let $v_1=-\ln(c_0-v)$. Then
\[\Lap v_1\ \ge\ -|G_*||dv_1|+|dv_1|^2\ \ge\ -\tfrac14|G_*|^2 .\]
The measures $q_*$ and $\lambda_*$ belong to $H^{-1}_{\rm loc}$, so they do not charge sets of capacity zero, and the chain rule holds with the representatives of Lemma~\ref{lem:signs}. The functions $v$ and $v_1$ are bounded, and products such as $|G_*||dv|$ are in $L^1_{\rm loc}$, so all terms are defined as distributions. The function $\ln W_*$ satisfies $\Lap\ln W_*=q_*/W_*-|G_*|^2$, and $W_*\ge\delta L_*$ on $\supp q_*$. Therefore
\[\Lap\Big(v_1-\tfrac14\ln W_*-\frac{G_0q_*}{4\delta L_*}\Big)\ \ge\ -\frac{q_*}{4W_*}+\frac{q_*}{4\delta L_*}\ \ge0 .\]
So the function in brackets is subharmonic in $\HH$. Let $D'\supset\supp v$ be a bounded domain with $\overline{D'}\subset\HH$. Near $\partial D'$ we have $v_1=-\ln c_0\le-\ln U$ and $W_*\ge c$. So the subharmonic function is at most $C$ near $\partial D'$, and hence in $D'$, where $C$ does not depend on $c_0$. As $W_*$ and $G_0q_*$ are bounded above on $D'$, we get $v_1\le C'$, that is, $v\le c_0-e^{-C'}$. For $c_0\to U$ this contradicts the definition of $U$.

So $\Pi_*\ge-\epsilon_n$ almost everywhere in $\{r<r_n\}$, and $\Pi_*\ge0$ almost everywhere. The function $\Pi_*$ is the sum of a continuous function and a potential of a positive measure. So at every point it is the limit of its means over small discs, and $\Pi_*\ge0$ everywhere. By Lemma~\ref{lem:signs}(a) $\supp q_*$ is empty.
\end{proof}

\begin{proof}[End of the proof of \eqref{FF}]
In all cases $q_*=0$. By Theorem~\ref{thm:compact}(e) and Lemma~\ref{lem:duality} there is $\Phi_*\in D(\rho)$ with
\[F(\rho)\ge\ell(\Phi_*)\ge\limsup F(W_K)\ge F(W^1)-\eps P_\delta(q^1)>F(\rho).\]
This is a contradiction. So $F(W^1)\le F(\rho)$.
\end{proof}

\section{Interior bounds}\label{sec:interior}

In Sections~\ref{sec:interior} and \ref{sec:boundary} $q$ is admissible, satisfies \eqref{classdelta}, that is,
\[W\ge\delta\ \text{ on }\supp q,\qquad\int_\HH q\le C_0,\]
and $(\Phi,V)$ is a certificate over $W$. The letters $C,c>0$ denote constants that depend only on $\delta,C_0,\mu,\nu$. If they also depend on a compact set $D$ or a number $\rho_0>0$ we write $C(D)$, $C(\rho_0)$. We write $B_t(p)$ for discs in $\HH$, $\rho(p)$ for the height of $p$, and $\oint$ for integrals over circles. Since $W\le\rho$, there is no matter in $\{\rho<\delta\}$.

\subsection{The function \texorpdfstring{$W$}{W}}
\begin{lemma}\label{lem:W}
\begin{enumerate}[label=\textup{(\alph*)}]
\item One has
\begin{equation}\label{Wlow}
W\ge c\min(\rho,1),\qquad \sg\ge c .
\end{equation}
\item For every Lipschitz function $z_0$ with compact support in $\HH$ we have $\int z_0^2|G|^2\le\frac2\delta\int z_0^2q+4\int|dz_0|^2$.
\item If $R=\rho(p)\ge\rho_0$, then $\int_{B_{3R/4}(p)}W^{-1}\dvol\le C(\rho_0)R$.
\item \textup{(Good circles.)} Let $\rho(p)\ge\rho_0$, $t\le\frac34\rho(p)$. For $s$ in a subset of $(\frac t2,t)$ of measure at least $\frac9{10}\cdot\frac t2$ we have $\max_{\partial B_s(p)}W\le C(\rho_0)\min_{\partial B_s(p)}W$. If $t=\frac34\rho(p)$, then also $W\ge c(\rho_0)\rho(p)$ on these circles.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The set $A=\{W\ge\delta\}$ is closed. Its components are unbounded. Otherwise there is a bounded open set $U$ with $\overline U\subset\HH$ that contains a point of $A$ and satisfies $W<\delta$ on $\partial U$, and the subharmonic function $W$ violates the maximum principle in $U$. Next, $A$ meets every disc $\{|p'-p|<R_0\}$, $p\in\HH$, for some $R_0=R_0(\delta,C_0)$: the mean of $G_0q$ over a disc of radius $1$ at height $H\geq 2$ is at most $CC_0(1+\ln H)$, so $W\ge\frac H2$ somewhere in such a disc if $H$ is large. Let $p\notin A$. In $\{W<\delta\}$ there is no matter, so $W$ is a positive harmonic function there. Hence $W(p)\ge\delta$ times the probability that a Brownian motion from $p$ meets $A$ before $\{\rho=0\}$. Suppose first that $\rho(p)\ge\frac\delta2$. We map $\HH$ to the unit disc and $p$ to $0$. The image of $A\subset\{\rho\ge\delta\}$ contains a connected set that joins a disc $\{|w|\le r_0\}$, $r_0=r_0(\delta,R_0)<1$, to the unit circle. By Beurling's projection theorem \cite[Section~3--3]{Ah} the probability is at least the one for the segment $[r_0,1)$, which is positive. If $\rho(p)<\frac\delta2$, the Brownian motion reaches $\{\rho=\frac\delta2\}$ first with probability $2\rho(p)/\delta$. Together this gives the lower bound $c\min(\rho(p),1)$. The bound for $\sg$ follows.

(b) $\Div G=q/W-|G|^2$. Test with $z_0^2$ and use $W\ge\delta$ on $\supp q$.

(c) The function $G_0(p,p')$ is at most $C+\frac1{2\pi}\ln_+(R/|p-p'|)$ for $p\in B=B_{3R/4}$, so the norm of $G_0q$ in $L^2(B)$ is at most $CR$. The set $\{G_0q>\frac12\rho\}\cap B$ has therefore measure at most $C$. On it $W^{-1}\le C(\rho_0)$, and outside it $W^{-1}\le2/\rho$.

(d) Write $W=H_t-N_t$ in the disc $B_{4t/3}(p)$ with $N_t(p')=\frac1{2\pi}\int_{B_{4t/3}(p)}\ln\frac{4t}{|p'-p''|}dq(p'')\ge0$ and $H_t>0$ harmonic. On $\partial B_s(p)$ we have $N_t\le\frac1{2\pi}\int\ln\frac{4t}{|s-|p''-p||}dq(p'')$, and the mean of the right side over $s\in(\frac t2,t)$ is at most $CC_0$. So $N_t\le C$ on the circles $\partial B_s$ for all $s$ outside a set of measure $\frac t{20}$. By Harnack's inequality $H_t$ has a bounded ratio on $B_t$. If $H_t\ge2C$ somewhere on the circle, with a suitable constant $C$, then $W\ge\frac12H_t$ there. Otherwise $W$ is bounded above and, by (a), below. The last claim follows in the same way from $\rho-W\le C$ on good circles if $\rho(p)$ is large and from (a) otherwise.
\end{proof}

\subsection{Global integral bounds}
Let $f_0$ be the solution of
\begin{equation}\label{static}
\begin{gathered}
\Div(W\,d\ln f_0)=2q,\qquad f_0\to1\text{ at infinity},\\
\ln(f_0/a_0^2)\text{ regular at the rod},\quad \ln f_0\text{ regular at the axis}.
\end{gathered}
\end{equation}
The pair $x=y=f_0/W$ belongs to $D(W)$, with equality in \eqref{Dab}. We call it the static pair over $W$. Its mass is $\sg+\frac12\int q=L$ by \eqref{massformula}. Put
\[\mathsf h=\ln f_0-2\ln W,\qquad g_1=\ln\frac{1+\ch}2+\ln\frac{f_0}f .\]

\begin{lemma}\label{lem:global}
\begin{align}
&f\le f_0\le1,\qquad M,\ \Om,\ \hat\kappa,\ c_+\le C,\label{ff0}\\
&\int_\HH h|d\om|^2\le C,\qquad \int_\HH Wu\,(|\varpi|^2+4|\be|^2)=2k\sg\Om\le C,\qquad\int_\HH W|\theta|^2\le C,\label{en1}\\
&2\al'=E-d\mathsf h\quad\text{with}\quad\int_\HH Wu\,|E|^2\le C,\label{en2}\\
&dg_1=E+\tanh\tfrac\tau2\,(\varpi+2\be),\qquad g_1\ge0,\qquad\int_\HH W|dg_1|^2\le C,\label{en3}\\
&\int_\HH W|d\min(v,l)|^2\le Cl\quad\text{for }v=-\ln f_0\text{ and }v=u-\tfrac12,\quad l\ge1 .\label{en4}
\end{align}
\end{lemma}
\begin{proof}
\eqref{ff0}. By \eqref{e12}, $\Div(W\,d\ln(f/f_0))=h|d\om|^2+q(\ch-1)\ge0$. The function $\ln(f/f_0)$ is regular on $\{\rho=0\}$ and tends to $0$ at infinity, so $f\le f_0$. In the same way $\ln f_0\le0$. Since the static pair is in $D(W)$, $\ell(\Phi)\ge-\mu L/\sg\ge-C$. The bounds for $\hat\kappa$ and $\Om$ in the proof of Lemma~\ref{lem:Fbound} use only that there is no matter in $\{\rho<\delta\}$. So $\mu M/\sg\le C(1+M/\sg)^{1/2}+C$, hence $M\le C$, and then $\Om,\hat\kappa\le C$.

\eqref{en1}. The first bound is \eqref{massformula}. By \eqref{superu} the second integral is the flux of $-W\,du$ through infinity minus the flux at $p_+$, that is, $2v_1-c_+=2k\sg\Om$ by Lemma~\ref{lem:scaling}. For the third we test \eqref{superu} with the function $1-\frac1{2u}\in[0,1)$, which vanishes at infinity. This gives $\frac12\int W|\theta|^2\le2k\sg\Om+c_+$.

\eqref{en2}. We apply \eqref{dual} to the static pair, $x=y=\frac12s_0$, $s_0=2f_0/W$. The left side is bounded, and both terms on the right have the same sign. With $A_0=\frac12d\ln s_0$ and \eqref{frame} the second term gives
\[\int_\HH W\,\frac{s_0}S\,u\,\Big[e^{-\tau}|A_0+e^\tau(\al+\be)|^2+e^\tau|A_0+e^{-\tau}(\al-\be)|^2\Big]\le C .\]
The bracket is nonnegative and $s_0/S=f_0/f\ge1$, so the inequality holds without the factor $s_0/S$. The bracket equals $2|A_0+\al|^2+2(\ch-1)(|A_0|^2+|\al|^2)+2\ch|\be|^2+4\sh\,\al\cdot\be$. Since $4|\sh||\al||\be|\le2(\ch-1)|\al|^2+2(\ch+1)|\be|^2$, it is at least $2|A_0+\al|^2-2|\be|^2$. With \eqref{en1} the field $E:=2(A_0+\al)$ satisfies $\int Wu|E|^2\le C$. As $d\ln s_0=d\ln f_0-G$, we have $E=d\ln f_0-2G+2\al'=d\mathsf h+2\al'$.

\eqref{en3}. By \eqref{dS}, $d\ln f=G-2(\ch\,\al+\sh\,\be)$, and $d\tau=\varpi-2(\sh\,\al+\ch\,\be)$, $d\ln(1+\ch)=\tanh\frac\tau2\,d\tau$, $d\ln f_0=E+G-2\al$. Adding, and using $\tanh\frac\tau2\sh=\ch-1$ and $\sh-\tanh\frac\tau2\ch=\tanh\frac\tau2$, one gets the formula for $dg_1$. The bound follows from \eqref{en1}, \eqref{en2} and $u\ge\frac12$.

\eqref{en4}. Test $-\Div(W\,d(-\ln f_0))=2q$ and \eqref{superu} with $\min(v,l)$. The masses of the right sides are bounded. The flux of the first function through the rod is $4\sg$ and that of the second one through $p_+$ is $c_+$.
\end{proof}

\subsection{Mean values and bounds on circles}
\begin{lemma}\label{lem:flow}
Let $v\ge0$ be a function on $\HH$ that is locally bounded up to $\{\rho=0\}$, tends to $0$ at infinity and satisfies $\int_\HH W|dv|^2\le A$. If $R=\rho(p)\ge\rho_0$, then the mean of $v$ over $B_{3R/4}(p)$ is at most $C(\rho_0)(A/R)^{1/2}$.
\end{lemma}
\begin{proof}
Let $B=B_{3R/4}(p)$ and let $\Psi$ be the solution of $\Div(\rho\,d\Psi)=-1_B/|B|$ that is regular on $\{\rho=0\}$ and vanishes at infinity. It is an axisymmetric Newton potential in $\R^3$, and $|d\Psi(p')|\le C(R+|p'-p|)^{-2}$. For $\mathsf b=-\rho\,d\Psi$ we get
\[\frac1{|B|}\int_Bv=\int_\HH v\Div\mathsf b=-\int_\HH\mathsf b\cdot dv\le\Big(\int_\HH\frac{|\mathsf b|^2}W\Big)^{1/2}A^{1/2} .\]
There is no boundary term at $\{\rho=0\}$, because $\mathsf b=O(\rho)$. In $\{\rho<\rho_0\}$ we have $W\ge c\rho$, and this part of the last integral is at most $CR^{-3}$. The rest of $\HH$ is covered by discs $B'$ as in Lemma~\ref{lem:W}(c), of height $\rho'$ and at distance $d'$ from $p$, with bounded overlap. There $|\mathsf b|^2\le C\rho'^2(R+d')^{-4}$ and $\int_{B'}W^{-1}\le C\rho'$. The sum is at most $C\int_\HH\rho(R+|p'-p|)^{-4}\dvol\le C/R$.
\end{proof}

\begin{lemma}\label{lem:circles}
Let $R=\rho(p)\ge\rho_0$. There is a circle $\partial B_s(p)$, $\frac R2<s<\frac{3R}4$, on which $-\ln f_0\le C(\rho_0)$, $u\le C(\rho_0)$ and $W\ge c(\rho_0)R$. Moreover
\begin{equation}\label{hbound}
\begin{gathered}
|\mathsf h+2\ln R|\le C(\rho_0)\quad\text{ on }B_{R/2}(p),\\
\int_{B_{R/4}(p)}\big(|G|^2+|d\mathsf h|^2+|\al'|^2+|\be|^2+|\varpi|^2+|\theta|^2\big)\dvol\le C(\rho_0) .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Let $v$ be the sum of $\min(-\ln f_0,l)$ and $\min(u-\frac12,l)$. By \eqref{en4} and Lemma~\ref{lem:flow} its mean over $B_{3R/4}(p)$ is at most $C(l/R)^{1/2}$. By Lemma~\ref{lem:W}(d) there is a set of radii $s\in(\frac{3R}8,\frac{3R}4)$ of measure at least $\frac9{10}\cdot\frac{3R}8$ with $W\ge cR$ on the circles, and on the union of these circles $\int|dv|^2\le Cl/R$. So for some $s\in(\frac R2,\frac{3R}4)$ the mean of $v$ over the circle is at most $C(l/R)^{1/2}$ and $s\oint|dv|^2\le Cl/R$. Hence $v\le C_1(l/R)^{1/2}\le C_1(l/\rho_0)^{1/2}$ on this circle. We choose $l$ so large that the last number is less than $l$. Then neither of the two minima is attained by $l$, and the first claim follows. On the circle $cR\le W\le2R$, so $|\mathsf h+2\ln R|\le C$ there. Since $\Div(W\,d\mathsf h)=0$, the maximum principle gives the first bound in \eqref{hbound}.

The bound for $|G|^2$ is Lemma~\ref{lem:W}(b). Let $z_0$ be a cut-off function with $z_0=1$ on $B_{R/4}(p)$ and support in $B_{R/2}(p)$, and let $\mathsf h'=\mathsf h+2\ln R$. From $\Lap\mathsf h+G\cdot d\mathsf h=0$ we get
\[\int z_0^2|d\mathsf h|^2=\int z_0^2\,\mathsf h'\,G\cdot d\mathsf h-2\int z_0\mathsf h'\,dz_0\cdot d\mathsf h\le\frac12\int z_0^2|d\mathsf h|^2+C\int z_0^2|G|^2+C\int|dz_0|^2 .\]
The other bounds follow from Lemma~\ref{lem:global}, $u\ge\frac12$ and $W\ge c(\rho_0)$ on $B_{R/2}(p)$.
\end{proof}

\subsection{Killing currents and decay}
\begin{lemma}\label{lem:currents}
Let $K$ be a Killing field of the target and write $K(\Phi)=k_1\hat V+k_2\hat N$. There is a function $k_3$ with $\nabla_aK=k_3(\al_a\hat N+\be_a\hat V)$, and
\begin{equation}\label{killing}
dk_1=-k_2\varpi+k_3\be,\qquad dk_2=-k_1\varpi+k_3\al,\qquad dk_3=-4(k_1\be-k_2\al).
\end{equation}
The current
\begin{equation}\label{ck}
c_K=Wu\,(k_3\be-k_1\theta+k_2\varpi)
\end{equation}
satisfies $\Div c_K=0$, also where $q>0$.
\end{lemma}
\begin{proof}
The covariant derivative of a Killing field on a surface is a multiple $k_3$ of the skew map $\mathsf J$ with $\mathsf J\hat V=\hat N$, $\mathsf J\hat N=\hat V$, and $d\Phi_a=\al_a\hat V+\be_a\hat N$. Together with $\nabla\hat V=\varpi\hat N$, $\nabla\hat N=\varpi\hat V$ this gives the first two equations of \eqref{killing}. The third is the equation $\nabla^2K=-{\rm Riem}(K,\cdot)$ with the curvature of the target. The current is $c_K=W(\ip V{\nabla K}-\ip{\nabla V}K)$. Along $\Phi$ the field $K$ satisfies the Jacobi equation up to the term $\nabla_{\LW\Phi}K=k_3\,\mathsf J\LW\Phi$. By \eqref{E1} the vector $\LW\Phi$ is parallel to $V$, so $\ip V{\mathsf J\LW\Phi}=0$. Since $V$ is a Jacobi field, $\Div c_K=0$.
\end{proof}

\begin{proposition}\label{prop:morrey}
There are $a_1>0$ and $C$, depending on $\rho_0$ and the constants above, such that for $R=\rho(p)\ge\rho_0$ and $t\le\frac R8$
\begin{equation}\label{morrey}
\int_{B_t(p)}\big(|\be|^2+|\varpi|^2+|\theta|^2\big)\dvol\le C\Big(\frac tR\Big)^{2a_1},\qquad u\le C\ \text{ on }\{\rho\ge\rho_0\}.
\end{equation}
\end{proposition}
\begin{proof}
Put $\mathsf n=Wu(|\varpi|^2+4|\be|^2)$ and $\mathsf n(B)=\int_B\mathsf n$. We call a radius $s\in(\frac t2,t)$ good if the ratio in Lemma~\ref{lem:W}(d) is bounded and
\begin{gather*}
s\oint_{\partial B_s}\big(|\al|^2+|\be|^2+|\varpi|^2+|\theta|^2\big)\le C ,\\
s\oint_{\partial B_s}\mathsf n\le C\int_{B_t\setminus B_{t/2}}\mathsf n,\qquad s\oint_{\partial B_s}W|\theta|^2\le C\int_{B_t\setminus B_{t/2}}W|\theta|^2 .
\end{gather*}
By Lemma~\ref{lem:circles} the constant can be chosen so that good radii exist for all $t\le\frac R4$. On a good circle the oscillation of $\ln u$ is at most $\oint|\theta|\le C$.

\emph{Decay of $\mathsf n$.} Let $s$ be good and put $e=\oint_{\partial B_s}(|\varpi|+|\be|)$, so $e^2\le Cs\oint(|\varpi|^2+|\be|^2)$ and $e\le C$. The Killing fields of the target form a space of dimension three, and at a given point $(k_1,k_2,k_3)$ can be prescribed. Take $K$ with $(k_1,k_2,k_3)=(1,0,0)$ at one point of $\partial B_s$. By \eqref{killing} and Gronwall's inequality along the circle, $|k_2|+|k_3|\le Ce$ and $|k_1-1|\le Ce^2$ on $\partial B_s$. By \eqref{superu} and Lemma~\ref{lem:currents}, with the outward normal $n$,
\[\mathsf n(B_s)=-\oint Wu\,\theta_n=\oint Wu\,\big[(k_1-1)\theta_n-k_2\varpi_n-k_3\be_n\big]\le C\max_{\partial B_s}(Wu)\,e^2\le Cs\oint_{\partial B_s}\mathsf n .\]
In the last step we used that $Wu$ has a bounded ratio on the circle. So $\mathsf n(B_{t/2})\le\mathsf n(B_s)\le C(\mathsf n(B_t)-\mathsf n(B_{t/2}))$, and $\mathsf n(B_{t/2})\le\frac C{1+C}\mathsf n(B_t)$. By iteration and \eqref{en1}, $\mathsf n(B_t)\le C(t/R)^{2a_1}$.

\emph{Decay of $\theta$.} Let $s$ be good and $u_s=\min_{\partial B_s}u$. By \eqref{superu} $u\ge u_s$ in $B_s$. We test \eqref{superu} with $1-u_s/u$:
\begin{align*}
u_s\int_{B_s}W|\theta|^2&\le\mathsf n(B_s)+\oint W u|\theta|\Big(1-\frac{u_s}u\Big)\\
&\le\mathsf n(B_s)+C\,u_s\Big(\oint W|\theta|\Big)\Big(\oint|\theta|\Big)\le\mathsf n(B_s)+C\,u_s\,s\oint W|\theta|^2 .
\end{align*}
Divide by $u_s\ge\frac12$. As before we obtain $\int_{B_t}W|\theta|^2\le C(t/R)^{2a_1}$ with a smaller $a_1$, since $\int_\HH W|\theta|^2\le C$. With $W\ge c(\rho_0)$ on $B_{R/2}(p)$ the first claim follows.

\emph{The bound for $u$.} Let $t_i=2^{-i}\frac R4$ and let $s_i\in(\frac{t_i}2,t_i)$ be good. Let $M_i$ and $u_i$ be the maximum and the minimum of $u$ on $\partial B_{s_i}$. We test \eqref{superu} in $B_{s_i}$ with $v=\min\big((u-M_i)_+,u_{i+2}-M_i\big)$ if $u_{i+2}>M_i$. Since $v=u_{i+2}-M_i$ on $B_{s_{i+2}}$ and $W\ge c$,
\[c\,(u_{i+2}-M_i)^2\le\int W|dv|^2\le(u_{i+2}-M_i)\,\mathsf n(B_{s_i}),\qquad\text{so}\quad u_{i+2}\le M_i+C2^{-2a_1i} .\]
The oscillation of $\ln u$ on $\partial B_{s_i}$ is at most $C(s_i\oint|\theta|^2)^{1/2}\le C2^{-a_1i}$. So \[M_{i+2}\le(M_i+C2^{-2a_1i})\exp(C2^{-a_1i}),\] and all $M_i$ are bounded by $C(1+M_0+M_1)$. A similar comparison between $\partial B_{s_0}$, $\partial B_{s_1}$ and the circle of Lemma~\ref{lem:circles}, on which $u\le C$, bounds $M_0$ and $M_1$. Here the discs $B_{s_0}\subset B_s$ have comparable radii, and the capacity of $B_{s_0}$ in $B_s$ is bounded below as before. As $u$ is continuous, $u(p)=\lim M_i\le C$.
\end{proof}

\subsection{Bounds on compact sets}
\begin{proposition}\label{prop:compactbounds}
Let $D_\rho=\{\rho_0\le\rho\le1/\rho_0\}$. On $D_\rho$ the functions $\ln u$ and $L_1:=g_1-\mathsf h=\ln\frac{W^2(1+\ch)}{2f}$ have Hölder norms bounded by $C(\rho_0)$ on discs of radius $\rho_0/16$, and $0\le g_1\le C(\rho_0)$. In particular $f\ge c(\rho_0)$ and $\ch\le C(\rho_0)$ on $D_\rho$.
\end{proposition}
\begin{proof}
For $\ln u$ this is \eqref{morrey} and Morrey's lemma. By \eqref{en2} and \eqref{en3} $dL_1=2\al'+\tanh\frac\tau2(\varpi+2\be)$, so by \eqref{frameeq}
\[\Div(W\,dL_1)=-2W\be\cdot\varpi+\Div\big(W\tanh\tfrac\tau2(\varpi+2\be)\big) .\]
On a neighbourhood of $D_\rho$ we have $c\le W\le C$, the function $g=-2W\be\cdot\varpi$ satisfies $\int_{B_t}|g|\le Ct^{2a_1}$, and the field under the divergence satisfies $\int_{B_t}|\cdot|^2\le Ct^{2a_1}$. The logarithmic potential $\psi_0$ of $g1_{B}$, for a fixed disc $B$, oscillates by at most $Ct^{a_1}$ on discs of radius $t$, and testing $\Lap\psi_0=g$ with $z_0^2(\psi_0-\psi_0(p))$ gives $\int_{B_t(p)}|d\psi_0|^2\le Ct^{2a_1}$. So $L_1$ solves $\Div(W\,dL_1)=\Div\mathsf F$ with $\int_{B_t}|\mathsf F|^2\le Ct^{2a_1}$. Comparison with solutions of $\Div(W\,dv)=0$ on discs and the theorem of De Giorgi and Nash show $\int_{B_t}|dL_1|^2\le Ct^{2a_2}$, $a_2>0$. This is the Hölder bound. Since $\mathsf h$ is bounded on $D_\rho$ by \eqref{hbound}, the oscillation of $g_1$ on such discs is bounded. Its means over discs of radius $\frac34\rho$ are bounded by \eqref{en3} and Lemma~\ref{lem:flow}. So $g_1\le C$. Finally $f_0=W^2e^{\mathsf h}\ge c$.
\end{proof}

\subsection{The tail of the potential}
\begin{lemma}\label{lem:tail}
Let $T_1=4u|\al'||\theta|$ and let $S_1\ge2\rho(p)+2$. Then
\[\int_{\{|p'-p|\ge S_1,\ \rho'\ge\rho_0\}}G_0(p,p')\,T_1(p')\dvol(p')\le\frac{C(\rho_0)\,\rho(p)}{S_1} .\]
\end{lemma}
\begin{proof}
Cover $\{\rho'\ge\rho_0\}$ by discs $B_i=B_{\rho_i/4}(p_i)$, $\rho_i=\rho(p_i)$, with bounded overlap of the discs $B_{\rho_i/2}(p_i)$, and let $d_i=|p_i-p|$. By Lemma~\ref{lem:circles} and \eqref{morrey} $\int_{B_i}T_1\le Ce_i$ with $e_i^2=\int_{B_i}W|\theta|^2$, so $\sum e_i^2\le C$. Since $G_0(p,p')\le C\rho(p)\rho'/|p-p'|^2$, the integral is at most
\[C\rho(p)\sum_{d_i\ge cS_1}\frac{\rho_i}{d_i^2}\,e_i\le C\rho(p)\Big(\sum_{d_i\ge cS_1}\frac{\rho_i^2}{d_i^4}\Big)^{1/2}\le C\rho(p)\Big(\int_{|p'-p|\ge cS_1}\frac{\dvol}{|p'-p|^4}\Big)^{1/2}\le\frac{C\rho(p)}{S_1}.\qedhere\]
\end{proof}

\section{Bounds near the axis and the horizon}\label{sec:boundary}

There is no matter in $\{\rho<\delta\}$, and here the equations are those of harmonic maps. The pictures of Section~\ref{sec:pictures} then turn the axis, the rod and the poles into ordinary points.

\subsection{Coordinates in the strip}
In $\{\rho<\delta\}$ the function $W$ is harmonic and vanishes on $\{\rho=0\}$. By reflection and \eqref{Wlow} it has bounded derivatives of all orders in $\{\rho<\frac\delta2\}$, and $W/\rho\in[c,1]$ is a smooth function of $(\rho^2,z)$. Let $\tilde W$ be the harmonic conjugate with $\partial_z\tilde W=\partial_\rho W\ge c$ on $\{\rho=0\}$. For small $\rho_1$ the conformal map $\zeta=\tilde W+iW$ is a bi-Lipschitz map of a neighbourhood of $\{\rho=0\}$ onto the strip $T=\{0<W<4\rho_1\}$, with bounds for the derivatives of both maps. The equations \eqref{e12}, \eqref{e34} without matter, \eqref{frameeq} and \eqref{Xi} are invariant under conformal maps, if $W$ is regarded as a function.

\emph{In this section we use $\zeta$ as coordinate in $T$ and write again $z+i\rho$ for it. So $W=\rho$ in $T$, and the rod is $\{\rho=0,|z|<\sg\}$, after a translation.} Its length is $2\sg$ by \eqref{sigma}. The functions $a_0,b_0$ are those of Section~\ref{sec:pictures} in the new coordinates. Near points of the axis away from the poles we put $a_0=1$, and near inner points of the rod $b_0=1$. The equation \eqref{pictureLap} shows that $\rho^{-1}\Div(\rho\,d\,\cdot\,)$ is the flat Laplacian of the picture. Balls, distances and lengths of $1$-forms refer to the flat metric of the picture, unless we say otherwise. We call a function on a picture \emph{smooth and symmetric} if it is a smooth function of $(a_0^2,b_0^2)$ (or of $(z,\rho^2)$), and all bounds for such functions are bounds for all derivatives with constants $C$. The number $\rho_1$ depends only on the constants in \eqref{classdelta} and on $\mu,\nu$.

The static function $f_0$ satisfies
\begin{equation}\label{f0a}
c\,a_0^2\le f_0\le C a_0^2\qquad\text{in }T'=\{\rho<\rho_1\}.
\end{equation}
Indeed, let $f_S=(r_1+r_2-2\sg)/(r_1+r_2+2\sg)$, where $r_1,r_2$ are the distances to the two ends of the rod. This is the Schwarzschild solution of $\Div(\rho\,d\ln f_S)=0$. The function $\ln(f_0/f_S)$ is regular on $\{\rho=0\}$, tends to zero at infinity and is bounded on $\{\rho=\rho_1\}$ by Proposition~\ref{prop:compactbounds}. By the maximum principle it is bounded in $T'$. Near an end of the rod $f_S/a_0^2$ is smooth, symmetric and positive.

\subsection{The twist map}
By \eqref{e12} the form $h\,{*}d\om$ is closed in $T$. We define
\begin{equation}\label{twist}
\Theta=\frac{\rho^2}f,\qquad d\psi=h\,{*}d\om,\qquad\Lambda=(\Theta,\psi)
\end{equation}
and regard $\Lambda$ as a map into the hyperbolic plane with the metric $(d\Theta^2+d\psi^2)/\Theta^2$. The equations \eqref{e12} say
\begin{equation}\label{harm}
\rho^{-1}\Div(\rho\,d\ln\Theta)=-\frac{|d\psi|^2}{\Theta^2},\qquad\Div(\rho\,\Theta^{-2}d\psi)=0 ,
\end{equation}
that is, $\Lambda$ is a harmonic map in the pictures. On each component of the axis $\psi$ is constant, because $h=0$ there. We treat the parts $\{z>-\frac\sg2\}$ and $\{z<\frac\sg2\}$ of $T$ separately, and in the first one we normalise $\psi=0$ on the upper axis $\{z>\sg\}$. The second part is treated in the same way with the lower axis.

\begin{proposition}\label{prop:Lambda}
In $T'=\{\rho<\rho_1\}$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $c\,a_0^2\le f\le Ca_0^2$, $c\,b_0^2\le\Theta\le Cb_0^2$, $|\psi|\le C\Theta^2$, $|d\psi|\le Cb_0^3$ and $\frac Wf|d\om|\le Cb_0$.
\item $v=\ln(f/a_0^2)$ and $\psi_1=\psi/\Theta^2$ are smooth and symmetric, with bounds. On the rod and its ends $\om=\Om+a_0^2\chi$ with $\chi$ smooth and symmetric, with bounds. Near the axis $\om$ is smooth and symmetric, with bounds.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1: an integrable bound for a distance.} Let $\Theta_0=\rho^2/f_0$ and $\Lambda_0=(\Theta_0,0)$. This map is also harmonic. By \eqref{f0a} $\Theta_0$ is comparable to $b_0^2$. Let $\mathsf d$ be the hyperbolic distance of $\Lambda$ and $\Lambda_0$. From
\[2\cosh\mathsf d=\frac\Theta{\Theta_0}+\frac{\Theta_0}\Theta+\frac{\psi^2}{\Theta\Theta_0},\qquad 1\le\frac\Theta{\Theta_0}=\frac{f_0}f\le e^{g_1},\]
we get $\mathsf d\le C+g_1+\ln(1+\psi^2/\Theta_0^2)$. For a vertical line $z=\text{const}$ put $\mathsf j(z)=\int_0^{\rho_1}(\rho|dg_1|^2+h|d\om|^2)d\rho$. By \eqref{en1} and \eqref{en3} $\int\mathsf j\,dz\le C$. Since $g_1\le C$ on $\{\rho=\rho_1\}$, the Cauchy--Schwarz inequality gives on this line
\begin{equation}\label{line}
g_1(\rho)\le C+C\,\mathsf j+\tfrac18\ln\tfrac1\rho .
\end{equation}

\emph{Lines that end on the upper axis.} For fixed $z>\sg$ the formula $b_0^2=R-(z-\sg)$ shows $\Theta_0(\rho')\le C\frac{\rho'}\rho\Theta_0(\rho)$ for $\rho'<\rho$. We have $h=\Theta^2/\rho\le\Theta_0^2e^{2g_1}/\rho$. Hence
\[\psi(\rho)^2\le\mathsf j\int_0^\rho h\,d\rho'\le C\,\mathsf j\,e^{C\mathsf j}\,\frac{\Theta_0(\rho)^2}{\rho^2}\int_0^\rho\rho'^{\,1-\frac14}d\rho'\le C\,\mathsf j\,e^{C\mathsf j}\rho^{-1/4}\Theta_0(\rho)^2 .\]
So $\mathsf d\le C(1+\mathsf j+\ln\frac1\rho)$ on this line.

\emph{Lines that end on the rod.} On $\{|z|\le3,\frac{\rho_1}2\le\rho\le2\rho_1\}$ the function $\Theta$ is bounded above and below by Proposition~\ref{prop:compactbounds}, and $\int|d\psi|^2\le C\int h|d\om|^2\le C$. As $\psi$ solves the second equation of \eqref{harm}, its oscillation on $\{\rho=\rho_1,|z|\le2\}$ is bounded. Since $\sg\le1$, there are lines with $|z|\le2$ that end on the upper axis and have $\mathsf j\le C$, and there $|\psi|\le C$ at $\rho=\rho_1$. So $|\psi(\rho_1,z)|\le C$ for $|z|\le\sg$, and on the line
\[\psi(\rho)^2\le C+2\,\mathsf j\int_\rho^{\rho_1}h\,d\rho'\le C\big(1+\mathsf j\,e^{C\mathsf j}\rho^{-1/4}\big).\]
Moreover $\Theta_0\ge cb_0^2\ge c(\sg-z)$. So $\mathsf d\le C(1+\mathsf j+\ln\frac1\rho+\ln\frac1{\sg-z})$ on this line.

\emph{Step 2: $\mathsf d\le C$.} In the coordinates $(\rho,z)$ the integral of $\mathsf d$ over unit pieces of the strip is bounded, by Step 1. The volume elements of the pictures are $\rho\,d\rho dz$ and, near the poles, $\frac{\rho}{2R}d\rho dz$, up to constants. So $\mathsf d$ is bounded in $L^1$ of the pictures. The distance of two harmonic maps into the hyperbolic plane is a subsolution \cite[p.~273]{JK}: $\Lap^{\rm pict}\mathsf d\ge0$ where $\rho>0$. For each certificate $\mathsf d$ is bounded in the pictures by Definition~\ref{def:regular}. The set $\{\rho=0\}$ consists of surfaces of codimension two, and so $\mathsf d$ is a subsolution in the full balls. The mean value inequality gives $\mathsf d\le C$ on a smaller strip. We change $\rho_1$ accordingly. Hence $c\le\Theta/\Theta_0\le C$ and $|\psi|\le C\Theta$.

\emph{Step 3: $|\psi|\le C\Theta^2$.} From \eqref{harm} one computes
\begin{equation}\label{psi1}
\Div(\rho\,\Theta^2d\psi_1)=2\rho\,|d\psi|^2\,\psi_1,\qquad\psi_1=\frac\psi{\Theta^2} .
\end{equation}
So $|\psi_1|$ is a subsolution of the operator $\Div(\rho\Theta^2d\,\cdot)$. Since $\Theta^2$ is comparable to $b_0^4$, this operator is uniformly elliptic in the picture with $\eta\in\R^6$. There $|\psi_1|\le C/\Theta\le C/b_0^2$ is bounded in $L^2$. For each certificate $\psi=O(b_0^4)$ by Definition~\ref{def:regular}, so $|\psi_1|$ is bounded and the axis is removable. By \cite[Theorem 8.17]{GT} $|\psi_1|\le C$.

\emph{Step 4: derivatives.} Let $p$ be a point with $b=b_0(p)$ and consider the ball $B$ of radius $\frac b2$ about $p$ in the picture. There $b_0$ is comparable to $b$. The map $b^{-2}\Lambda$ is harmonic with values in a fixed ball of the hyperbolic plane, and Cheng's estimate \cite{Ch} gives $|d\ln\Theta|\le C/b$ in the ball $B'$ of half the radius. Scaled elliptic estimates give corresponding bounds for all derivatives. The second equation in \eqref{harm} is linear in $\psi$, so $|d\psi(p)|\le\frac Cb\sup_{B'}|\psi|\le Cb^3$. As $\frac Wf|d\om|=|d\psi|/\Theta$, (a) is proved.

For (b) we use that $\ln a_0^2$ is harmonic in the picture for $a_0>0$. So by \eqref{harm} and \eqref{psi1}
\begin{equation}\label{vpsi}
\begin{gathered}
\Lap^{(2)}v=\mathcal N,\qquad\Lap^{(6)}\psi_1-2\,dv\cdot d\psi_1=2\,\mathcal N\psi_1,\\
\mathcal N=\frac{|d\psi|^2}{\Theta^2}=\Theta^2\,|d\psi_1+2\psi_1d\ln\Theta|^2,\qquad\Theta=b_0^2e^{-v},
\end{gathered}
\end{equation}
where $\Lap^{(2)}$ and $\Lap^{(6)}$ are the Laplacians of the pictures with $\eta\in\R^2$ and $\eta\in\R^6$. Since $|d\ln\Theta|\le C/b_0$, $\mathcal N$ is a polynomial in the first derivatives with bounded coefficients, and it is bounded by (a). So $v$ is bounded in $W^{2,p}$ for all $p<\infty$, and then $\psi_1$, and a bootstrap argument gives (b) for $v$ and $\psi_1$. Finally
\begin{equation}\label{omfrompsi}
d\om=\mp\rho\,{*}\big(d\psi_1+2\psi_1d\ln\Theta\big),\qquad \rho\,{*}\frac{db_0}{b_0}=\pm a_0\,da_0 ,
\end{equation}
so $\partial_{a_0}\om/a_0$ and $\partial_{b_0}\om/(a_0^2b_0)$ are smooth and symmetric, and $\om=\Om$ on the rod.
\end{proof}

\subsection{The Jacobi field}
\begin{lemma}[Harnack inequality]\label{lem:harnack}
Let $\Phi$ satisfy \eqref{e12} without matter in a ball of a picture, with $\frac Wf|d\om|\le C$. Let $(\eta_1,\eta_2)$ be a solution of \eqref{e34} without matter that is regular in the sense of the first item of Definition~\ref{def:cert}, with $\gamma=-\eta_1\ge0$ and $|\eta_2|\frac Wf\le\gamma$. Then $\sup\gamma\le C\inf\gamma$ on the ball of half the radius.
\end{lemma}
\begin{proof}
Since $\Div(h\,d\om)=0$, the first equation in \eqref{e34} is
\begin{equation}\label{gammaeq}
\Div(W\,d\gamma)=-2\Div(\eta_2\,h\,d\om)-2h|d\om|^2\gamma .
\end{equation}
Put $\mathsf b=\frac{\eta_2W}{f\gamma}\cdot\frac Wfd\om$, so $|\mathsf b|\le C$. As $h=W\cdot W^2/f^2$, the equation is $\Div\big(W(d\gamma+2\gamma\mathsf b)\big)+2W\big|\frac Wfd\om\big|^2\gamma=0$. In the picture this is a uniformly elliptic linear equation in divergence form with bounded coefficients, and $\gamma$ is a solution also on $\{\rho=0\}$ because it is regular. The claim is \cite[Theorem 8.20]{GT}.
\end{proof}

If $\nu>0$ we write $\mathsf D=\partial_z$ in a fixed ball $B_+$ about $p_+$ (in the coordinates of this section, so $\mathsf D=\partial_{\tilde W}$), and there
\begin{equation}\label{Vr}
V=V^r-c_+\mathsf D\Phi .
\end{equation}
Outside $B_+$, and for $\nu=0$, let $V^r=V$. The components of $V^r$ are $-\gamma^r$ and $\eta_2^r$. In $B_+$ the field $V^r$ is a Jacobi field, and it is regular at $p_+$ by Definition~\ref{def:cert}.

\begin{proposition}\label{prop:V}
In $T'$ the function $\gamma^r$ is smooth and symmetric, with bounds. On the rod and its ends $\eta_2^r=a_0^2\chi'$ with $\chi'$ smooth and symmetric, with bounds, and near the axis $\eta_2^r$ is smooth and symmetric, with bounds. Consequently in $T'$, with $|\cdot|$ now the length in the half-plane,
\begin{equation}\label{stripbounds}
|\tau|\le CW\ \text{ in }T',\qquad u\le C,\quad |\be|+|\varpi|+|\theta|\le C,\quad|\al'|\le\frac C\rho\ \text{ in }T'\setminus B_+ .
\end{equation}
If $\nu=0$, then \eqref{stripbounds} holds in all of $T'$. In $B_+$ one has $c(1+c_+/|\zeta|)\le\gamma\le C(1+c_+/|\zeta|)$.
\end{proposition}
\begin{proof}
\emph{Step 1: a first bound for $\gamma$.} On $\{\rho=\rho_1\}$ we have $\gamma=2u\ch\le C$ by Proposition~\ref{prop:compactbounds}. By Lemma~\ref{lem:harnack} $\gamma\le C$ in $T'$ at a fixed distance from $p_+$, and everywhere if $\nu=0$. Let $\nu>0$, and let $|x|=(a_0^2+b_0^2)^{1/2}=(2|\zeta|)^{1/2}$ be the distance to $p_+$ in the picture. Harnack's inequality on spherical shells shows that $\gamma$ is comparable to its mean $A(t)$ over the sphere $|x|=t$. We integrate \eqref{gammaeq} over $\{|x|<t\}$. By \eqref{poleu} the point $p_+$ contributes $-8\pi^2c_+$, so
\[|A'(t)|\le Ct^{-3}\Big(c_++\int_0^tA(s)s^3ds\Big)+CA(t),\qquad t\le t_0,\qquad A(t_0)\le C .\]
For a given certificate the number $\mathsf y=\sup_{t\le t_0}t^2A(t)$ is finite. We integrate from $t$ to $t_0$ and obtain $t^2A(t)\le C+C\mathsf y\,t_0$. For a small fixed $t_0$ this gives $\mathsf y\le C$. So $\gamma\le C(1+|x|^{-2})$.

\emph{Step 2: the twist potential.} By \eqref{e34} there is a function $\psi'$ with $d\psi'=h\,{*}(d\eta_2-2\eta_1d\om)$, and $\psi'=0$ on the upper axis. This is the variation of $\psi$. So $V$ corresponds to the Jacobi field $\Lambda'=(\gamma\Theta,\psi')$ along the harmonic map $\Lambda$, and $V^r$ corresponds to $\Lambda'^r=\Lambda'+c_+\mathsf D\Lambda$. Let $\mathsf m=\min(a_0,b_0)$. In balls of radius $\frac{\mathsf m}4$ the pair $(\eta_1,\frac Wf\eta_2)$ solves a linear elliptic system whose scaled coefficients are bounded, and both functions are bounded by $\gamma$. Therefore $\frac Wf|d\eta_2|\le\frac C{\mathsf m}\sup\gamma$ and
\[|d\psi'|\le\frac{W^2}f\Big(\frac Wf|d\eta_2|+2\gamma\frac Wf|d\om|\Big)\le\frac{Cb_0^2}{\mathsf m}\,\sup\gamma .\]
We integrate along the arc $|x|=\text{const}$ from the axis, and near inner points of the rod along vertical lines from $\{\rho=\rho_1\}$. The result is
\begin{equation}\label{psip}
|\psi'|\le C(1+|x|^{-2})\,b_0^2\Big(1+\ln_+\frac{b_0}{a_0}\Big),
\end{equation}
where the factor $1+|x|^{-2}$ is needed near $p_+$ only.

\emph{Step 3: $|\Lambda'^r|\le C$.} Here the length is that of the hyperbolic plane, so $|\Lambda'|^2=\gamma^2+\psi'^2/\Theta^2$. From Proposition~\ref{prop:Lambda} and $\mathsf Da_0^2=a_0^2/|\zeta|$, $\mathsf Db_0^2=-b_0^2/|\zeta|$ one finds $|\mathsf D\Lambda|\le C|x|^{-2}$. So by Steps 1 and 2 $|\Lambda'^r|$ is bounded in $L^1$ of the pictures. The length of a Jacobi field along a harmonic map into a surface of nonpositive curvature is a subsolution \cite[(32)--(34)]{JK}. For each certificate it is bounded, so $\{\rho=0\}$ is removable, and the mean value inequality gives $|\Lambda'^r|\le C$ on a smaller strip. That is, $|\gamma^r|\le C$ and $|\psi'^r|\le Cb_0^2$.

\emph{Step 4: smoothness.} The variation of $\psi_1$ in the direction $V^r$ is $\psi_1'=\psi'^r/\Theta^2-2\gamma^r\psi_1$, so $|\psi_1'|\le Cb_0^{-2}$. This is bounded in $L^2$ of the picture with $\eta\in\R^6$. The pair $(\gamma^r,\psi_1')$ solves the linearisation of \eqref{vpsi},
\begin{equation}\label{linsys}
-\Lap^{(2)}\gamma^r=\mathcal N',\qquad\Div\big(\rho\Theta^2(d\psi_1'+2\gamma^rd\psi_1)\big)=2\rho\Theta^2\big(\mathcal N'\psi_1+\mathcal N\psi_1'+2\gamma^r\mathcal N\psi_1\big),
\end{equation}
\[\mathcal N'=2\gamma^r\mathcal N+2\Theta^2(d\psi_1+2\psi_1d\ln\Theta)\cdot(d\psi_1'+2\psi_1'd\ln\Theta+2\psi_1d\gamma^r).\]
By scaled estimates $|d\gamma^r|\le C/b_0$, and $\Theta\le Cb_0^2$. So the second equation is a linear equation for $\psi_1'$ with bounded coefficients and with bounded inhomogeneous terms, one of them in divergence form. For each certificate $\psi_1'$ is bounded, so the axis is removable. By \cite[Theorem 8.17]{GT} $|\psi_1'|\le C$. Since the coefficients are smooth and symmetric, $L^p$ estimates for the two equations in turn give the bounds for all derivatives. As in \eqref{omfrompsi}, $d\eta_2^r=\mp\rho\,{*}(d\psi_1'+2\psi_1'd\ln\Theta+2\psi_1d\gamma^r)$, and this gives the claim for $\eta_2^r$.

\emph{Step 5: the frame.} Let first $\nu=0$ or let $p$ be outside $B_+$. We have $\gamma\ge2u\ge1$ and $\tanh\tau=\eta_2W/(f\eta_1)=W\mathsf g$ with a smooth symmetric function $\mathsf g$. So $|\tau|\le CW$, and $u=\frac12\gamma(1-W^2\mathsf g^2)^{1/2}$ is smooth and symmetric. In the half-plane metric the forms $d(a_0^2)=d(R+z)$ and $d(b_0^2)$ have length at most $2$, so smooth symmetric functions have bounded gradients. Hence $|\theta|+|d\tau|\le C$. By \eqref{dS} and $S=2f/W$ we have $d\om/S=\frac W{2f}d\om$, which is bounded because $|d\om|\le C(a_0|\zeta|^{-1/2}+a_0^2)$ near a pole and $W/f\le Cb_0/a_0$. Finally
\begin{gather*}
\varpi=d\tau-2\frac{d\om}S,\qquad\be=-\ch\,\frac{d\om}S+\tfrac12\sh\,d\ln S,\\
2\al'=d\ln\Theta-(\ch-1)d\ln S+2\sh\,\frac{d\om}S,
\end{gather*}
and $|d\ln S|+|d\ln\Theta|\le C/\rho$. This proves \eqref{stripbounds}.

In $B_+$ we have
\begin{equation}\label{gammapole}
\gamma=\gamma^r+c_+\Big(\frac1{|\zeta|}+\mathsf Dv\Big),\qquad \eta_2=\eta_2^r-c_+\Big(\frac{a_0^2\chi}{|\zeta|}+a_0^2\,\mathsf D\chi\Big),\qquad|\mathsf Dv|+|\mathsf D\chi|\le C ,
\end{equation}
because $\mathsf D$ of a smooth symmetric function is bounded. With $\gamma\ge1$ this gives the two-sided bound for $\gamma$, and $|\eta_2|\le Ca_0^2(1+c_+/|\zeta|)$, so $|\tau|\le CW$.
\end{proof}

\subsection{The response function near a pole}
\begin{lemma}\label{lem:Xipole}
Let $\zeta$ be the coordinate of $T$ with origin at $p_+$, $\zeta=|\zeta|e^{i\vartheta}$. There is exactly one solution $\Xi$ of \eqref{Xi}, \eqref{Xibdry} for which $n:=\Xi-c_+(1+\cos\vartheta)/|\zeta|$ is bounded near $p_+$. Moreover
\begin{equation}\label{nbounds}
|\Lap n|\le C\Big(\frac{c_+}{|\zeta|^2}+\frac1{|\zeta|}\Big),\qquad n=2\gamma^r+2c_+\mathsf Dv\ \text{ on the axis},\qquad n=C_I\ \text{ on the rod}
\end{equation}
near $p_+$, and $\Xi_1=c_+\cos\vartheta/|\zeta|+O(1)$. The tensor \eqref{stress} satisfies $\mathcal E=O(1/|\zeta|)$ at $p_+$ and at $p_-$.
\end{lemma}
\begin{proof}
By \eqref{m} $\Lap \Xi_1=-4\ip{\nabla_aV}{d\Phi_a}$. For a Jacobi field that comes from a variation $(\eta_1,\eta_2)$ this is $-2$ times the variation of $\ip{d\Phi_a}{d\Phi_a}=\frac14|d\ln S|^2-|d\om|^2/S^2$. We have $S=2e^va_0/b_0$, $a_0/b_0=\cot\frac\vartheta2$, and
\begin{equation}\label{lagr}
\big|d\ln\cot\tfrac\vartheta2\big|^2=\frac1{|\zeta|^2\sin^2\vartheta}=\frac1{W^2} .
\end{equation}
\emph{The part $V^r$.} The variation is $-\frac12d\ln S\cdot d\gamma^r-2S^{-2}d\om\cdot(d\eta_2^r+\gamma^rd\om)$. The first term is $O(1/|\zeta|)$, since $\partial_\vartheta\gamma^r=O(|\zeta|\sin\vartheta)$. The second one is bounded. \emph{The part $-c_+\mathsf D\Phi$.} The variation is $-c_+\mathsf D$ of the function itself. The leading term $\frac14W^{-2}$ does not depend on $\tilde W$, so its derivative is zero. The remaining terms $\frac12d\ln\cot\frac\vartheta2\cdot dv+\frac14|dv|^2-|d\om|^2/S^2$ are $O(1/|\zeta|)$ and homogeneous estimates show that $\mathsf D$ of them is $O(|\zeta|^{-2})$. So $\Lap \Xi_1=O(c_+|\zeta|^{-2}+|\zeta|^{-1})$.

Next, $2u=\gamma(1-W^2\mathsf g^2)^{1/2}$ with $\mathsf g=O(1)$, and the same holds for the scaled derivatives of $\mathsf g$. With \eqref{gammapole} $2u-c_+/|\zeta|=\gamma^r+c_+\mathsf Dv+O(|\zeta|^2+c_+|\zeta|)$, and the Laplacian of this function is $O(c_+|\zeta|^{-2}+|\zeta|^{-1})$. Since $n=(\Xi_1-c_+\cos\vartheta/|\zeta|)+(2u-c_+/|\zeta|)$ and $\cos\vartheta/|\zeta|=\re(1/\zeta)$ is harmonic, the first part of \eqref{nbounds} follows. The boundary values follow from \eqref{Xibdry}, since $\tau=0$ on the axis. The function $\frac12\vartheta(\pi-\vartheta)$ is bounded, vanishes on $\{\rho=0\}$ and has the Laplacian $-|\zeta|^{-2}$. With this barrier one obtains existence and boundedness of $n$ near $p_+$. Away from $p_+$ the right side of \eqref{Xi} is $O(1/\rho)$ near $\{\rho=0\}$ by \eqref{stripbounds}, and $O(r^{-3})$ at infinity, so $\Xi$ exists. A difference of two solutions is bounded, harmonic and has zero boundary values, so it is zero.

\emph{The tensor.} By scaled estimates $|\zeta||dn|\le C$. We use the hats with respect to $\zeta$, so $\hat W=-i$. Let first all functions be replaced by their leading terms $\Xi\to c_+(1+\cos\vartheta)/|\zeta|$, $u\to c_+/2|\zeta|$ and $\al'\to\frac12d\ln b_0^2$. Then
\[\tfrac14\hat W\hat\Xi\to\frac{ic_+}{4|\zeta|^2}\big(e^{-i\vartheta}+e^{-2i\vartheta}\big),\qquad W\hat\al'\hat u\to\frac{ic_+}{4|\zeta|^2}\big(e^{-i\vartheta}+e^{-2i\vartheta}\big),\]
and the difference is zero. The errors are $O(1/|\zeta|)$: $\hat n=O(1/|\zeta|)$, $W\hat\al'$ is bounded, $\hat u$ has the error $O(1/|\zeta|)$, $\al'$ has a bounded error and $W\hat u=O(1/|\zeta|)$, and $Wu\hat\be\hat\varpi=O(1)$. Added harmonic functions, such as those in \eqref{PiK}, have gradients $O(1/|\zeta|)$. At $p_-$ the same holds with $c_+=0$.
\end{proof}

\subsection{Infinity}
\begin{lemma}\label{lem:infinity}
Let $\Phi$ satisfy \eqref{e12} without matter in $\{r>r_0\}$, where $W/\rho=1+O(r^{-2})$ with derivatives. Suppose that $0\le\ln(f_0/f)\le g_1$ for functions $f_0$ and $g_1$ such that $\ln f_0=-c_0/r+O(r^{-2})$ solves $\Div(W\,d\ln f_0)=0$, that $\int(W|dg_1|^2+h|d\om|^2)\le C$, that the mean of $g_1$ over $B_{3R/4}(p)$ is at most $CR^{-1/2}$ for $R=\rho(p)$, and that $|\om|W\le1$. Then for large $r$
\[|\om|\le Cr^{-5/2},\qquad |\ln(f/f_0)|\le Cr^{-3/4},\]
and the derivatives are smaller by factors $r^{-1}$. For a certificate also $|\eta_2|\le Cr^{-5/2}$ and $|\eta_1+1|\le Cr^{-3/4}$.
\end{lemma}
\begin{proof}
Since $W$ is harmonic in $\{r>r_0\}$, we can use a conformal coordinate with imaginary part $W$ there. It changes lengths by factors $1+O(r^{-2})$, and we write $\rho$ for $W$. We scale a half annulus $\{R/4<r<4R\}$ to size one. The scaled energy of $(g_1,\om)$ is at most $C/R$, and the mean of $g_1$ is at most $CR^{-1/2}$. We use the scaled coordinates, $\Theta,\psi,\Theta_0$ and $\mathsf d$ as in Proposition~\ref{prop:Lambda}. Now $\Theta_0$ is comparable to $\rho^2$. For $\frac13<|z|<3$ the vertical line ends on the axis. Put
\[\bar g(z)=\int_{1/2}^1g_1\,d\rho,\qquad \mathsf j(z)=\int_0^3(\rho|dg_1|^2+h|d\om|^2)\,d\rho .\]
So $\int\bar g\,dz\le CR^{-1/2}$ and $\int\mathsf j\,dz\le CR^{-1}$.
There is a height $\rho_z\in(\frac12,1)$ with $g_1(\rho_z,z)\le2\bar g(z)$. The Cauchy--Schwarz inequality gives for $\rho<3$
\begin{equation}\label{line2}
g_1(\rho,z)\le2\bar g+C\big(\mathsf j\,(1+\ln_+\tfrac1\rho)\big)^{1/2}\le C(1+\bar g+\mathsf j)+\tfrac18\ln_+\tfrac1\rho .
\end{equation}
Since $h\le C\Theta_0^2e^{2g_1}/\rho$, we get as in Proposition~\ref{prop:Lambda} $\psi^2\le\mathsf j\int_0^\rho h\,d\rho'\le C\,\mathsf j\,e^{C(1+\bar g+\mathsf j)}\rho^{-1/4}\Theta_0^2$ for $\rho\le1$, and the same without the power of $\rho$ for $1\le\rho<3$. So $\mathsf d\le C(1+\bar g+\mathsf j+\ln_+\frac1\rho)$ is bounded in $L^1$, and the mean value inequality gives $\mathsf d\le C$ for $\frac25<|z|<2$, up to the axis. The points with $|z|\le\frac25$ and $\rho\ge\frac14$ are reached from there on horizontal lines in the same way. Hence $f$ and $f_0$ are comparable. With this information $h\le C\rho^3$ and $\psi^2\le C\,\mathsf j\,\Theta_0^2$, and $\mathsf d\le|\ln(\Theta/\Theta_0)|+|\psi|/\Theta\le g_1+C\,\mathsf j^{1/2}$. By the first inequality in \eqref{line2} this is bounded by $CR^{-1/2}$ in $L^1$. The mean value inequality gives $\mathsf d\le CR^{-1/2}$ on the smaller half annulus $\{\frac12<r<2\}$, up to the axis. Scaled estimates as in Proposition~\ref{prop:Lambda} give corresponding bounds for the derivatives of $\ln(f/f_0)$ and $r\om$. So $r|d\ln h-3\,d\ln\rho|\le Cr^{-1/2}$. The equation $\Div(h\,d\om)=0$ is therefore a small perturbation of the Laplace equation in $\R\times\R^4$. There $\Lap r^{-5/2}=-\frac54r^{-9/2}$, so $r^{-5/2}$ is a supersolution for large $r$. By hypothesis $|\om|\le C/r$ where $\rho\ge\frac r4$, and the bound $|d\om|\le Cr^{-2}$ extends this up to the axis. So $\om\to0$ at infinity, and $|\om|\le Cr^{-5/2}$. Now $W^{-1}h|d\om|^2\le Cr^{-5}$, and in $\R\times\R^2$ we have $\Lap r^{-3/4}=-\frac3{16}r^{-11/4}$. This gives the bound for $\ln(f/f_0)$. Since also $W/\rho=1+O(r^{-2})$, the Laplacian of $\ln(f/f_0)$ in $\R\times\R^2$ is $O(r^{-9/2})$, and so $\ln(f/f_0)=c/r+O(r^{-3/2})$ with a number $c$, as Definition~\ref{def:regular} requires.

For a certificate the mean of $\min(u-\frac12,1)$ is at most $CR^{-1/2}$ by \eqref{en4} and Lemma~\ref{lem:flow}, and $\ch-1\le Cg_1$ where $g_1\le1$. So $\gamma=2u\ch\le C$ at some points of the scaled half annulus, and $\gamma\le C$ on a smaller one by Lemma~\ref{lem:harnack}. Steps 2 to 4 of the proof of Proposition~\ref{prop:V}, applied to $V$ on the scaled half annulus, bound the scaled derivatives of $\gamma$ up to the axis. In particular $|d\gamma|\le C/r$. We first estimate $\eta_2$. By \eqref{e34} $\Div(h\,d\eta_2)=2h\,d\eta_1\cdot d\om$ is $h$ times a function that is $O(r^{-9/2})$. So a multiple of $r^{-5/2}$ is a supersolution, as for $\om$. Since $\eta_2\to0$ at infinity by Definition~\ref{def:cert}, we get $|\eta_2|\le Cr^{-5/2}$ and $|d\eta_2|\le Cr^{-7/2}$. Next, since $\Div(h\,d\om)=0$, \eqref{gammaeq} is
\[\Div(W\,d\gamma)=-2h\,d\eta_2\cdot d\om-2h|d\om|^2\gamma .\]
As $W^{-1}h=W^2/f^2\le Cr^2$ and $|d\ln(W/\rho)|\le Cr^{-3}$, the Laplacian of $\gamma$ in $\R\times\R^2$ is $O(r^{-4})$. Since $\gamma\to1$ at infinity, comparison with a multiple of $r^{-3/4}$ gives $|\gamma-1|\le Cr^{-3/4}$. This is the claim for $\eta_1+1=1-\gamma$, and moreover $\eta_1+1=c'/r+O(r^{-3/2})$ with a number $c'$.
\end{proof}

\section{Existence of certificates}\label{sec:exist}

In this section we prove Theorem~\ref{thm:exist}. Uniqueness has been shown: $\Phi$ is unique by Lemma~\ref{lem:duality} and $V$ by Lemma~\ref{lem:comparison}. For existence we use the path
\[q_t=t\,q,\qquad W_t=(1-t)\rho+tW,\qquad 0\le t\le1 .\]
Over $W_0=\rho$ there is a certificate by Proposition~\ref{prop:kerr}. We show that the set of $t$ with a certificate over $W_t$ is open and closed.

\subsection{Function spaces}
Prolate coordinates $\mathsf x\ge1$, $|\mathsf y|\le1$ are given by $\rho^2=(\mathsf x^2-1)(1-\mathsf y^2)$, $z=\mathsf x\mathsf y$. The global picture is $\mathsf M_1=\R^2\times S^2$, where $\mathsf x^2-1$ is the square of a radius in $\R^2$ and $\mathsf y$ is the height on $S^2$. Let $\mathsf M_2=\R^4\times S^4$ be the same with a factor $\R^4$ and with $S^4$. Near $\{\rho=0\}$ these are the pictures of Section~\ref{sec:pictures} with $\xi,\eta\in\R^2$ and with $\xi,\eta\in\R^4$. For invariant functions
\[(\mathsf x^2-\mathsf y^2)\,\rho^{-1}\Div(\rho\,dv)=\partial_{\mathsf x}\big((\mathsf x^2-1)\partial_{\mathsf x}v\big)+\partial_{\mathsf y}\big((1-\mathsf y^2)\partial_{\mathsf y}v\big)=:\mathsf L_1v ,\]
an elliptic operator with smooth coefficients on $\mathsf M_1$, which is $r^2$ times the Laplacian of $\R^3$ to leading order at infinity. The unknowns are
\[f=f_0e^{U},\quad\om=\frac{8\,\Om}{(\mathsf x+1)^3}+\frac{\mathsf x-1}{\mathsf x+1}\,\chi,\quad\eta_1^r=-1+U',\quad\eta^r_2=\frac{\mathsf x-1}{\mathsf x+1}\,\chi' ,\]
where the number $\Om$ is also unknown. We use the following norms with $p>8$. Let $\|v\|_{k,\delta'}$ be the $\ell^p$ norm of the sequence $2^{i\delta'}\|v_i\|_{W^{k,p}}$, where $v_i$ is the restriction of $v$ to $\{2^i<\mathsf x<2^{i+2}\}$, $i\ge0$, scaled to size one. The functions $U,U'$ are invariant functions on $\mathsf M_1$ with finite norm $\|\cdot\|_{2,\delta'}$, $\delta'=0.6$, and $\chi,\chi'$ are invariant functions on $\mathsf M_2$ with finite norm $\|\cdot\|_{2,\delta''}$, $\delta''=2.1$. By Sobolev's theorem all unknowns are $C^1$ in the pictures.

Let $\mathsf T(\Phi)=0$ denote the two equations \eqref{e12}, with all terms on the left side, and $\mathsf T'(\Phi)V=0$ the two equations \eqref{e34}. Where $q=0$ the operator $\mathsf T'(\Phi)$ is the derivative of $\mathsf T$ at $\Phi$. For $\nu=0$ the components of $V$ are $\eta_1^r,\eta_2^r$. For $\nu>0$ let $\mathsf k$ be a cut-off function in a neighbourhood of $p_+$ without matter, equal to $1$ near $p_+$, and let $\mathsf D=\partial_{\tilde W}$. We put
\[V=V^r-c_+\mathsf k\,\mathsf D\Phi ,\]
where $c_+$ is a multiple of $e^{U(p_+)}$, and we write the second pair of equations as
\begin{equation}\label{commutator}
\mathsf T'(\Phi)V^r=c_+\,[\mathsf T'(\Phi),\mathsf k]\,\mathsf D\Phi .
\end{equation}
The commutator is an operator of first order whose coefficients vanish near $p_+$. So the right side contains at most second derivatives of $U$ and $\chi$. Near $p_+$ we write the equations in the coordinate $\zeta$, which multiplies them by a positive factor. Then $\mathsf T$ commutes with $\mathsf D$ where $q=0$, and therefore $\mathsf T'(\Phi)\mathsf D\Phi=\mathsf D(\mathsf T(\Phi))$. Hence, if $\mathsf T(\Phi)=0$, the equation \eqref{commutator} says $\mathsf T'(\Phi)V=0$.

We multiply the first equation of each pair by $\mathsf w\rho^{-1}$, $\mathsf w=\mathsf x^2-\mathsf y^2$, and the second one by $\mathsf w\,\frac{\mathsf x+1}{\mathsf x-1}\,\frac{f^2}{W^3}$. Together with the flux condition of Definition~\ref{def:cert} they form a map
\[\mathcal F(q,\cdot):\ (U,\chi,\Om,U',\chi')\ \mapsto\ L^p_{0.6}(\mathsf M_1)\times L^p_{2.1}(\mathsf M_2)\times\R\times L^p_{0.6}(\mathsf M_1)\times L^p_{2.1}(\mathsf M_2)\]
on the open set $\{\gamma>|\eta_2|W/f\}$, where $L^p_{\delta'}$ has the norm $\|\cdot\|_{0,\delta'}$. This map is $C^1$, also in $q\in L^p(K_0)$. Indeed the second equation becomes, up to a factor and up to terms of first order with smooth coefficients, the Laplace equation of $\mathsf M_2$ for $\chi$. The derivatives such as $\partial_{\mathsf x}U$ that occur in it are eigenvalues of the Hessian of $U$ on $\mathsf M_1$ near the rod and therefore belong to $L^p$. All other terms are linear in the second derivatives, with coefficients that are continuous functions of the unknowns and their first derivatives.

\begin{lemma}
The derivative $D\mathcal F(q,\cdot)$ at a certificate is an isomorphism.
\end{lemma}
\begin{proof}
\emph{Index.} Order the unknowns as $U,\chi,U',\chi'$. The terms of second order form a triangular operator, whose diagonal consists of $\mathsf L_1$, the operator for $\chi$ and the same two operators again. The commutator in \eqref{commutator} adds second derivatives of $U$ and $\chi$ to the last two equations, so the form remains triangular. The operators in the diagonal have coefficients $W/\rho$ and are invertible for the given rates of decay, because $0<0.6<1$ and $0<2.1<3$. The other terms lie below the diagonal, or they are compact, since they contain at most first derivatives multiplied with fixed functions in $L^p$ with better decay, or a number. The unknown $\Om$ is balanced by the flux condition. So the index is zero.

\emph{Kernel.} Let $(\phi,v)$ be in the kernel, where $\phi$ is a variation of $\Phi$ and $v$ the corresponding one of $V$. Then $\mathsf T'(\Phi)\phi=0$ where $q=0$. The derivative of \eqref{commutator} differs from the derivative of $\mathsf T'(\Phi)V=0$ by $c_+\mathsf k\,\mathsf D(\mathsf T'(\Phi)\phi)$ and by a multiple of $\mathsf k\,\mathsf D(\mathsf T(\Phi))$, and both vanish. So $(\phi,v)$ solves the linearisation of \eqref{e12} and \eqref{e34}. Near infinity these equations show that the Laplacians of the variations of $\ln f$ and $\eta_1$ in $\R\times\R^2$ are $O(r^{-9/2})$. So both variations have the form $c/r+O(r^{-2})$ with derivatives, and the boundary terms at infinity in the integrations by parts below are those of Lemma~\ref{lem:duality}. We consider
\[\hat{\mathcal L}(\Phi;\xi_0,\zeta_0)=\frac{2\sg}\mu\,\ell(\Phi)+\mathcal L(\Phi;\xi_0,\zeta_0;W)\]
with the functional $\mathcal L$ of Lemma~\ref{lem:firstvar}. For fixed $\xi_0,\zeta_0\ge0$ it is concave in $\Phi=(X,Y)$, and for fixed $\Phi$ it is convex in $(\xi_0,\zeta_0)$, because $-\sqrt{\xi_0\zeta_0}$ is convex. Certificates are its critical points: the variation of the multipliers gives \eqref{E1}, and the variation of $\Phi$ gives the Jacobi equation and the boundary conditions by the computation in the proof of Lemma~\ref{lem:duality}. At $p_+$ the condition of Definition~\ref{def:cert} says that $\xi_0$ and $\zeta_0$ are asymptotic to $\frac{\nu\sg^2}{2\mu}\cdot\frac{\rho}{|\zeta|\,a_0^2}$. So it is linear in the multipliers and does not contain $\Phi$. Let $\mathsf q_1$ and $\mathsf q_2$ be the second derivatives of $\hat{\mathcal L}$ in $\Phi$ and in $(\xi_0,\zeta_0)$, and let $\mathsf q_{12}$ be the mixed one. Let $\mathsf v$ be the variation of $(\xi_0,\zeta_0)$ that belongs to $(\phi,v)$. The linearised equations, tested with $\phi$ and with $\mathsf v$, say
\[\mathsf q_1(\phi,\phi)+\mathsf q_{12}(\phi,\mathsf v)=0,\qquad\mathsf q_{12}(\phi,\mathsf v)+\mathsf q_2(\mathsf v,\mathsf v)=0 .\]
Hence $\mathsf q_1(\phi,\phi)=\mathsf q_2(\mathsf v,\mathsf v)$. The left side is $\le0$ and the right side is $\ge0$, so both vanish. Now
\[\mathsf q_1(\phi,\phi)=-4\int_\HH WS\Big[\xi_0\Big|\frac{d\phi^x}S-\frac{\phi^x+\phi^y}{S^2}dX\Big|^2+\zeta_0\Big|\frac{d\phi^y}S-\frac{\phi^x+\phi^y}{S^2}dY\Big|^2\Big] .\]
With $\mathsf s=(\phi^x+\phi^y)/S$ we get $d\phi^x=\mathsf s\,dX$ and $d\phi^y=\mathsf s\,dY$, so $d(\mathsf sS)=\mathsf s\,dS$ and $\mathsf s$ is constant. It vanishes at infinity, so $\mathsf s=0$ and $\phi$ is constant, and $\phi=0$. Then the number $c_+$ does not vary, $v$ is a regular Jacobi field along $\Phi$ that vanishes on the rod, and $v/S\to0$ at infinity. By Lemma~\ref{lem:comparison} $v=0$.
\end{proof}
By the implicit function theorem the set of $t$ is open, and the certificate depends in a $C^1$ way on $q\in L^p(K_0)$.

\subsection{Closedness}
Let $\mathsf Q$ be a set of admissible $q\le C_1$ with supports in a fixed compact set $K_0$ and with $W\ge c_1$ on $K_0$. For $q=t\,q^1$ this holds with $c_1$ and $C_1$ independent of $t$. The certificates over these $W$ satisfy the bounds of Sections~\ref{sec:interior} and \ref{sec:boundary}. We need more regularity in the interior, where now $q\le C_1$. On compact sets $W$ is bounded in $W^{2,p}$. By \eqref{morrey} and the proof of Proposition~\ref{prop:compactbounds}, $2\al'=dL_1-\tanh\frac\tau2(\varpi+2\be)$ and $G$ satisfy $\int_{B_t}|\cdot|^2\le Ct^{2a_2}$. So the same is true for $\al$, and since $\ch\le C$ also for $dX$ and $dY$. In particular $X$ and $Y$ are bounded in a H\"older space. They solve $\Lap X=2|dX|^2/S-G\cdot dX+O(1)$ and the same for $Y$. This gives bounds in $W^{2,p}$ for all $p<\infty$. Indeed, on a small disc $B_t$ the oscillation of $X$ is small, and by the interpolation inequality of Gagliardo and Nirenberg $\|dX\|^2_{L^{2p}(B_t)}\le C\,\osc_{B_t}X\,\big(\|D^2X\|_{L^p(B_t)}+t^{-2+2/p}\osc_{B_t}X\big)$. So the interior $L^p$ estimate for the Laplace operator absorbs the quadratic term. The equations \eqref{e34} are linear in $V$ with bounded coefficients, except for the term with $u\sinh^2\tau$ which is bounded. So $V$ is also bounded in $W^{2,p}$ on compact sets. Together with Propositions~\ref{prop:Lambda}, \ref{prop:V} and Lemma~\ref{lem:infinity} we see that the unknowns $(U,\chi,\Om,U',\chi')$ are bounded in $W^{2,p}$ with a larger $p$ and with better decay than required.

Let $q_j\in\mathsf Q$ converge weakly to $q\in\mathsf Q$. Then $W_j\to W$ in $C^1$. By the bounds a subsequence of the certificates converges in the topology of Definition~\ref{def:cert}. All equations pass to the limit, because $q_j$ is multiplied with uniformly convergent functions. In the limit $\gamma-|\eta_2|\frac Wf=\gamma(1-|\tanh\tau|)>0$. So the limit is a certificate over $W$, and as this is unique, the whole sequence converges. This shows that the set of $t$ is closed, and also the statement on weak convergence in Theorem~\ref{thm:exist}. For $\Xi_j\to\Xi$ note that the right sides of \eqref{Xi} converge locally uniformly up to the behaviour at $\{\rho=0\}$ and at infinity, which is controlled by \eqref{stripbounds}, Lemma~\ref{lem:Xipole} and Lemma~\ref{lem:infinity}. This completes the proof of Theorem~\ref{thm:exist}.\qed

\section{Compactness}\label{sec:compact}

We prove Theorem~\ref{thm:compact}. The constants $C$ depend on $\delta,C_0,\mu,\nu$ only, and so all bounds of Sections~\ref{sec:interior} and \ref{sec:boundary} apply to the certificates over $W_i$.

\begin{proof}[Proof of \textup{(a)}]
The measures $q_i\dvol$ have bounded mass and supports in $\{\rho\ge\delta\}$. A subsequence converges weakly to $q_*$ on compact sets. As $G_0(p,p')\le C\rho\rho'/|p'|^2$ for $|p'|\ge2|p|$, the part of $q_i$ in $\{r>R'\}$ contributes at most $C\rho/R'$ to $G_0q_i$ on compact sets. Logarithmic potentials of bounded measures are compact in $L^s_{\rm loc}$. So $W_i\to W_*=\rho-G_0q_*$ in $L^s_{\rm loc}$. By Lemma~\ref{lem:W}(b) and $W_i\le\rho$ the sequence is bounded in $H^1_{\rm loc}$. The lower bound is \eqref{Wlow}, and for $W_*$ it holds at every point because $W_*$ is the limit of its means over discs. Finally $\sg_i=1-\frac12\int\om_Iq_i\to1-\frac12\int\om_Iq_*$ by \eqref{L}, since $\om_I\to0$ at infinity.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
On a compact set $D$ the forms $\al_i,\al'_i,\be_i,\varpi_i,\theta_i$ are bounded in $L^2$ and we may assume that they converge weakly. By \eqref{morrey} the functions $\ln u_i$ are bounded in a H\"older space on $D$, so $u_i\to u_*$ uniformly and $\theta_*=d\ln u_*$.

\emph{A remark on compactness.} Let $\mathsf g_i$ be functions with $\int_{B_t(p)}|\mathsf g_i|\le Ct^{a}$ for $p\in D$, $t\le1$. Then a subsequence converges in $H^{-1}$ on smaller sets: the potentials $v_i$ of $\mathsf g_i$ are bounded in a H\"older space, and $\int z_0^2|d(v_i-v_j)|^2\le C\sup|v_i-v_j|\big(\int(|\mathsf g_i|+|\mathsf g_j|)+1\big)$ for a cut-off function $z_0$.

By \eqref{frameeq}, \eqref{morrey} and the Cauchy--Schwarz inequality the functions $\Div(W_i\be_i)$, $\Div(W_i\varpi_i)$ and $\Div(W_i\theta_i)$ and the exterior derivatives of these forms have this property, because each of them is a sum of products in which at least one factor is $\be_i,\varpi_i$ or $\theta_i$. So the div-curl lemma \cite[Theorem~1]{Ca} applies to $W_i\be_i$ and $\be_i$, and $W_i|\be_i|^2\to W_*|\be_*|^2$ as distributions. Since $W_i\ge c$ and $W_i\to W_*$ in $L^s$, this implies $\int z_0^2W_i|\be_i-\be_*|^2\to0$. The same holds for $\varpi_i$ and $\theta_i$.
\end{proof}

\begin{proof}[Proof of \textup{(c)}]
Let $\mathsf k$ be a cut-off function in $B_+$ and $\Xi_i^r=\Xi_i-\mathsf k\,c_{+,i}(1+\cos\vartheta)/|\zeta|$. The boundary values of $\Xi_i^r$ are bounded by Proposition~\ref{prop:V} and Lemma~\ref{lem:Xipole}. We estimate $G_0|\Lap\Xi_i^r|$ on $\{\rho\le R'\}$. In $T'$ we have $|\Lap\Xi^r_i|\le C/\rho$ outside $B_+$ and $|\Lap\Xi^r_i|\le C|\zeta|^{-2}$ in $B_+$. This part contributes a bounded function, because $\int G_0(p,p')\frac{\dvol(p')}{\rho'}\le C$ over the strip, and because of the barrier in the proof of Lemma~\ref{lem:Xipole}. Outside the strip
\[|\Lap\Xi_i|\le T_{1,i}+CW_iu_i(|\varpi_i|^2+4|\be_i|^2)=:T_{1,i}+T_{2,i},\qquad T_{1,i}=4u_i|\al_i'||\theta_i| .\]
By \eqref{morrey} $\int_{B_t}(T_{1,i}+T_{2,i})\le Ct^{a_1}$ for $t\le1$, so the parts of the integral near the point $p$ are bounded and H\"older continuous in $p$. The contribution of $\{|p'-p|>S_1\}$ is at most $C\rho/S_1$ by Lemma~\ref{lem:tail} for $T_{1,i}$, and by $G_0\le C\rho(\rho+|p'-p|)/|p'-p|^2$ and \eqref{en1} for $T_{2,i}$. So the functions $\Xi_i$ are bounded in a H\"older space on compact subsets of $\HH$. A subsequence converges locally uniformly, and the remark above gives convergence in $H^1_{\rm loc}$. In the products on the right side of \eqref{Xi} at most one factor converges only weakly. So \eqref{Xi} holds for the limits, and the bounds above hold for them too.
\end{proof}

\begin{proof}[Proof of \textup{(d)}]
We have $M_i\ge\sg_i$, so $C_I\ge2k\mu M/\sg^2=2M/\sg\ge2$, and $4u\ge2$. All boundary values of $\Xi_i$ are therefore at least $2$.

\emph{Near $p_+$.} We claim that $\Xi_i\ge1$ in $\{|\zeta|<c\}$. Let $n$ be as in Lemma~\ref{lem:Xipole}. If $c_{+,i}\ge\epsilon$ for a fixed $\epsilon>0$, then $n=C_I\ge2$ on the rod, and the scaled H\"older estimate for $n$ gives $n\ge1$ for $\pi-\vartheta<\epsilon'$. For the other angles $\Xi_i\ge c\,\epsilon'^2\epsilon/|\zeta|-C\ge1$ if $|\zeta|$ is small. If $c_{+,i}<\epsilon$, let $\gamma_+=\gamma^r(p_+)$. By \eqref{gammapole} on the axis $1\le\gamma\le\gamma_++C|\zeta|+c_{+,i}(|\zeta|^{-1}+C)$. With $|\zeta|=c_{+,i}^{1/2}$, or $|\zeta|\to0$ if $c_{+,i}=0$, this gives $\gamma_+\ge1-C\epsilon^{1/2}$. By \eqref{nbounds} the boundary values of $n$ are at least $2-C(\epsilon^{1/2}+|\zeta|)$, and $n\ge-C$ on a fixed half circle by (c). We compare $n$ with these numbers by means of the barriers $c_{+,i}\vartheta(\pi-\vartheta)$ and $|\zeta|^{1/2}\vartheta(\pi-\vartheta)$, whose Laplacians are at most $-c_{+,i}|\zeta|^{-2}$ and $-c|\zeta|^{-3/2}$, and the positive harmonic function $|\zeta|^{1/2}\cos(\frac\vartheta2-\frac\pi4)$. The result is $n\ge2-C(\epsilon^{1/2}+|\zeta|^{1/2})$ in $\{|\zeta|<c\}$. For small $\epsilon$ this is at least $1$.

\emph{The rest.} Let $B$ be the half disc of the last claim. In $\HH\setminus B$ we have $\Lap\Xi_i\le T_{1,i}$, and $\Xi_i\ge1$ on the boundary. So $\Xi_i\ge1-G_0(1_{\HH\setminus B}T_{1,i})$. By \eqref{stripbounds} $T_{1,i}\le C/\rho$ in the strip, so the strip contributes at most $C\rho\ln\frac1\rho$ for small $\rho$. The region $\{\rho'\ge\rho_1,|p'-p|\le S_1\}$ contributes at most $C(S_1)\rho$, and the rest at most $C\rho/S_1$. So $\Xi_i\ge\frac12$ on $\{0<\rho<c\}$. This is the first claim.

\emph{Far along the axis.} Let $p\in\HH$ with $\rho(p)<R$ and $|z|$ large. Since $\Xi_i\ge2$ on $\{\rho=0\}\setminus\partial B$ and $\Xi_i\ge1$ on $\partial B$, we have $\Xi_i(p)\ge2-CR|z|^{-2}-G_0(1_{\HH\setminus B}T_{1,i})(p)$, and by (b) and the tail estimates the same holds for $\Xi_*$ and $T_{1,*}=4u_*\mathsf a_*|\theta_*|$, where $\mathsf a_*$ is a weak limit of $|\al'_i|$ in $L^2_{\rm loc}(\HH)$. The $L^2$ bounds for $\al'_i$ hold for $\mathsf a_*$ too. The part $\{\rho'<\rho_0\}$ contributes at most $C\rho_0$ to the last term, and the part $\{|p'-p|>S_1\}$ at most $CR/S_1$. We choose $\rho_0$ small and $S_1$ large, such that these terms are less than $\frac14$. In the remaining part, $\int_{B_t}T_{1,*}\le C\min(t^{a_1},e)$ with $e^2=\int_{\{r>|z|-S_1\}}W_*|\theta_*|^2$. As $|z|\to\infty$ we have $e\to0$, and the contribution of this part tends to zero. So $\Xi_*(p)\ge1$ for large $|z|$.
\end{proof}

\begin{proof}[Proof of \textup{(e)}]
Let $q_*=0$. Then $W_*=\rho$, and $\int_Dq_i\to0$ for every compact set $D$. By Section~\ref{sec:boundary} the maps $\Phi_i$ converge in $T'$, together with all derivatives in the pictures, and so do $\Om_i$ and $\hat\kappa_i$. On compact subsets of $\HH$ the functions $\ln f_i$, $\om_i$ and $\ch$ are bounded by Proposition~\ref{prop:compactbounds} and \eqref{omW}, and their gradients are bounded in $L^2$. We may assume weak convergence in $H^1_{\rm loc}$ and convergence almost everywhere to $\ln f_*$ and $\om_*$. We test $\Div(h_id\om_i)=\mathsf g_i$ with $z_0^2(\om_i-\om_*)$, where $\int_D|\mathsf g_i|\le C\int_Dq_i\to0$. This gives $\int z_0^2h_i|d(\om_i-\om_*)|^2\to0$. So \eqref{e12} passes to the limit, and $\Phi_*$ satisfies \eqref{e12} over $\rho$ with $q=0$. By the theorem of De Giorgi and Nash the bounded solution $\om_*$ of $\Div(h_*d\om_*)=0$ is H\"older continuous and $\int_{B_t}|d\om_*|^2\le Ct^{2a}$. Hence $\ln f_*$ and $h_*$ are H\"older continuous, and then $\om_*$ and $f_*$ are smooth.

At infinity we use Lemma~\ref{lem:infinity}. The limit $f_{0,*}$ of the functions $f_0$ over $W_i$ satisfies the equation $\Div(\rho\,d\ln f_{0,*})=0$ and has the behaviour of $f_S$ at the rod. By \eqref{en4} and Lemma~\ref{lem:flow} the mean of $\min(-\ln f_{0,i},l)$ over $B_{3R/4}(p)$ is at most $C(l/R)^{1/2}$, uniformly in $i$. So $f_{0,*}\to1$ at infinity and $f_{0,*}=f_S$. The limit of $g_1$ satisfies the hypotheses of Lemma~\ref{lem:infinity} by \eqref{en3} and Lemma~\ref{lem:flow}, and $\int h|d\om|^2$ and $|\om|W$ are bounded by \eqref{en1} and \eqref{omW}. So $\Phi_*\in D(\rho)$. By \eqref{L} $\sg_i\to1$, and \eqref{massformula} gives
\[4M_*=4+\int_\HH h_*|d\om_*|^2\le\liminf\Big(4\sg_i+\int_\HH h_i|d\om_i|^2\Big)\le\liminf4M_i .\]
Hence $\ell(\Phi_*)\ge\limsup\ell(\Phi_i)=\limsup F(W_i)$.
\end{proof}

With this Theorem~\ref{thm:reduced} is proved, and so are parts (i)--(iii) of Theorem~\ref{main} for admissible $q$.

\section{Matter near the axis, the horizons and infinity}\label{sec:general}

We now remove the assumption that $p_1+p_2$ vanishes near $\{\rho=0\}$ and near infinity.

\subsection{The class of space-times}\label{sec:class}
Let $r_\pm$ be the distances to the poles $p_\pm$ of the chosen rod and put $\mathsf w=r_+r_-=\mathsf x^2-\mathsf y^2$. In the metric \eqref{metric} the factor $e^{2\mu_0}$ is bounded near $\{\rho=0\}$, except that it grows like the inverse distance at the ends of the rods. This is the form of a regular metric at a bifurcation circle. We assume that the components of the matter tensor are bounded and that $p_1+p_2$ and $j$ are $O(r^{-3-p})$ at infinity with some $0<p<1$. So with $W_1$ and $q_1=\Lap W_1$ for the given space-time
\begin{equation}\label{S}
\mathsf w\,\Big(\frac{q_1}\rho+e^{2\mu_0}|j|\Big)\le C(1+r)^{-1-p}\Big(1+\sum\nolimits_k\frac1{R_k}\Big),
\end{equation}
where $R_k$ are the distances to the ends of the other rods. Moreover $W_1=\rho-G_0q_1$ and $c\rho\le W_1\le\rho$. The pair $(x_1,y_1)$ satisfies \eqref{Dab} and has the regularity of Definition~\ref{def:regular}, with $\Omega_1$, $M_1$, $\sg_1$, $\hat\kappa_1$ for the chosen hole. This is the class of Theorem~\ref{main}.

\emph{A wider class.} In Section~\ref{sec:equality} we need pairs whose matter is less regular. For a pair over $W_1$ let $B_1=\frac{W_1}{s_1}(a_1-b_1)$, so $B_1=16\pi e^{2\mu_0}W_1j$ for a space-time, and let $\mathsf w_*$ be the product of $\mathsf w$ and the factors $\frac{R_k}{1+R_k}$ for the ends of the other rods. In the wider class $q_1$ satisfies \eqref{S}, there is no upper bound for $a_1+b_1$, that is, for $e+p_\phi$, and the bound on $j$ is replaced by the following condition. For one number $s_0>4$ the function
\begin{equation}\label{Sweak}
(1+r)^{1+p}\,\mathsf w_*\,\frac{B_1}\rho
\end{equation}
is bounded in $L^{s_0}$ of the balls of radius one in the pictures and of the half annuli $\{2^i<r<2^{i+2}\}$, scaled to size one. The other conditions are the same. By \eqref{S} the space-times above belong to this class, with every $s_0$.

\begin{proposition}\label{prop:cut}
For every pair of the wider class $\sg_1\Om_1-\mu M_1/\sg_1+\nu\sg_1\hat\kappa_1\le F_0$ for all $\mu>0$, $\nu\ge0$. Hence parts \textup{(i)}, \textup{(ii)} and \textup{(iii)} of Theorem~\ref{main} hold.
\end{proposition}
\begin{proof}
Let $K_n$ be compact sets that exhaust $\HH$, let $q_n=q_1$ on $K_n$ and $q_n=0$ elsewhere, and let $W_n=\rho-G_0q_n\ge W_1$. So $q_n$ is admissible. We construct pairs in $D(W_n)$ whose parameters converge to those of the given pair. For a number or function $\mathsf m\ge0$ let
\[\mathsf K(\mathsf m)=\{(A,B):A,B\ge0,\ 2\sqrt{AB}\ge\mathsf m\} .\]
Condition \eqref{Dab} says $(Wa,Wb)\in\mathsf K(sq)$. We have $\mathsf K(\mathsf m)+\mathsf K(\mathsf m')\subset\mathsf K(\mathsf m+\mathsf m')$, and $\mathsf K(\mathsf m)+(\mathsf t,\mathsf t)\subset\mathsf K(\mathsf m+2\mathsf t)$ for $\mathsf t\geq 0$.

\emph{Step 1: the given functions over $W_n$.} The function $\mathsf u_n=(W_n-W_1)/\rho\ge0$ satisfies
\[\mathsf w\,\big(\Lap\mathsf u_n+2\rho^{-1}\partial_\rho\mathsf u_n\big)=-\mathsf w\,\frac{q_1-q_n}\rho .\]
The operator on the left is elliptic on $\R^3\times S^3$, in the prolate picture with these factors. For one rod the right side is bounded, it decays, and it tends to zero in $L^{s}$ for every $s<\infty$. So $\mathsf u_n\to0$ in $W^{2,s}$ for all $s<\infty$ and in $C^1$, with decay. By H\"older's inequality the same is true in the picture $\mathsf M_1$, whose volume element has one factor $\rho$ less, because $s$ is arbitrary. Let $\mathsf r=W_n/W_1$, so $1\le\mathsf r\le1+C\mathsf u_n$. We take the pair $(f_1,\om_1)$ over $W_n$ and denote its functions by $s'=2f_1/W_n=s_1/\mathsf r$ and $a',b'$. From \eqref{scalarab}
\begin{align*}
W_n(a'+b')&=\mathsf r^{-1}W_1(a_1+b_1)+s'\big[\Div(\rho\,\mathsf u_nd\ln f_1)+(q_1-q_n)-(\mathsf r^3-1)h_1|d\om_1|^2\big],\\
W_n(a'-b')&=\mathsf r^{-1}W_1(a_1-b_1)+(\mathsf r-\mathsf r^{-1})W_1(a_1-b_1)+6W_1\,d\mathsf r\cdot d\om_1 .
\end{align*}
Here $\rho\,\mathsf u_n=(\mathsf r-1)W_1$, and $\Div(W_1d\ln f_1)\ge0$ by \eqref{scalarab}. So
\[\Div(\rho\,\mathsf u_nd\ln f_1)\ \ge\ W_1\,d\mathsf r\cdot d\ln f_1 .\]
Since $\mathsf r^{-1}(W_1a_1,W_1b_1)\in\mathsf K(s'q_1)\subset\mathsf K(s'q_n)$, we get
\[(W_na',W_nb')+(d_n,d_n)\in\mathsf K(s'q_n),\]
\[d_n=\tfrac{s'}2W_1|d\mathsf r\cdot d\ln f_1|+\tfrac{s'}2(\mathsf r^3-1)h_1|d\om_1|^2+\tfrac12(\mathsf r-\mathsf r^{-1})W_1|a_1-b_1|+3W_1|d\mathsf r||d\om_1| .\]
We claim that $d_n\le s_1\rho\,e_n$ with functions $e_n$ for which $\mathsf we_n\to0$ in $L^{s_0}(\mathsf M_1)$, with decay.
\begin{itemize}[leftmargin=1.6em]
\item In the pictures $\ln f_1$ is the sum of $\ln a_0^2$ and a function with bounded first derivatives. The first part contributes a multiple of $\partial_{a_0}\mathsf r/a_0$, where $\mathsf r=1+\mathsf u_n\,\rho/W_1$. The number $\partial_{a_0}v/a_0$ is an eigenvalue of the Hessian of $v$ in the picture. As $\rho/W_1$ is in $W^{2,s}$ and $\mathsf u_n\to0$ in $W^{2,s}$ and in $C^1$, this part tends to zero in $L^s$. Only first derivatives of $\ln f_1$ occur, and they decay at infinity.
\item $\mathsf w\frac{\rho^2}{f_1^2}|d\om_1|^2$ is bounded, because $\om_1=\Om_1+a_0^2\chi_1$, and $\mathsf r^3-1\le C\mathsf u_n$. In the same way $\mathsf wW_1|d\mathsf r||d\om_1|\le Cs_1\rho\,(|d\mathsf u_n|+\mathsf u_n)$ with the length of $d\mathsf u_n$ in the picture.
\item The third term of $d_n$ is $\frac12(\mathsf r-\mathsf r^{-1})s_1|B_1|\le Cs_1\rho\,\mathsf u_n\frac{|B_1|}\rho$. As $\mathsf u_n\to0$ uniformly and $\mathsf w\frac{B_1}\rho$ is in $L^{s_0}$ with decay, this part tends to zero in $L^{s_0}$. This is the only place where \eqref{Sweak} is used.
\end{itemize}

\emph{Step 2: a static pair with a margin.} Let $f_{0,n}$ be the function \eqref{static} over $W_n$. With $f_S$ as in \eqref{f0a} the function $\mathsf z_n=\ln(f_{0,n}/f_S)$ satisfies $\Div(W_nd\mathsf z_n)=2q_n-\rho\,d(W_n/\rho)\cdot d\ln f_S$. After multiplication with $\mathsf w/\rho$ the right side is bounded in $L^s(\mathsf M_1)$ with decay, uniformly in $n$, because $W_n/\rho$ is bounded in $W^{2,s}(\R^3\times S^3)$ and $\ln(f_S/a_0^2)$ is smooth. So $|\mathsf z_n|\le C$. As $f_1/f_S$ is bounded, $f_1\le\frac12C_*f_{0,n}$ with a constant $C_*\ge1$. Choose numbers $\epsilon_n\to0$ so slowly that $\mathsf we_n/\epsilon_n\to0$ in $L^{s_0}$ with decay. Let $\mathsf m_n=4C_*\rho e_n/\epsilon_n$, and let $f_{s,n}$ solve $\Div(W_nd\ln f_{s,n})=2q_n+\mathsf m_n$ with the behaviour in \eqref{static}. Then $\ln(f_{0,n}/f_{s,n})\ge0$ tends to zero uniformly, because $\mathsf w\rho^{-1}\mathsf m_n\to0$ in $L^{s_0}$ with decay. As $s_0>4$, $\ln(f_{s,n}/a_0^2)$ is regular in the pictures. So $f_1\le C_*f_{s,n}$ for large $n$. With $s_s=2f_{s,n}/W_n$ the static pair $x_s=y_s=\frac12s_s$ has $W_na_s=W_nb_s=\frac{s_s}2(q_n+\mathsf m_n)$ by \eqref{scalarab}.

\emph{Step 3: the mixture.} Let $(x,y)=(1-\epsilon_n)(x',y')+\epsilon_n(x_s,y_s)$, where $(x',y')$ belongs to $(f_1,\om_1)$ over $W_n$. By the concavity of $Wa$ and $Wb$
\[(W_na,W_nb)\ \ge\ (1-\epsilon_n)(W_na',W_nb')+\epsilon_n\tfrac{s_s}2(q_n+\mathsf m_n)(1,1)\]
in both components. Since $s_1=\mathsf r\frac{f_1}{f_{s,n}}s_s\le2C_*s_s$, we have $\frac12\epsilon_ns_s\mathsf m_n=2C_*s_s\rho e_n\ge s_1\rho e_n\ge d_n$. So $(W_na,W_nb)$ lies in $\mathsf K((1-\epsilon_n)s'q_n)+\mathsf K(\epsilon_ns_sq_n)\subset\mathsf K(sq_n)$. Hence $(x,y)\in D(W_n)$. Its angular velocity is $(1-\epsilon_n)\Om_1$, its mass is $(1-\epsilon_n)M_1+\epsilon_nM_{s,n}$ with bounded $M_{s,n}$, and its number $\hat\kappa$ converges to $\hat\kappa_1$, because $\mathsf r\to1$ uniformly and $f_{s,n}/a_0^2$ is bounded at $p_+$. Also $\sg(W_n)\to\sg_1$. Theorem~\ref{thm:reduced} for $W_n$ and $n\to\infty$ give the claim.

\emph{Several holes.} On the other rods $f_1=0$ and $f_{s,n}>0$. So the mixture has $f>0$ there, and the other rods belong to its axis, with $\om=(1-\epsilon_n)\Om_k+O(a_0^2)$. Near the end of another rod, at distance $R_k$, we use the picture of this end. By \eqref{S} the functions $\mathsf u_n$ converge there as in Step 1. Since the half-plane metric is $2R_k$ times that of $(a_0,b_0)$, the estimates above give $\mathsf we_n\le\mathsf h_n/R_k$ with functions $\mathsf h_n$ that tend to zero in $L^{s_0}$ of the picture. The volume element $\rho\,d\rho\,dz$ of $\R\times\R^2$ is $2R_k$ times that of the picture, and $\int R_k^{-k'}$ over a ball of the picture is finite for $k'<2$. By H\"older's inequality $\int\mathsf h_n^{s}R_k^{1-s}$ tends to zero if $(s-1)\frac{s_0}{s_0-s}<2$. As $s_0>4$, this holds for $s=2$. So $\mathsf we_n\to0$ in $L^2$ near this point of $\R\times\R^2$, and this is enough for the uniform convergence in Step~2. By \eqref{S} the term with $q_n$ in the equation for $\mathsf z_n$ is bounded by $C/R_k$ there, so $|\mathsf z_n|\le C$ holds for the same reason. At these finitely many points of the axis $\ln f$ is continuous and its gradient is in $L^6$ of $\R\times\R^2$, so there is a sequence of half circles about them on which the flux of \eqref{current} tends to zero. So Lemma~\ref{lem:duality} remains true for the mixture, and it is the only property of $D(W_n)$ that is used in Theorem~\ref{thm:reduced}.
\end{proof}

\section{Equality}\label{sec:equality}

We prove part (iv) of Theorem~\ref{main}. The matter may touch the axis and the horizons and may extend to infinity. So there is no certificate at hand. The idea is that a hole with equality is a maximiser among all space-times of Section~\ref{sec:class}. Hence it has a Lagrange multiplier, and this multiplier is the missing field $V$. The argument of Section~\ref{sec:argument} then applies to one space-time instead of a sequence.

\subsection{The variational problem}\label{sec:eqproblem}
Consider the functionals
\[\ell=c_1\,\sg\Om-c_2\,\frac M\sg+c_3\,\sg\hat\kappa,\qquad(c_1,c_2,c_3)\in\{(1,0,0),(1,\mu,0),(0,1,0),(1,0,\nu),(0,0,1)\},\]
with $\mu,\nu>0$. Proposition~\ref{prop:cut} bounds each of them on the wider class of Section~\ref{sec:class} by its maximum $\ell_0$ over the Kerr holes with $1\le m\le\gold$. For $(1,\mu,0)$ this is the statement itself, for $(1,0,0)$ and $(1,0,\nu)$ let $\mu\to0$, for $(0,1,0)$ divide by $\mu\to\infty$, and for $(0,0,1)$ let $\mu\to0$ and divide by $\nu\to\infty$. If a hole of Theorem~\ref{main} has equality in (i), in (ii) or in $\kappa\le\kappa_K$, then $\ell=\ell_0$ for one of these functionals, and $\ell=\ell_0$ also for $K$. Indeed, let $o=\sg\Om_H=\hat\Om(m_0)$. For equality in (i) take $(1,0,0)$. For $m_0=\gold$ equality in (ii) or (iii) is equality in (i). For $1<m_0<\gold$ take $(1,\mu,0)$ with $\mu=\hat\Om'(m_0)$ or $(1,0,\nu)$ with $\nu=-(\hat\Om'/\hat k')(m_0)$, as in Section~\ref{sec:reduction}. For $m_0=1$ take $(0,1,0)$ or $(0,0,1)$.

We fix such a functional $\ell$ and a pair $(x_1,y_1)$ over $W_1=\rho-G_0q_1$ in the class of Section~\ref{sec:class} with $\ell(x_1,y_1)=\ell_0$. We write $f,\om,h,\sg,M,\Om,\hat\kappa$ for its functions and numbers. Its rods are $I$ and possibly others. We have to show $q_1=0$ and $(x_1,y_1)=\Phi_K$, the pair of $K$ over $\rho$.

\emph{Light cones.} For a pair over $W$ put
\begin{equation}\label{ABn}
A=\Div(W\,d\ln f)-q-h|d\om|^2,\qquad B=\frac fW\,\Div(h\,d\om),\qquad n=(A,B,q).
\end{equation}
By \eqref{scalarab} $W(a\pm b)$ is $s$ times $A$ or $B$. So condition \eqref{Dab} says that $n$ lies pointwise in the cone $\mathsf C=\{A\ge\sqrt{B^2+q^2}\}$ of $\R^3$. This cone is its own dual cone.

\emph{Regularity and norms.} Let $R_k$ be the distances to the ends of all rods and let $\mathsf w=(1+r)^2\prod_k\frac{R_k}{1+r}$. This function is comparable to the function $\mathsf w_*$ of Section~\ref{sec:class}. The operator $\mathsf w\rho^{-1}\Div(\rho\,d\,\cdot)$ is elliptic in the pictures of all rods, and it is comparable to $r^2$ times the Laplacian of $\R\times\R^2$ at infinity. By \eqref{S} the functions $\mathsf wq_1/\rho$ and $\mathsf wB/\rho$ are bounded by $C(1+r)^{-1-p}$, and $\mathsf wA/\rho$ is locally bounded. So $g=W_1/\rho$, and $\ln(f/a_0^2)$ near rods, $\ln f$ elsewhere, have locally bounded norms in $W^{2,s}$ of the pictures for all $s<\infty$. We fix $s>4$ and $0<\bar p<p$, and let $\mathsf Y$ be the space of functions $\mathsf d$ on $\HH$ for which $\mathsf w\rho^{-1}\mathsf d$ is in $L^s$ of the pictures, with weights at infinity that correspond to the decay $r^{-1-\bar p}$. For $\mathsf d\in\mathsf Y$ the equation $\Div(W_1dv)=\mathsf d$ has exactly one regular solution $v$ that tends to zero at infinity, $v=c/r+O(r^{-1-\bar p})$ with derivatives, and $|v|+|c|\le C\|\mathsf d\|$. The constant is the same for all $W$ near $W_1$.

\subsection{Variations}
A variation is given by functions $\lambda$, $o$, $\mathsf k$ and a tensor $\mathsf G$, where
\begin{itemize}[leftmargin=1.6em]
\item $\lambda$ is smooth and symmetric in the pictures and a multiple of $1/r$ near infinity;
\item $o$ has bounded support, it is smooth and symmetric near the axis, with $\eta\in\R^4$, and near the $i$-th rod $o=o_i+a_0^2\chi$ with a number $o_i$ and a smooth symmetric $\chi$;
\item $\mathsf k$ is bounded and $\mathsf G$ is a smooth symmetric trace-free tensor. Both have compact support in $\HH$.
\end{itemize}
For small $t$ let $g_t$ be the metric on $\HH$ with $\sqrt{|g_t|}\,g_t^{-1}=\mathrm{Id}+t\,\mathsf G+O(t^2)$ and with the volume element $d\rho\,dz$. Put $f_t=fe^{t\lambda}$, $\om_t=\om+to$, $q_t=(1-t\mathsf k)q_1$, and let $W_t$ be the solution of $\Lap_{g_t}W_t=q_t$ that vanishes on $\{\rho=0\}$ and satisfies $W_t/\rho\to1$ at infinity. So $W_t=W_1+t\,\mathsf v+O(t^2)$ with
\begin{equation}\label{wdot}
\Lap\mathsf v=-\mathsf kq_1-\Div(\mathsf G\,dW_1),\qquad\mathsf v=0\text{ on }\{\rho=0\},\qquad\mathsf v=O(\rho/r^2).
\end{equation}
Let $n_t$ be the triple \eqref{ABn}, formed with $g_t$, and let $\ell_t$ be the value of $\ell$, where $\sg_t$ and $\hat\kappa_t$ are computed with $W_t$ as in \eqref{sigma}; near $p_+$ this means $\hat\kappa=\lim\rho f/(Wa_0^2)$.

\begin{lemma}\label{lem:penalty}
For small $t>0$ we have $\ell_t\le\ell_0+C\,\|\dist(n_t,\mathsf C)\|_{\mathsf Y}$.
\end{lemma}
\begin{proof}
\emph{The metric $g_t$.} There is a diffeomorphism $\phi$ of $\overline\HH$ that is conformal from $g_t$ to the flat metric, fixes $p_\pm$ and infinity, and satisfies $\phi(w)=\mathsf bw+O(1)$ at infinity with $\mathsf b>0$. It is conformal in the usual sense near $\{\rho=0\}$ and near infinity. We transport $(f,\om,W,q)$ by $\phi$ and replace the result by $(f,\mathsf b^{-1}\om,\mathsf bW,\mathsf bq)$. Then $W/\rho\to1$ again, $n$ is multiplied by a positive function, and $\sg,M,\Om,\hat\kappa$ become $\mathsf b\sg,\mathsf bM,\mathsf b^{-1}\Om,\mathsf b^{-1}\hat\kappa$. So $\ell$ does not change, and we may use the bound $\ell\le\ell_0$ over $(\HH,g_t)$ for all pairs of the wider class of Section~\ref{sec:class}.

\emph{Repair.} Let $\mathsf d=\dist(n_t,\mathsf C)$ and $\epsilon=\|\mathsf d\|_{\mathsf Y}$, which is small. If $\epsilon=0$ there is nothing to show. The triple $n_t+(2\mathsf d,0,0)$ lies in $\mathsf C$. Let $f_{\mathsf s}$ solve $\Div(W_t\,d\ln f_{\mathsf s})=2q_t+\mathsf d/\epsilon$, with the same rods and with $f_{\mathsf s}\to1$ at infinity. The difference of $\ln f_{\mathsf s}$ and the sum of the Schwarzschild functions $\ln f_S$ of the rods solves an equation whose right side is bounded in $\mathsf Y$. So it is bounded, and $f_t\le C_1f_{\mathsf s}$ with a constant $C_1\ge1$ that does not depend on $t$. Consider the mixture $(1-\epsilon')(x_t,y_t)+\epsilon'(x_{\mathsf s},y_{\mathsf s})$ of the given pair and the static pair $x_{\mathsf s}=y_{\mathsf s}=f_{\mathsf s}/W_t$, with $\epsilon'=4C_1\epsilon$. As $Wa$ and $Wb$ are concave, for the mixture
\[(Wa,Wb)\ \ge\ (1-\epsilon')(W_ta_t,W_tb_t)+\epsilon'\,\frac{s_{\mathsf s}}2\Big(q_t+\frac{\mathsf d}\epsilon\Big)(1,1)\]
in both components, and $\epsilon'\frac{s_{\mathsf s}}2\frac{\mathsf d}\epsilon=2C_1s_{\mathsf s}\mathsf d\ge\frac{s_t}2\cdot2\mathsf d$. So the mixture satisfies \eqref{Dab} over $W_t$, by the rules for the cones $\mathsf K(\mathsf m)$ in the proof of Proposition~\ref{prop:cut}. It belongs to the wider class of Section~\ref{sec:class}, with $s_0=s$ and $\bar p$ in place of $p$: $f$ is regular because $s>4$, and $q_t$ satisfies \eqref{S}. Since $\om$ is replaced by $(1-\epsilon')\om_t$, the function $B$ of the mixture is bounded by a multiple of $|B_t|+\frac{W^2}f|d\om_t||d\ln\frac{f_{\mathsf s}}{f_t}|$. The function $B_t$ contains the products of $\mathsf G$ with the second derivatives of $\om$. These need not be bounded, but they are in $L^s$ on compact sets, because $\Div(h\,d\om)$ is bounded there. So \eqref{Sweak} holds. The functional $\ell$ is affine over the fixed $W_t$. Hence $(1-\epsilon')\ell_t+\epsilon'\ell(x_{\mathsf s},y_{\mathsf s})\le\ell_0$. The two values of $\ell$ on the left are bounded, and the claim follows.
\end{proof}

\subsection{The multiplier}
Dots denote derivatives at $t=0$. The factor $W_t/W_1$ of $W_t$ contributes the term $\frac{W_t}{W_1}(A,0,0)$ to $n_t$, and $A$ is not assumed to decay. This is harmless: up to an element of $\mathsf Y^3$ it is $\frac{W_t}{W_1}n_1$, a positive multiple of the triple $n_1$ of the given pair. So
\[n_t=\frac{W_t}{W_1}\,n_1+t\,\dot n^\circ+O(t^2),\qquad\dot n^\circ=\dot n-\frac{\mathsf v}{W_1}n_1\in\mathsf Y^3,\]
with an error in $\mathsf Y^3$. Here one uses that $\mathsf v/W_1$ is in $W^{2,s}$ of the pictures (Step~1 of the proof of Proposition~\ref{prop:cut}), and that $\partial_{a_0}v/a_0$ is an eigenvalue of the Hessian of $v$ in the picture.

\begin{lemma}\label{lem:multiplier}
There are functions $\upsilon_1,\upsilon_2,\upsilon_3$ on $\HH$, in the dual space of $\mathsf Y$, with $\upsilon_1\ge\sqrt{\upsilon_2^2+\upsilon_3^2}$ almost everywhere, such that $\upsilon_1\,A+\upsilon_2\,B+\upsilon_3\,q_1=0$ almost everywhere and
\begin{equation}\label{KKT}
\dot\ell+\int_\HH\big(\upsilon_1\dot A+\upsilon_2\dot B+\upsilon_3\dot q\big)\dvol=0
\end{equation}
for every variation. Here $\dot n$ may be replaced by $\dot n^\circ$.
\end{lemma}
\begin{proof}
Let $T(P)\subset\R^3$ be the closure of $\bigcup_{t>0}t\,(\mathsf C-n_1(P))$. This is a closed convex cone, it contains $\mathsf C$ and $\pm n_1(P)$, and $\frac1t\dist\big(\frac{W_t}{W_1}n_1+t\dot n^\circ,\mathsf C\big)$ is at most $|\dot n^\circ|$ and tends to $\dist(\dot n^\circ,T)$. By dominated convergence and Lemma~\ref{lem:penalty}
\[\dot\ell\le C\,\|\dist(\dot n^\circ,T)\|_{\mathsf Y}=:\mathsf N(\dot n^\circ).\]
The variations form a linear space, and $\dot\ell$ and $\dot n^\circ$ are linear. If $\dot n^\circ=0$, then $\dot\ell=0$. So $\dot\ell$ is a linear function of $\dot n^\circ$ that is bounded by the sublinear function $\mathsf N$, and by the theorem of Hahn and Banach it extends to a linear functional on $\mathsf Y^3$ that is bounded by $\mathsf N$. We write it as $-\int\ip{(\upsilon_1,\upsilon_2,\upsilon_3)}{\cdot}$. It is $\le0$ on all sections of $T$. Hence $(\upsilon_1,\upsilon_2,\upsilon_3)$ is in the dual cone of $\mathsf C$, which is $\mathsf C$, and it is orthogonal to $n_1$.
\end{proof}

\emph{The certificate.} We put
\begin{equation}\label{Vmult}
\mathsf e_0=\frac{\upsilon_2\,f}{W_1},\qquad\eta_1=-2\upsilon_1,\qquad\eta_2=2\mathsf e_0,\qquad V=(P,Q)=\big(\tfrac S2\eta_1+\eta_2,\ \tfrac S2\eta_1-\eta_2\big),\quad S=\frac{2f}{W_1}.
\end{equation}
So $-P/S=\upsilon_1-\upsilon_2\ge0$ and $-Q/S=\upsilon_1+\upsilon_2\ge0$. The variations with $\mathsf k=0$, $\mathsf G=0$ have
\begin{equation}\label{dotAB}
\begin{aligned}
\dot A&=\Div(W_1d\lambda)+2h|d\om|^2\lambda-2h\,d\om\cdot do,\\
\dot B&=\frac f{W_1}\Div(h\,do)-\lambda B-\frac{2W_1^2}f\,d\om\cdot d\lambda .
\end{aligned}
\end{equation}
If $\lambda$ and $o$ have compact support in $\HH$, then $\dot\ell=0$, and \eqref{KKT} says that $V$ is a weak solution of
\begin{equation}\label{e34b}
\begin{gathered}
\Div(W_1d\eta_1)=2h\,(d\om\cdot d\eta_2-\eta_1|d\om|^2)+\eta_2\Div(h\,d\om),\\
\Div\big(h(d\eta_2-2\eta_1d\om)\big)=0 .
\end{gathered}
\end{equation}
This is a linear elliptic system with locally bounded coefficients, so $V\in W^{2,s}_{\rm loc}(\HH)$.

\begin{lemma}\label{lem:Vneg}
$P,Q<0$ in $\HH$. With $u,\tau$ as in \eqref{utau} we have $\upsilon_1=u\ch$, $\upsilon_2=-u\sh$. Moreover $n_1=q_1\,(\ch,\sh,1)$, and $\upsilon_3=-u$ where $q_1>0$. So $(x_1,y_1)$ and $V$ satisfy \eqref{e12} and \eqref{e34}.
\end{lemma}
\begin{proof}
Two elements of $\mathsf C$ are orthogonal only if one of them is zero or if they are positive multiples of $(1,c,c')$ and $(1,-c,-c')$ with $c^2+c'^2=1$. In all cases $(A+B)(\upsilon_1+\upsilon_2)=(A-B)(\upsilon_1-\upsilon_2)$, that is, $aQ=bP$ for the functions $a,b$ of $(x_1,y_1)$. With this relation \eqref{e34b} is the Jacobi equation in the proof of Lemma~\ref{lem:comparison}. So $-P\ge0$ satisfies
\[\LW(-P)-\frac4S\,dX\cdot d(-P)+\Big(\frac{2|dX|^2}{S^2}-\frac{2a}S\Big)(-P)=-\frac{2|dX|^2}{S^2}(-Q)\le0,\]
where $X=x_1$, and similarly for $-Q$. By the strong maximum principle each of $P,Q$ is negative in $\HH$ or vanishes identically. If $P=0$ and $Q<0$, then $dx_1=0$, but $x_1\to\infty$ at the axis. In the same way $Q=0$, $P<0$ is impossible. If $P=Q=0$, then $\upsilon_1=\upsilon_2=\upsilon_3=0$ and $\dot\ell=0$ for all variations. This is false, since $\dot\ell$ contains $c_1\sg\,o_I$ and the terms with $c_2,c_3$ are not zero for a suitable $\lambda$. So $P,Q<0$, that is, $\upsilon_1>|\upsilon_2|$. Where $n_1\ne0$ it is a positive multiple of $(\upsilon_1,-\upsilon_2,-\upsilon_3)$ with $\upsilon_3^2=\upsilon_1^2-\upsilon_2^2=u^2$. In particular $q_1\neq0$ there, so $\upsilon_3=-u$ and $n_1=\frac{q_1}u(\upsilon_1,-\upsilon_2,u)$. This is \eqref{e12}, and with it the last term of the first equation in \eqref{e34b} is $-2q_1u\sinh^2\tau$.
\end{proof}

So all pointwise identities of Section~\ref{sec:response} hold for $(x_1,y_1)$ and $V$. What is missing is the behaviour at $\{\rho=0\}$. We need much less than in Section~\ref{sec:boundary}.

\begin{lemma}\label{lem:softbdry}
Put $c_+=c_3\sg\hat\kappa$, and let $\mathsf P=1+c_+/|\zeta|$ near $p_+$, with $\zeta$ as in Definition~\ref{def:cert} up to terms of higher order, that is, $|\zeta|=g(p_+)R$, $R=|(\rho,z)-p_+|$, and $\mathsf P=1$ elsewhere. Let $D$ be a bounded part of $\overline\HH$. Then with constants that depend on $D$, for every $\alpha_0<1$ and $\delta_0>0$, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\upsilon_1\le C\mathsf P$. Outside a neighbourhood of $p_+$, and everywhere if $c_3=0$, $\upsilon_1$ is H\"older continuous in the pictures with exponent $\alpha_0$, up to $\{\rho=0\}$, and $\rho\,|d\upsilon_1|\le C\rho^{\alpha_0/2}$. Near $p_+$ one has $\upsilon_1=\frac{c_+}{2|\zeta|}+\upsilon_1^{\rm r}$ with $|\upsilon_1^{\rm r}|+\rho^{1-\alpha_0}R^{\alpha_0}|d\upsilon_1^{\rm r}|\le CR^{-\delta_0}$.
\item $|\upsilon_2|\le C\mathsf P\,\rho^{1/2}$.
\end{enumerate}
At infinity $\upsilon_1+\rho^{1-\alpha_0}r^{\alpha_0}|d\upsilon_1|\le Cr^{\bar p}$.
\end{lemma}
\begin{proof}
(a) We take $o=0$ in \eqref{KKT}. By \eqref{dotAB}
\begin{equation}\label{weakp}
\int_\HH \upsilon_1\big[\Div(W_1d\lambda)+2h|d\om|^2\lambda\big]-\upsilon_2\Big[\lambda B+\frac{2W_1^2}f\,d\om\cdot d\lambda\Big]\dvol=-\dot\ell .
\end{equation}
If $\lambda$ has bounded support, then $\dot\ell=c_+\lambda(p_+)$. By Definition~\ref{def:regular} $\frac{W_1}f|d\om|\le C$ in the pictures and also in the metric $d\rho^2+dz^2$, $B/\rho$ is bounded (after the factor of the conformal map to the picture), and $|\upsilon_2|\le \upsilon_1$. So away from $p_+$ the function $\upsilon_1$, which is in $L^{s'}$, $\frac1s+\frac1{s'}=1$, solves in the full balls of the pictures, across $\{\rho=0\}$,
\[\rho^{-1}\Div(\rho g\,d\upsilon_1)=\Div\mathsf f_1+\mathsf f_2,\qquad|\mathsf f_1|+|\mathsf f_2|\le C\,\upsilon_1,\]
in the sense of distributions, where the operator on the left and $\Div$ on the right are those of the picture and $g\in C^{1,\alpha_0}$. By duality with the Dirichlet problem in $W^{2,s}$, $\upsilon_1\in L^{s_1}$ implies $\upsilon_1\in W^{1,s_1}$ on smaller balls. By Sobolev's theorem, after finitely many steps, $\upsilon_1\in W^{1,s_1}$ for all $s_1<\infty$. So $\upsilon_1$ is H\"older continuous in the pictures. The disc of radius $\frac\rho2$ about a point has diameter at most $C\rho^{1/2}$ in the picture, so $\upsilon_1$ oscillates there by at most $C\rho^{\alpha_0/2}$. On such discs, scaled to size one, \eqref{e34b} is a system with bounded coefficients for $(\eta_1,\frac{W_1}f\eta_2)$. It gives $\rho\,|d\upsilon_2|\le C\sup \upsilon_1$, and then the first equation gives the bound for $|d\upsilon_1|$. At infinity we apply the same estimate on half annuli that are scaled to size one. The norm of $\upsilon_1$ in the dual space of $\mathsf Y$ bounds the scaled $L^{s'}$ norm by $Cr^{\bar p}$.

In the picture at $p_+$, $R=\frac12|x|^2$. The function $R^{-1}$ is a multiple of the fundamental solution of $\R^4$, and $\frac{c_+}{2|\zeta|}$ accounts for the right side $-c_+\lambda(p_+)$ of \eqref{weakp}. So $\upsilon_1^{\rm r}$ solves an equation as above without a point source, where now $\mathsf f_1=O(|x|^{-1-2\delta_0})$ and $\mathsf f_2=O(|x|^{-2-2\delta_0})$ up to terms $C\upsilon_1^{\rm r}$. We may assume that $\alpha_0\ge1-2\delta_0$. Here we used that $g$ is symmetric and $C^{1,\alpha_0}$, so $g-g(p_+)=O(|x|^{1+\alpha_0})$, and $\frac Wf|d\om|\le Cb_0$. The solution is $O(|x|^{-2\delta_0})$, and scaled estimates in the balls about points with $|x|=t$ of radius $t/4$ give the bound for the derivative.

(b) Near a compact part of $\{\rho=0\}$ we use the coordinates $(\rho,z)$ also at the ends of the rods, and we write $\Div(\rho^3d\,\cdot)$ as the Laplacian of $\R\times\R^4$. Put $\mathsf f_0=\rho f/W_1=f/g$ and $\chi_0=\upsilon_2/\rho$, so $\mathsf e_0=\mathsf f_0\chi_0$. Since $h\mathsf f_0^2=\rho^3g$, the second equation of \eqref{e34b}, multiplied by $\mathsf f_0$, is
\begin{equation}\label{chieq}
\Div(\rho^3g\,d\chi_0)+\rho^3g\,\mathsf c\,\chi_0=-2\mathsf f_0\Div(\upsilon_1\,h\,d\om),\qquad\mathsf c=\frac{\Div(h\,d\mathsf f_0)}{\rho^3g}\mathsf f_0 .
\end{equation}
We claim that $|\mathsf c|\le C\rho^{-3/2}$ and that the right side is at most $C\mathsf P\,\rho^3\rho^{-2}$. For the second claim note that $\mathsf f_0h=\rho^3g^2/f$ and $|d\om|/f\le C/\rho$, that $|d\upsilon_1|\le C\mathsf P/\rho$ by the proof of (a), and that $\mathsf f_0\Div(h\,d\om)=\rho B$ with $|B|\le C$. For the first claim, $\Div(h\,d\mathsf f_0)\mathsf f_0/\rho^3g$ equals
\[\Lap\ln\mathsf f_0+(3d\ln\rho+2d\ln g-d\ln f)\cdot d\ln\mathsf f_0 .\]
Write $\ln f=\ln a_0^2+v$, where $a_0=1$ away from the rods. Then $|dv|+|dg|\le CR^{-1/2}\le C\rho^{-1/2}$ in the metric $d\rho^2+dz^2$, where $R$ is the distance to the ends. (Near an end even $|dv|+|dg|\le CR^{-\delta_0}$ for every $\delta_0>0$, because $v$ and $g$ are symmetric and in $W^{2,s}$ for all $s<\infty$, so that their gradients in the picture are H\"older continuous and vanish at the origin.) Moreover $\Lap\ln f=\frac{A+q_1+h|d\om|^2}{W_1}-d\ln W_1\cdot d\ln f$, and $|\Lap g|\le C\rho^{-3/2}$ because $\rho\Lap g+2\partial_\rho g=q_1$. All terms are therefore $O(\rho^{-3/2})$, except $2d\ln\rho\cdot d\ln a_0^2-|d\ln a_0^2|^2$. This is zero, because $\ln\rho=\ln a_0+\ln b_0$ and $da_0\cdot db_0=0$.

Now $|\chi_0|\le \upsilon_1/\rho\le C\mathsf P/\rho$. In $\R\times\R^4$ the function $\rho^{-2}$ is harmonic, and
\[\Lap\rho^{-1/2}=-\tfrac34\rho^{-5/2},\qquad\Lap\big(R^{-1}\rho^{-1/2}\big)=-\big(R^{-2}+\tfrac34\rho^{-2}\big)R^{-1}\rho^{-1/2},\]
\[\Lap\big(R^{-2}\rho^{-1/2}\big)=-\tfrac34\rho^{-2}\,R^{-2}\rho^{-1/2} .\]
Fix $z_0$ and compare $\pm\chi_0$ on $\{0<\rho<\rho_1,|z-z_0|<1\}$ with
\[C_2\,(1+c_+R^{-1})\,\rho^{-1/2}+C_3\,\frac{(z-z_0)^2}\rho+\epsilon\big(\rho^{-2}+\rho^{-7/4}+\rho^{-1/2}(1+R^{-2})\big),\]
where $R=|(\rho,z)-p_+|$ and the terms with $R$ are left out if $c_3=0$ or if $p_+$ is not in the closure of the set. If $p_+$ lies near the lines $|z-z_0|=1$ we change the length of the interval. We choose first $\rho_1$ small, then $C_3$ and then $C_2$ large. On the lines and on $\{\rho=\rho_1\}$ this function is then larger than $|\chi_0|$. For $\epsilon>0$ it is also larger near $\{\rho=0\}$. Since $\Lap\rho^{-1}=-\rho^{-3}$ and $\Lap\rho^{-7/4}=-\frac7{16}\rho^{-15/4}$, the Laplacian of the function is at most
\[-\tfrac34C_2(1+c_+R^{-1})\rho^{-5/2}-C_3\frac{(z-z_0)^2}{\rho^3}+\frac{2C_3}\rho-\epsilon\Big(\tfrac7{16}\rho^{-15/4}+\tfrac34\rho^{-5/2}(1+R^{-2})\Big).\]
The remaining terms of \eqref{chieq} for this function contain a factor $|dg|\le CR^{-1/2}\le C\rho^{-1/2}$ or $|\mathsf c|\le C\rho^{-3/2}$. They, the term $2C_3/\rho$ and the right side of \eqref{chieq} are dominated by the negative terms. For example, the contribution of $\epsilon\rho^{-2}$ is at most $C\epsilon\rho^{-7/2}$, and this is dominated by $\epsilon\rho^{-15/4}$. By the maximum principle $|\chi_0|$ is at most this function. We let $\epsilon\to0$ and put $z=z_0$.
\end{proof}

\subsection{The response function}
Let $C_I=c_1\Om+c_2M/\sg^2+c_3\hat\kappa\ge0$. Let $\Psi$ be the solution of
\begin{equation}\label{Psi}
\Lap\Psi=2\,d\upsilon_1\cdot d\ln f+\frac{6h}{W_1}\,d\om\cdot(\upsilon_1\,d\om+d\mathsf e_0)+\frac{2\mathsf e_0}{W_1}\,\Div(h\,d\om)
\end{equation}
with $\Psi=0$ on the axis and at infinity, $\Psi=C_I-4\upsilon_1$ on $I$ and $\Psi=-4\upsilon_1$ on the other rods. If $c_3>0$ we require in addition that $\Psi-c_+(\cos\vartheta-1)/|\zeta|=O(R^{-\delta_0})$ at $p_+$, where $\vartheta$ is the angle at $p_+$ with $\vartheta=0$ on the axis. Put
\[\Xi=\Psi+2(\upsilon_1+u) .\]

\emph{Existence of $\Psi$.} In a disc of radius $\rho/2$ we have $|d\mathsf e_0|\le C\mathsf P\,\frac f{\rho W_1}$ by \eqref{e34b}, so $\frac h{W_1}|d\om||d\mathsf e_0|\le C\mathsf P/\rho$. By Lemma~\ref{lem:softbdry} the right side of \eqref{Psi} is at most $C\rho^{\alpha_0/2-2}$ near $\{\rho=0\}$ away from $p_+$, because $|d\ln f|\le C/\rho$. At infinity it is at most $Cr^{\bar p-3}(r/\rho)^{1-\alpha_0}$, because $d\ln f=O(r^{-2})$, $d\om=O(r^{-3-p})$, $\mathsf wB/\rho=O(r^{-1-p})$ and $p>\bar p$. At $p_+$ the function $c_+(\cos\vartheta-1)/|\zeta|$ has the Laplacian $-c_+/(|\zeta|R^2)$, and this is the leading term $2\,d\frac{c_+}{2|\zeta|}\cdot d\ln a_0^2$ of the right side. By the bound $|d\ln(f/a_0^2)|\le CR^{-\delta_0}$ and Lemma~\ref{lem:softbdry} the rest is at most $CR^{-2-\delta_0}(\sin\vartheta)^{\alpha_0-2}$. The functions $\rho^{\alpha_0/2}$ and, for $\delta_0<\alpha_0$, $R^{-\delta_0}(\sin\vartheta)^{\alpha_0}$ are barriers for these terms:
\begin{equation}\label{barR}
\Lap\big(R^{-\delta_0}(\sin\vartheta)^{\alpha_0}\big)\le-\alpha_0(1-\alpha_0)\,R^{-\delta_0-2}(\sin\vartheta)^{\alpha_0-2} .
\end{equation}
For $\delta_0<\beta_0<1$ the harmonic function $R^{-\beta_0}\cos(\beta_0(\vartheta-\frac\pi2))$ is positive on $\{\rho\ge0\}$ and larger than $R^{-\delta_0}$ near $p_+$. Its small multiples show that the point $p_+$ can be ignored in the comparison of functions that are $O(R^{-\delta_0})$. So $\Psi$ exists and is unique, it is continuous at the inner points of the axis and the rods, and it tends to zero at infinity because $\bar p<1$.

\begin{lemma}\label{lem:Xinew}
The function $\Xi$ satisfies \eqref{Xi} in $\HH$. For all functions $\mathsf k$ and tensors $\mathsf G$ as above
\begin{gather}
\int_\HH\mathsf k\,q_1\,\Xi\dvol=0,\label{Xizero}\\
\int_\HH\Big[\mathsf G\big(dW_1,\,\tfrac12d\Xi-d\upsilon_1-du\big)+W_1\mathsf G(d\upsilon_1,d\ln f)+h\,\mathsf G(\upsilon_1\,d\om+d\mathsf e_0,\,d\om)\Big]\dvol=0 .\label{Gzero}
\end{gather}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:Vneg} all functions satisfy \eqref{e12} and \eqref{e34}. We write $W,q$ for $W_1,q_1$ and use the frame \eqref{frame}. Put
\begin{align*}
\mathsf l_1&=\ch\,\al+\sh\,\be, & \mathsf j_1&=\ch\,\theta+\sh\,\varpi-2\sh\,\mathsf l_2,\\
\mathsf l_2&=\sh\,\al+\ch\,\be, & \mathsf j_2&=\sh\,\theta+\ch\,\varpi-2\sh\,\mathsf l_1 .
\end{align*}
By \eqref{dS} $d\ln f=G-2\mathsf l_1$ and $d\om=-S\,\mathsf l_2$, and $d\tau=\varpi-2\mathsf l_2$. As $\upsilon_1=u\ch$ and $\mathsf e_0=-\frac12uS\sh$, this gives
\[d\upsilon_1=u\,\mathsf j_1,\qquad \upsilon_1\,d\om+d\mathsf e_0=-\tfrac12uS\,\mathsf j_2 .\]
For the symmetric product $\odot$ of $1$-forms, and also for the scalar product,
\begin{equation*}
\mathsf l_2\odot\mathsf j_2-\mathsf l_1\odot\mathsf j_1=\be\odot\varpi-\al\odot\theta ,\tag{$*$}
\end{equation*}
because $\ch\,\mathsf l_1-\sh\,\mathsf l_2=\al$ and $\ch\,\mathsf l_2-\sh\,\mathsf l_1=\be$. Since $hS^2=4W$, \eqref{Psi} and the first equation of \eqref{e34} say
\begin{align*}
\Lap\Psi&=2u\,\mathsf j_1\cdot(G-2\mathsf l_1)+12u\,\mathsf l_2\cdot\mathsf j_2-\tfrac{2q}Wu\sinh^2\tau,\\
\Lap\upsilon_1&=-u\,G\cdot\mathsf j_1-4u\,\mathsf l_2\cdot\mathsf j_2+\tfrac qWu\sinh^2\tau .
\end{align*}
So $\Lap(\Psi+2\upsilon_1)=4u(\mathsf l_2\cdot\mathsf j_2-\mathsf l_1\cdot\mathsf j_1)=4u(\be\cdot\varpi-\al\cdot\theta)$. We add $2\Lap u=-2u\,G\cdot\theta-2u(|\varpi|^2+4|\be|^2)$ from \eqref{superu} and get \eqref{Xi}.

Take a variation with $\lambda=0$ and $o=0$. The function $\mathsf v$ in \eqref{wdot} changes $W$, and at fixed $q$, $f$, $\om$ this gives
\[\delta A=\Div(\mathsf v\,d\ln f)-\frac{3\mathsf vh}{W_1}|d\om|^2,\qquad \delta B=-\frac{\mathsf v}{W_1}B+\frac f{W_1}\Div\Big(\frac{3\mathsf vh}{W_1}d\om\Big).\]
We integrate by parts and use \eqref{Psi}:
\begin{align*}
\int_\HH(\upsilon_1\,\delta A+\upsilon_2\,\delta B)\dvol&=-\frac12\int_\HH\mathsf v\Lap\Psi\dvol-2\int_{\rm rods}\upsilon_1\,\partial_\rho\mathsf v\,dz\\
&=-\frac12\int_\HH\Psi\Lap\mathsf v\dvol-\frac12C_I\int_I\partial_\rho\mathsf v\,dz .
\end{align*}
The first boundary term comes from $\mathsf v\,\partial_\rho\ln f\to2\,\partial_\rho\mathsf v$ on the rods, and in the second step we used Green's formula and the boundary values of $\Psi$. On the other hand $\dot\Om=\dot M=0$ and $\dot\sg=\frac12\int_I\partial_\rho\mathsf v\,dz$. If $c_3=0$, then $\dot\ell=C_I\dot\sg$. If $c_3>0$, then $\dot{\hat\kappa}=-\hat\kappa\,\mathsf m$, $\mathsf m=\partial_\rho\mathsf v/\partial_\rho W_1$ at $p_+$, so $\dot\ell=C_I\dot\sg-c_+\mathsf m$. In this case the half circle $\{|\zeta|=\epsilon\}$ contributes $-c_+\mathsf m$ to the first integration by parts, since $\upsilon_1\,\mathsf v\,\partial_R\ln f\to\frac{c_+\mathsf m}2\sin\vartheta\cdot\frac1R$, and $-\frac12(-4c_+\mathsf m)$ to the second one, since there $\Psi=c_+(\cos\vartheta-1)/|\zeta|+\dots$ and $\int_0^\pi2\sin\vartheta(\cos\vartheta-1)d\vartheta=-4$. The sum is $+c_+\mathsf m$. So in all cases
\begin{equation}\label{vtotal}
\dot\ell+\int_\HH(\upsilon_1\,\delta A+\upsilon_2\,\delta B)\dvol=-\frac12\int_\HH\Psi\,\Lap\mathsf v\dvol .
\end{equation}
The other contributions to \eqref{KKT} come from $\dot q=-\mathsf kq_1$ and from $\mathsf G$. The first one is $\int(-\upsilon_1+\upsilon_3)\dot q=\int(\upsilon_1+u)\mathsf kq_1$ by Lemma~\ref{lem:Vneg}. The second one is
\[\int_\HH\big[\upsilon_1\Div(W_1\mathsf G\,d\ln f)-\upsilon_1\,h\,\mathsf G(d\om,d\om)+\mathsf e_0\Div(h\,\mathsf G\,d\om)\big]\dvol .\]
We insert \eqref{wdot} in \eqref{vtotal}. With $\mathsf G=0$ the sum is $\int\mathsf kq_1(\frac12\Psi+\upsilon_1+u)$, and this is \eqref{Xizero}. With $\mathsf k=0$ we integrate by parts once more and obtain \eqref{Gzero}.
\end{proof}

\begin{lemma}\label{lem:liminf}
$\liminf\Xi\ge0$ at every point of $\{\rho=0\}$ and at infinity.
\end{lemma}
\begin{proof}
At infinity $\Psi\to0$ and $\upsilon_1,u\ge0$. Let $P_0\in\{\rho=0\}$, and first $P_0\ne p_+$ or $c_3=0$. By Lemma~\ref{lem:softbdry}(a) $\upsilon_1$ is continuous at $P_0$. The boundary values of $\Psi$ near $P_0$ are at least $-4\upsilon_1$, so $\liminf\Psi\ge-4\upsilon_1(P_0)$. By Lemma~\ref{lem:softbdry}(b) $\upsilon_2\to0$, so $u=(\upsilon_1^2-\upsilon_2^2)^{1/2}\to \upsilon_1(P_0)$. Hence $\liminf\Xi\ge0$.

Let $c_3>0$ and $P_0=p_+$. Let $\mathsf k_0(\vartheta)$ be a smooth function that is zero for $\vartheta<\frac\pi2$ and one for $\vartheta>\frac{3\pi}4$. The function
\[\mathsf J=\Psi-\frac{c_+(\cos\vartheta-1)}{|\zeta|}+4\,\mathsf k_0\,\upsilon_1^{\rm r}\]
has the boundary values $0$ on the axis and $C_I\ge0$ on the rod near $p_+$. By Lemma~\ref{lem:softbdry} and the equation for $\upsilon_1$ its Laplacian is at most $CR^{-2-\delta_0}(\sin\vartheta)^{\alpha_0-2}$ in absolute value. We have $\mathsf J\ge-CR^{-\delta_0}(\sin\vartheta)^{\alpha_0}$ on a half circle $R=R_1$. Near its end points, with $z=z_0$, this follows from a comparison of $-\mathsf J$ with a multiple of $C\rho^{\alpha_0}+(z-z_0)^2-\rho^2$. By \eqref{barR} and the remark after it the same bound holds for $R\le R_1$. Moreover $0\le \upsilon_1-u\le \upsilon_2^2/\upsilon_1\le C\sin\vartheta$ near $p_+$, because $\upsilon_1\ge\frac{c_+}{4|\zeta|}$ there. Since $\Xi=\Psi+4\upsilon_1-2(\upsilon_1-u)$,
\[\Xi\ \ge\ \frac{c_+(1+\cos\vartheta)}{|\zeta|}+4(1-\mathsf k_0)\,\upsilon_1^{\rm r}-CR^{-\delta_0}(\sin\vartheta)^{\alpha_0}-C\sin\vartheta .\]
For $\vartheta\le\frac{3\pi}4$ the first term dominates. For the other angles put $\vartheta'=\pi-\vartheta$. The right side is at least $c\,\vartheta'^2/R-CR^{-\delta_0}\vartheta'^{\alpha_0}-C\vartheta'\ge-CR^{(\alpha_0-2\delta_0)/(2-\alpha_0)}-CR$. This tends to zero if $\alpha_0>2\delta_0$.
\end{proof}

\subsection{End of the proof of Theorem \ref{main}\textup{(iv)}}\label{sec:endproof}
\emph{There is no pressure.} By \eqref{Xizero} $\Xi=0$ almost everywhere where $q_1>0$. The trace-free part of the tensor that is paired with $\mathsf G$ in \eqref{Gzero} vanishes. With the $1$-forms in the proof of Lemma~\ref{lem:Xinew} and with $W=W_1$ this tensor is
\begin{align*}
&W\,G\odot\big(\tfrac12d\Xi-u\,\mathsf j_1-u\,\theta\big)+Wu\,\mathsf j_1\odot(G-2\mathsf l_1)+2Wu\,\mathsf j_2\odot\mathsf l_2\\
&\qquad=\tfrac12\,dW\odot d\Xi-Wu\,G\odot\theta+2Wu\,(\be\odot\varpi-\al\odot\theta)
=\tfrac12\,dW\odot d\Xi-2Wu\,(\al'\odot\theta-\be\odot\varpi)
\end{align*}
by $(*)$. Its trace-free part is $2\mathcal E$ for the stress tensor \eqref{stress} with $\Pi=\Xi$. So $\mathcal E=0$, and by Lemma~\ref{lem:stress}
\[\Lap\Xi\le|G||d\Xi|,\]
where $G=d\ln W_1$ is locally bounded in $\HH$. By Lemma~\ref{lem:liminf} and the minimum principle $\Xi\ge0$, and either $\Xi>0$ in $\HH$ or $\Xi=0$ identically. In the second case $\Psi=0$ and $\upsilon_2=0$ on the axis give $\upsilon_1=0$ there. By \eqref{weakp} $\upsilon_1\ge0$ is a solution of a linear elliptic equation with bounded coefficients in the picture of the axis, since $|\upsilon_2|\le \upsilon_1$. Harnack's inequality \cite[Theorem 8.20]{GT} gives $\upsilon_1=0$ near the axis, which contradicts Lemma~\ref{lem:Vneg}. So $\Xi>0$. Hence $q_1=0$ and $W_1=\rho$, and by Lemma~\ref{lem:Vneg} $a=b=0$ for $(x_1,y_1)$.

\emph{The pair is that of $K$.} The pair $\Phi_K=(x_K,y_K)$ is in the class of Section~\ref{sec:class}, and it also has $\ell(\Phi_K)=\ell_0$. So Lemmas~\ref{lem:multiplier} to \ref{lem:softbdry} hold for $\Phi_K$ in place of $(x_1,y_1)$. Let $\upsilon_1,\upsilon_2$ belong to $\Phi_K$. We use \eqref{KKT} for the direction from $\Phi_K$ to $(x_1,y_1)$, that is, $\lambda=(f_1-f_K)/f_K$ and $o=\om_1-\om_K$. This is a limit of the variations above. At infinity $\lambda$ is the sum of a multiple of $1/r$ and of a function $\lambda'=O(r^{-1-p})$. We multiply $\lambda'$ and $o=O(r^{-2-p})$ by cut-off functions that vanish for $r>2T$. By the last statement of Lemma~\ref{lem:softbdry} this changes the integral in \eqref{KKT} by $O(T^{\bar p-p})$, which tends to zero. If $(x_1,y_1)$ has other rods, then $\lambda$ and $o$ are smooth across their inner points and Lipschitz at their ends. There $\rho^{-1}\Div(\rho\,d\lambda)$ and $\rho^{-3}\Div(\rho^3do)$ are bounded by $C/R$, with the distance $R$ to the end. So they are in $L^2$ of $\R\times\R^2$ and of $\R\times\R^4$, and there we replace $\lambda$ and $o$ by mollified functions. In \eqref{KKT} they are paired with $\upsilon_1$, which is bounded, and with $\upsilon_2=O(\rho^{1/2})$. Since $\ell$ is affine over $W=\rho$, $\dot\ell=\ell(x_1,y_1)-\ell(\Phi_K)=0$. Since $a=b=0$ for both pairs, the formula for $a(x,y)$ at the beginning of the proof of Lemma~\ref{lem:duality} gives
\[s_K(\dot A+\dot B)=4\rho\,s_1\Big|\frac{dx_1}{s_1}-\frac{dx_K}{s_K}\Big|^2,\qquad s_K(\dot A-\dot B)=4\rho\,s_1\Big|\frac{dy_1}{s_1}-\frac{dy_K}{s_K}\Big|^2 .\]
Now $2(\upsilon_1\dot A+\upsilon_2\dot B)=(\upsilon_1+\upsilon_2)(\dot A+\dot B)+(\upsilon_1-\upsilon_2)(\dot A-\dot B)$, and $\upsilon_1\pm \upsilon_2>0$. So \eqref{KKT} says that the two squares vanish. As in the proof of Lemma~\ref{lem:duality} $(x_1,y_1)=\Phi_K$. In particular there is only one rod.

\emph{The matter.} From $a=b=q_1=0$ and \eqref{field} we have $e+p_\phi=0$, $j=0$ and $p_1+p_2=0$. For a perfect fluid this means that its energy density and its pressure vanish. Then the space-time outside the hole is a vacuum, the remaining Einstein equations determine $d\mu_0$, and $\mu_0\to0$ at infinity. So it is the exterior of $K$.\qed

\section{Matter that also moves in the meridional planes}\label{sec:noncircular}

So far the matter moves on circles. We now drop this assumption. For the field equations of such space-times see \cite{GB}. A stationary axisymmetric metric whose orbits are two-dimensional and timelike outside the holes has the form
\begin{equation}\label{ncmetric}
\sum_{a,b\in\{t,\phi\}}h_{ab}(dx^a+A^a)(dx^b+A^b)+e^{2\mu_0}(d\rho^2+dz^2),\qquad x^t=t,\ x^\phi=\phi,
\end{equation}
where $h_{ab}$ and $\mu_0$ are functions on $\HH$ and $A^a$ are $1$-forms on $\HH$. We define $N,w,\om$ by $h_{ab}dx^adx^b=-N^2dt^2+w^2(d\phi-\om\,dt)^2$, and $W,x,y,s$ as before. Let $dA^a=\mathsf F^a\,d\rho\wedge dz$ and $\mathsf F_a=h_{ab}\mathsf F^b$. The space-time is circular if and only if $\mathsf F=0$. Let $\hat n$ be the unit vector orthogonal to $\partial_\phi$ in the planes of the orbits, and
\[n_\pm=\hat n\pm\hat\phi,\qquad T_\pm=T(n_\pm,n_\pm),\qquad\mathsf p=T_1^1+T_2^2 ,\]
where $\mathsf p$ is the sum of the pressures in the two directions orthogonal to the orbits. For a point of $\HH$ let $\mathsf S_a$ be the flux of the conserved current $T_a{}^\mu$ through a disc that is bounded by the circle $\{t=\text{const}\}$ over this point, per unit of time, and put $\mathsf S_\pm=n_\pm^a\mathsf S_a$ and $\delta_\pm=\frac{2|\mathsf S_\pm|}{\sqrt\pi\,W}$. These numbers measure the circulation of energy and angular momentum in the meridional planes.

\begin{theorem}\label{thm:noncircular}
Consider space-times that satisfy the hypotheses of Theorem~\ref{main} except circularity, with $h_{ab}$, $\mu_0$ and the functions $a,b,q$ of $h_{ab}$ in the class of Section~\ref{sec:class}, with $A^a$ regular at the axis, and with $A^a\to0$ at infinity. Instead of \eqref{D} let
\begin{equation}\label{Dprime}
\begin{gathered}
T_\pm\ge\delta_\pm^2,\qquad \mathsf p_*:=\mathsf p-\frac{4\,\mathsf S_+\mathsf S_-}{\pi W^2}\ge0,\\
\sqrt{(T_+-\delta_+^2)(T_--\delta_-^2)}\ \ge\ \mathsf p_* .
\end{gathered}
\end{equation}
Then \textup{(i)}, \textup{(ii)} and \textup{(iii)} hold. If equality holds in one of them, then the hole is alone and $N,w,\om$ are those of $K$.
\end{theorem}
\begin{proof}
Let $k_+=\partial_t+x\partial_\phi$ and $k_-=\partial_t-y\partial_\phi$. These are null vectors of $h$, and $k_\pm=N n_\pm$. We use the reduction formulas for the Ricci tensor along commuting Killing fields, in the frame of the forms $dx^a+A^a$, $d\rho$, $dz$. With $\mathsf F_{a\mu\nu}$ for the components of the form $\mathsf F_a\,d\rho\wedge dz$, the components along the orbits are those of the metric with $A=0$ plus $\frac14\mathsf F_{a\mu\nu}\mathsf F_b{}^{\mu\nu}=\frac12e^{-4\mu_0}\mathsf F_a\mathsf F_b$, and the mixed components are $\frac1{2W}\nabla^\nu(W\mathsf F_{a\mu\nu})$. Both follow from Cartan's structure equations, since $d(dx^a+A^a)=\mathsf F^a\,d\rho\wedge dz$. So with the proof of \eqref{field} the functions $a,b,q$ that are defined by the left sides of \eqref{field} satisfy
\begin{equation}\label{ncfield}
\begin{gathered}
a=\frac{e^{2\mu_0}}W\Big[8\pi T(k_+,k_+)-\tfrac12e^{-4\mu_0}(\mathsf F_ak_+^a)^2\Big],\qquad b=\text{the same with }k_-,\\
q=e^{2\mu_0}W\Big[8\pi\,\mathsf p+\tfrac12e^{-4\mu_0}h^{ab}\mathsf F_a\mathsf F_b\Big].
\end{gathered}
\end{equation}
The mixed components of Einstein's equations are
\[\partial_\rho(We^{-2\mu_0}\mathsf F_a)=-16\pi We^{2\mu_0}T_a{}^z,\qquad\partial_z(We^{-2\mu_0}\mathsf F_a)=16\pi We^{2\mu_0}T_a{}^\rho .\]
On the axis $We^{-2\mu_0}\mathsf F_a=0$. So $We^{-2\mu_0}\mathsf F_a=\mp8\,\mathsf S_a$, since the flux through a circle of length $2\pi$ contains the factor $2\pi$. (In particular there is no flux through a hole.) With $h^{ab}\mathsf F_a\mathsf F_b=-(\mathsf F_an_+^a)(\mathsf F_an_-^a)$ we get
\[a=8\pi e^{2\mu_0}\frac Nw\,(T_+-\delta_+^2),\qquad b=8\pi e^{2\mu_0}\frac Nw\,(T_--\delta_-^2),\qquad q=8\pi e^{2\mu_0}W\,\mathsf p_* .\]
Hence \eqref{Dprime} is \eqref{Dab}. The proofs in this paper use only \eqref{Dab}, the regularity of $x,y,W$, and the numbers $\kappa,A,\Om_H,M$. These numbers are given by the same formulas as in the circular case: $\kappa$ and $\Om_H$ belong to the null generator $\partial_t+\Om_H\partial_\phi$ and depend on $h_{ab}$ and $\mu_0$ only, the area element of every section of the horizon is $we^{\mu_0}d\phi\,dz$, and $M$ is read off from $h_{tt}$.
\end{proof}

For a perfect fluid with any four-velocity, whose meridional part has length $u_{\rm m}$, we have $T_+T_-=(e_0+p_0)^2(1+u_{\rm m}^2)^2$ and $\mathsf p=2p_0+(e_0+p_0)u_{\rm m}^2$. So without the terms with $\mathsf S_\pm$ condition \eqref{Dprime} holds if $e_0\ge p_0\ge0$, as in Lemma~\ref{lem:fluid}. The terms with $\mathsf S_\pm$ are the gravitational effect of the circulation. They are quadratic in the circulating currents. For example, let the fluid form bodies away from the axis and the holes, whose cross sections in $\HH$ have no cavities, with $e_0$ and $e_0-p_0$ bounded below by positive constants and with a pressure that grows at least linearly with the distance from the surface. Outside the bodies $\mathsf S_\pm=0$, because the current is tangent to the surface. Inside, $|\mathsf S_\pm|$ is at most a small constant times the distance from the surface, if the circulation is slow. So \eqref{Dprime} holds for slow circulation. We do not know whether the terms with $\mathsf S_\pm$ can be omitted in general.

\section{Verification of the identities}\label{sec:code}
The proof does not depend on a computer. Six short programs in exact arithmetic test the identities on random jets, that is, on random values of the functions and their derivatives at one point. Where an identity needs the equations, the jets satisfy them. They test \eqref{field} against the full Einstein tensor of the metric \eqref{metric} for arbitrary metric functions, the equations \eqref{frameeq} with the exterior derivatives that follow them and the identity \eqref{divE}, both with $q\ne0$, Lemma~\ref{lem:currents}, the equation \eqref{psi1}, the two pointwise identities that are derived in Section~\ref{sec:equality} for \eqref{Psi} and \eqref{Gzero}, and the equations \eqref{ncfield} with the mixed components against the full Ricci tensor of \eqref{ncmetric}, also for arbitrary metric functions. A seventh program is a numerical test of Lemma~\ref{lem:scaling} on seven certificates of rotating Kerr holes, with $\nu=0$ and with $\nu>0$. It evaluates Green's identity for $\Xi$ and $\rho$ on large half discs about $p_+$. If $m_2=0$, as the lemma says for $q=0$, the two sides agree in the limit of large radius. The program extrapolates to this limit and finds agreement up to about $0.1$ percent of the contribution of $\Om$ to the term with $C_I$. This tests the equation \eqref{Xi}, the boundary values \eqref{Xibdry} and the numbers $C_I$, $v_1$ and $c_+$ together. Each program also runs with at least one false variant and confirms that the test rejects it. The programs do not test limits, function spaces or estimates. Together they run in less than one minute on a laptop. They accompany this paper at \url{https://github.com/Nth-Research-Collective/research/tree/main/projects/kerr-extremal}.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective. Beyond assisted with the search for the theorem, the development and checking of the proofs, the programs and the text. The author accepts full responsibility for all mathematical claims, proofs and code. This preprint has not been peer reviewed.

\end{document}